\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{enumitem}
\usepackage[hidelinks,breaklinks=true,hypertexnames=false]{hyperref}
\usepackage{xurl,accsupp}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Law}{\mathcal L}
\newcommand{\MI}{\mathcal I}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Hel}{\mathsf H}
\newcommand{\copyeq}[2]{\BeginAccSupp{method=escape,ActualText={\detokenize{#1}}}#2\EndAccSupp{}}
\newcommand{\mathcopy}[1]{\copyeq{#1}{#1}}
\setlist{itemsep=2pt,topsep=4pt}
\title{Dimension-Free Stability for Gaussian Logarithmic Sobolev,\\
Transport and Brascamp--Lieb Inequalities}
\author{Akihiro Koide\\[2pt]\small
\href{https://orcid.org/0009-0002-8391-3480}{ORCID: 0009-0002-8391-3480}}
\date{}
\hypersetup{pdfcreator={},pdfproducer={},pdftitle={Dimension-Free Stability for Gaussian Logarithmic Sobolev, Transport and Brascamp-Lieb Inequalities},pdfauthor={Akihiro Koide}}
\begin{document}
\maketitle
\begin{abstract}
We approximate a law by one finite mixture of standard Gaussian
translates. The deficit of the original law in the Gaussian logarithmic
Sobolev inequality controls mixing entropy,
squared transport distance, relative entropy and relative Fisher
information with dimension-free constants. This answers a question
of Eldan, Lehec and Shenfeld. The transport deficit controls the
first three costs but can tend to zero while the least Fisher error
diverges. For Gaussian Brascamp--Lieb inequalities we determine
the equality family and the order of the optimal stability constant
in squared Hellinger distance. Only the linear and quadratic gaps
off the fixed spaces enter. Two copies detect the worst order over
all amplifications. We also prove the uniform cover bound conjectured
by Ellis, Friedgut, Kindler and Yehudayoff.
\end{abstract}
\tableofcontents
\clearpage

\section{Introduction}

Consider a standard Gaussian with a small fraction of its mass
translated by a vector of length $R$. Its logarithmic Sobolev deficit
is at most the binary entropy of that fraction, independently of $R$.
Its distance in quadratic transport to the closest single translate
can grow without bound. Indeed, at fixed mixing weight
$0<w<1$ the variance along the translation is
$1+w(1-w)R^2$. The reverse triangle inequality for centered
$L^2$ norms bounds the transport distance below by the difference
of the standard deviations. The difficulty is to detect the distant mass
while charging for the choice of a translate only when this choice
carries information.

Write $\gamma$ for the standard Gaussian in the relevant Euclidean space
and $\gamma_a$ for its translate by $a$. Write $D$ for relative entropy,
$J$ for relative Fisher information, $W_2$ for quadratic Wasserstein
distance, $H$ for discrete entropy and $\MI$ for mutual information.
All logarithms are natural. For $\mu=f\gamma$ on $\R^n$ set
\[
 \mathcopy{\begin{aligned}
 D(\mu)&=\int f\log f\,d\gamma,&
 J(\mu)&=4\int|\nabla\sqrt f|^2\,d\gamma,\\
 \delta_L&=\tfrac12 J(\mu)-D(\mu),&
 \Delta_T&=2D(\mu)-W_2^2(\mu,\gamma).
 \end{aligned}}
\]
We use weak gradients and give $J$ the value $+\infty$ outside its
domain. The same conventions apply with a different reference in the
second argument. We assume $D(\mu)<\infty$, which implies a finite
second moment by testing entropy against truncations of $|x|^2/4$.
The two deficits are nonnegative by Gross's logarithmic Sobolev
inequality \cite{Gross} and Talagrand's transport inequality \cite{Tal}.
Letters $C,C_0,\ldots$ denote positive numerical constants which may
change from line to line. We write $D(X)$ and $J(X)$ for the quantities
of the law of $X$.

\begin{theorem}[One mixing law]\label{thm:main}
There is a finitely supported probability $p$ on $\R^n$, dominated
by $\mu$ in convex order, such that
\begin{equation}\label{eq:main}
 \copyeq{H(p) + D(mu || p*gamma) + W_2(mu,p*gamma)^2 <= 2^14 min(Delta_T,2 delta_L)}
 {H(p)+D(\mu\Vert p*\gamma)+W_2^2(\mu,p*\gamma)
 \le 2^{14}\min\{\Delta_T,2\delta_L\}.}
\end{equation}
If $\copyeq{J(mu) < infinity}{J(\mu)<\infty}$, the same $p$ satisfies
\begin{equation}\label{eq:score}
 \copyeq{J(mu || p*gamma) <= 2^19 delta_L}
 {J(\mu\Vert p*\gamma)\le 2^{19}\delta_L.}
\end{equation}
In particular, $p$ has the mean of $\mu$ and $\copyeq{Cov(p) <= Cov(mu)}{\Cov(p)\preceq\Cov(\mu)}$.
The constants are explicit upper bounds.
\end{theorem}

Eldan, Lehec and Shenfeld \cite{ELS} observed that
$\delta_L(p*\gamma)\le H(p)$ for discrete $p$. Their Theorem~6
gives $W_2^3(\mu,\nu*\gamma)\le15\sqrt n\,\delta_L$ for some
probability $\nu$. Their Question~7 asks for the simultaneous estimates
on $H$ and $W_2^2$ in \eqref{eq:main}. Remark~5 asks about entropy
and Fisher information. We use the numbering of the second arXiv version of \cite{ELS}. Mikulincer \cite[Theorem~5 and Corollary~6 of the second arXiv version]{Mik}
gives, for centered $\mu$, approximations by Gaussian mixtures with
mixing covariance at most $\Cov(\mu)$. His bounds imply
$D(\mu\Vert\nu*\gamma)\le\max\{3n^{1/3}d^{2/3},6d\}$
for $d=\Delta_T$ or $d=2\delta_L$, with the mixture chosen for the
respective deficit. Here Mikulincer's logarithmic Sobolev deficit is $2\delta_L$ in our
notation. Our estimates are linear down to zero and
include the cost of a finite label. We impose no a priori bound on the number of atoms.

Additional hypotheses can yield a stronger comparison to a single
Gaussian. For example, Brigati, Dolbeault and Simonov
\cite[Theorem~1]{BDS} give an improved logarithmic Sobolev
constant for centered inputs under an exponential moment bound
on the squared separation of two independent copies.
The distance used to measure stability also matters. Dolbeault, Esteban,
Figalli, Frank and Loss \cite{DEFFL} control the squared $L^2$ distance
of a square root density to the family of exponential functions by a
dimension-free logarithmic Sobolev deficit. Indeed a single translate
also suffices for a Hellinger consequence of Theorem~\ref{thm:main}.
If $w$ is the largest weight, then $1-w\le H(p)$. The squared
Hellinger distance $\Hel^2(\rho,\nu)=\int(\sqrt{d\rho}-\sqrt{d\nu})^2$
is at most $D(\rho\Vert\nu)$ and is convex in either argument.
Thus $p*\gamma$ lies within squared Hellinger distance $2(1-w)$ of
the heaviest component. In contrast, even a binary mixture may require
both centers in \eqref{eq:main}.

The mixing law is free to depend on the input. In the problem of
exact Gaussian generation considered in \cite{Kseed}, the target is
fixed and the components must be products. In \cite{Kfish} the
location Fisher information is minimized over weights of sums of
two-scale variables. Here the input is arbitrary and every approximating
component has identity covariance. The errors are relative to the
resulting mixture, including in \eqref{eq:score}.

\subsection{The cost of a decomposition}
For $X\sim\mu$, let $X_t^\circ=\sqrt t X+\sqrt{1-t}\,G$ for
an independent $G\sim\gamma$, and put $D_t=D(X_t^\circ)$. The
quantity governing the construction will be
\begin{equation}\label{eq:beta}
 \copyeq{beta(X) = 4 int_0^1 (t D(X) - D_t) dt}
 {\beta(X)=4\int_0^1(tD(X)-D_t)\,dt.}
\end{equation}
For a centered isotropic law the smoothing loss $D(X)-D_{1/2}$
controls the gain from optimizing the reference covariance in
\cite[Theorem~2.3]{Kref}. The integrand in \eqref{eq:beta} at $1/2$
subtracts a further $D(X)/2$ from that loss. In fact $tD(X)-D_t$
is translation invariant at every $t$, as one sees by translating
the smoothed law by $\sqrt t$ times the original shift.

For $B=D$ or $J$, let $\mathcal C_B$ be the infimum over joint
laws of $X$ and a finite label $L$ and over centers $c_j$ of
\[
 \mathcopy{H(L)+s_B\sum_j\pi_j B(\mu_j\Vert\gamma_{c_j}),\qquad
 \pi_j=\mathbb{P}\{L=j\},\quad \mu_j=\mathcal{L}(X\mid L=j),\quad s_D=1,\quad s_J=1/2.}
\]
Zero weights are omitted. Define $\mathcal R_B$ by allowing any
standard Borel label, using a measurable center and replacing $H(L)$
by $\MI(X;L)$ and the sum by an integral.

\begin{theorem}[Decomposition costs]\label{thm:cost}
With universal constants,
\begin{equation}\label{eq:costD}
 \copyeq{beta/2 <= R_D <= C_D <= C beta, beta/4 <= D/2 - D_(1/2) <= beta/2}
 {\tfrac12\beta\le\mathcal R_D\le\mathcal C_D\le C\beta,
 \qquad \tfrac14\beta\le D(X)/2-D_{1/2}\le\tfrac12\beta.}
\end{equation}
The upper bound holds even with $L$ a function of $X$. If $\copyeq{J(X) < infinity}{J(X)<\infty}$,
\begin{equation}\label{eq:costJ}
 \copyeq{delta_L <= R_J <= C_J <= C delta_L}
 {\delta_L\le\mathcal R_J\le\mathcal C_J\le C\delta_L.}
\end{equation}
The finite labels for the two upper bounds can be chosen to coincide
if randomization is allowed. The centers can be conditional means.
\end{theorem}

The single noise level in \eqref{eq:costD} makes the comparison
applicable without Fisher information. In particular it gives a
criterion for Brascamp--Lieb data. Given contractions $A_i$ and
positive weights $c_i$ with $\mathcopy{\sum_i c_i A_i^*A_i\preceq I}$, define
\[
 \mathcopy{P_i=A_i^*A_i,\qquad
 \mathcal T(B)=\sum_i c_i P_iBP_i,\qquad
 g=1-\|\mathcal T\|_{\mathrm{HS}\to\mathrm{HS}}}
\]
on real symmetric matrices. For linear Gaussian channels with these
linear parts and standard Gaussian marginals under the reference law,
the entropy deficit controls the decomposition cost uniformly over
all amplifications $\mathcopy{A_i\otimes I_l}$ exactly when $\copyeq{g>0}{g>0}$. The optimal uniform order is
$g^{-1}$. For centered laws with log-concave density ratio the
optimal constant in \eqref{eq:blcost} is exactly $1/g$.
These bounds allow arbitrary dependence across copies and use a fixed
reference covariance. In the geometric case
$\sum_i c_iP_i=I$ with $P_i$ projections, one has $\copyeq{g=0}{g=0}$. We return
to that case with a larger family of extremizers.
For this family Theorem~\ref{thm:geo} and
Propositions~\ref{prop:angles} and~\ref{prop:doubling} identify the
order of the best constant. Remove all matrices commuting with the
projections before measuring the quadratic gap. Its reciprocal
controls the distance to the full extremizing family at every deficit.
One uses symmetric matrices for a single input and all matrices for
uniformity over parallel inputs. Theorem~\ref{thm:cover} separates
all independent factors in one estimate. Corollary~\ref{cor:box}
applies it to the uniform cover problem of \cite{EFKY}.
For an arbitrary noisy datum, Theorem~\ref{thm:all} describes the
full equality family, including the independent factors and the
remaining translations. The smaller of the positive linear and
quadratic gaps gives the optimal order of stability.
Theorem~\ref{thm:noisyfunc} gives the corresponding integral result.

\subsection{Proof strategy}
We observe the drift of a Brownian bridge through independent
Gaussian noise. The information in this observation is controlled by
comparing two interior times. A finite quantizer with no additive
constant converts this information into a label. Integration by parts
before discretization handles a cross term that would otherwise
depend on the dimension. A second minimization over partitions of
the labels keeps the centers far enough apart to estimate the score
after mixing.

For several channels, the key step is to predict the unobserved
part of a signal from a noisy projection. The gain measures an
off-diagonal block of a square root covariance. Integrating this
gain and conditioning the bridge on overlapping time intervals
gives the full estimate, including the endpoint where Fisher
information can be infinite.

For geometric data the drift of a compatible Gaussian is affine,
with its linear part in the commutant. Condition on the endpoint.
The quadratic gap controls the error of an affine fit in the
remaining noise, even if the coefficients depend on the endpoint.
The main issue is to recover one Gaussian from all these fits.
Two conditionally independent copies of the noise separate the
first two Hermite degrees from the others. This works away from
the terminal time. To reach that time we compare the Hellinger
increments on nested intervals and sum with bounded overlap
(Appendix~\ref{sec:heat}). A separate information estimate recovers
the independent factors. The lower bound uses a different feature
of two copies. A skew matrix becomes a symmetric covariance variation
after tensoring with a second skew matrix.

\section{A bridge and a noisy observation}\label{sec:bridge}

\subsection{The interior deficit}
Let $W$ be a standard Brownian motion independent of $X$. On $0<t<1$
use the coupling
\[
 \mathcopy{B_t=tX+W_t-tW_1,\qquad X_t^\circ=B_t/\sqrt t,\qquad
 v_t=\frac{\mathbb{E}[X\mid B_t]-B_t}{1-t},\qquad m(t)=\mathbb{E}|v_t|^2.}
\]
This is the Brownian bridge representation of the F\"ollmer process
as used in \cite{ELS,Mik}. We give details because the endpoint
regularity in the two inequalities differs.

\begin{lemma}\label{lem:bridge}
The drift $v_t$ is a martingale on the open interval. The function
$m$ is continuous and nondecreasing there, with
\begin{equation}\label{eq:diss}
 \mathcopy{2D_t=\int_0^t m(u)\,du,\qquad J(X_t^\circ)=t\,m(t).}
\end{equation}
The integral identity holds also at $t=1$. Moreover,
\begin{equation}\label{eq:interior}
 \mathcopy{\beta(X)=\int_{(0,1)}u(1-u)\,dm(u)
       \le\min\{\Delta_T,2\delta_L\}.}
\end{equation}
If $\copyeq{J(X) < infinity}{J(X)<\infty}$, the terminal value of the martingale is the relative
score $v_1=2\nabla\sqrt f(X)/\sqrt f(X)$.
\end{lemma}

\begin{proof}
For $r<t$, conditional on $B_t$, the past is a bridge from $0$ to
$B_t$ independent of the future. In particular
$B_r=(r/t)B_t+\sqrt{r(1-r/t)}\,G$ with $G$ standard Gaussian
independent of $(B_t,X)$ and the future. Given $B_r,X$, the
conditional mean at $t$ linearly interpolates the two endpoints.
These facts give the martingale property in the natural filtration. More explicitly, in the conditional
mean of $v_t$ given $B_r$, substitute
$\E[B_t\mid B_r,X]=((1-t)B_r+(t-r)X)/(1-r)$.
Local continuity follows from the continuous Gaussian integral formula
for the conditional mean and uniform integrability of its squared norm.
For the latter, truncate $X$ in $L^2$ before taking conditional expectations.

Denote the Lebesgue density of $B_t$ by $p_t$. Differentiation gives,
with $v_t(x)$ denoting the drift as a function of $B_t=x$,
\begin{equation}\label{eq:hessian}
 \mathcopy{v_t(x)=\nabla\log p_t(x)+x/t,\qquad
 \nabla v_t(x)=\frac{\operatorname{Cov}(X\mid B_t=x)}{(1-t)^2}-\frac I{1-t}.}
\end{equation}
Scaling yields the second identity in \eqref{eq:diss}. Under
$t=e^{-2s}$ the density ratio evolves by the Ornstein--Uhlenbeck
generator $\mathcopy{\Delta-x\cdot\nabla}$. Integration by parts gives
$dD_t/ds=-J(X_t^\circ)$. One may first take convex entropy integrands
vanishing with their first derivatives at $1$, with second derivatives
increasing to $1/z$ from compactly supported cutoffs on $(0,\infty)$.
For each integrand, integration on a compact time interval with a
spatial cutoff at radius $R$ gives a boundary error bounded by a
constant times the integral of $1+d\Law(X_t^\circ)/d\gamma$ over
the tail, since the generator of the cutoff is uniformly bounded.
Remove the spatial cutoff and then use monotone convergence.
At $0$ the limit is zero by convexity applied to the Gaussian
conditional laws given $X$. At $1$ data processing and lower
semicontinuity give the claimed limit. In particular $D_t\le tD(X)$.
For finite $J(X)$, Gaussian integration by parts gives
$v_t=\E[v_1\mid B_t]$, first for smooth densities and then by the
weak product rule for $f=(\sqrt f)^2$. Hence $m(1-)=J(X)$, since
$X=B_1$ is measurable in the limiting filtration.

The process $B_t-\int_0^t v_s\,ds$ is Brownian motion. Indeed its
conditional mean increments vanish by interpolation and the martingale
property of $v$, and the quadratic variation is $tI$. Integrability
in \eqref{eq:diss} gives the extension to $1$. Coupling its terminal
value with $X$ gives
\[
 \mathcopy{W_2^2(\mu,\gamma)\le \mathbb{E}\left|\int_0^1 v_s\,ds\right|^2
   =2\int_0^1 (1-u)m(u)\,du .}
\]
Subtract this last integral from $2D(X)$ and use Fubini with $dm$.
The difference equals $\int u(1-u)\,dm$. When $J(X)$ is finite,
$\int u\,dm=J(X)-2D(X)$. Finally,
\begin{equation}\label{eq:tent}
 \mathcopy{2(tD(X)-D_t)
 =(1-t)\int_{(0,t]}u\,dm(u)+t\int_{(t,1)}(1-u)\,dm(u).}
\end{equation}
Integration in $t$ proves the identity for $\beta$.
The kernel on the right is at most $u(1-u)$ and at $t=1/2$
is at least $u(1-u)/2$. This also proves the second pair of
inequalities in \eqref{eq:costD}.
\end{proof}

\subsection{Information at two times}
For independent standard Gaussian $Z$ and any square-integrable $U$,
the vector information--estimation identity of Guo, Shamai and
Verd\'u \cite[Theorem~2]{GSV} gives
\begin{equation}\label{eq:immse}
 \mathcopy{2\mathcal{I}(U;U+Z)=\int_0^1 \mathbb{E}|U-\mathbb{E}[U\mid\sqrt a\,U+Z]|^2\,da
 \ \ge\ \mathbb{E}|U-\mathbb{E}[U\mid U+Z]|^2 .}
\end{equation}
The inequality follows by degrading the observation. We will also
apply the identity conditionally, with fresh independent noise.

\begin{lemma}\label{lem:info}
Set $t=1/2$, $r=1/4$, $U=v_t$, and $M=U+Z$ with $Z$ independent
of the bridge. Then
\begin{equation}\label{eq:driftinfo}
 \mathcopy{I_0=\mathcal{I}(U;M)\le (19/3)\beta(X).}
\end{equation}
\end{lemma}

\begin{proof}
We have $I_0=\MI(B_t;M)\le m(t)/2$ by comparison to $\gamma$.
Conditional on $B_r$, compare the channel output to $\gamma_{v_r}$.
Using the Markov chain $M,B_t,B_r$ gives
\[
 \mathcopy{I_0-\mathcal{I}(B_r;M)=\mathcal{I}(B_t;M\mid B_r)
 \le\tfrac12\mathbb{E}|v_t-v_r|^2
 =\tfrac12(m(t)-m(r))\le\tfrac83\beta .}
\]
In the other direction, given $M$ the transition from $X_t^\circ$
to $X_r^\circ$ still adds independent Gaussian noise with correlation
$\sqrt{r/t}$. Apply $D_a\le aD$ at $a=r/t$ to each conditional
law. The chain rule and \eqref{eq:tent} yield
\[
 \mathcopy{\mathcal{I}(B_r;M)+D_r\le\tfrac12(I_0+D_t)
 \le I_0/2+D_r+\beta/2 .}
\]
Combining the two bounds gives \eqref{eq:driftinfo}.
\end{proof}

\subsection{A correlation estimate}
The following observation will also be needed for the channel problem.
If $U=u(Y)$ is square-integrable and $b(z)=\E[U\mid U+Z=z]$,
Gaussian differentiation gives $\nabla b(z)=\Cov(U\mid U+Z=z)$.
Suppose $Y$ has a smooth positive Lebesgue density $p$ with
square-integrable score and $u$ is smooth with symmetric Jacobian
$\mathcopy{\nabla u\succeq-kI}$, $k\ge0$. Integration by parts gives
\begin{equation}\label{eq:cross}
 \mathcopy{\mathbb{E}\langle-\nabla\log p(Y),b(U+Z)\rangle
 \ge-k\,\mathbb{E}|U-b(U+Z)|^2 .}
\end{equation}
Indeed $\tr[(\nabla b)(\nabla u)]\ge-k\tr(\nabla b)$ pointwise.
One can cut off both variables $Y,Z$ at radius $R$.
The error from differentiating the cutoff in $Y$ is bounded by
$C\E|b(U+Z)|/R$. The trace on the lower side has finite integral,
and the score product is integrable. This proves the inequality
without an assumption on the positive part of $\nabla u$.

In Lemma~\ref{lem:info}, put $A=X-U$ and $\widehat U=b(M)$. We have
\begin{equation}\label{eq:cross2}
 \mathcopy{\mathbb{E}\langle A,\widehat U\rangle\ge-2I_0,\qquad
 \mathbb{E}|\mathbb{E}[A\mid V]|^2\le 2\mathcal{I}(B_t;V)}
\end{equation}
for any $V$ formed from $B_t$ and independent randomness.
In fact $\E[A\mid B_t]=B_t-tU=-t\nabla\log p_t(B_t)$.
The first estimate follows from \eqref{eq:hessian}, \eqref{eq:immse}
and \eqref{eq:cross}, since $t/(1-t)=1$. The same conditional
mean is the projection of $\sqrt{t/(1-t)}\,G$ onto $B_t$ in the
representation $B_t=tX+\sqrt{t(1-t)}G$. Its log moment generating
function at $a$ is at most $|a|^2/2$. Apply the entropy inequality
$\int h\,d\nu\le D(\nu\Vert\rho)+\log\int e^h\,d\rho$ to the law of
$B_t$ given $V$, test against linear functionals of the conditional
mean and optimize. This proves the second estimate.

\section{Finite labels without an additive loss}

\begin{lemma}[Quantization at the noise scale]\label{lem:quant}
Let $U$ be any square-integrable vector and $Z$ an independent standard
Gaussian. There is a deterministic finite label $L=L(U)$ and there are
vectors $c_j$ such that
\begin{equation}\label{eq:quant}
 \copyeq{H(L) + E |U-c_L|^2 <= 120 I(U,U+Z)}
 {H(L)+\E|U-c_L|^2\le 120\MI(U;U+Z).}
\end{equation}
\end{lemma}

\begin{proof}
Write $M=U+Z$, $I_0=\MI(U;M)$. If $I_0=0$, independence gives
$\Cov(U)=\Cov(U,M)=0$, and one center suffices.

\emph{A preliminary code.}
We use the Poisson construction of Li and El Gamal \cite{LEG}.
Take a rate-one Poisson process independent of $U$ with points in
time order $(T_j)_{j\ge1}$, marked independently by $M_j$ of law
$P_M=\Law(M)$. Given $U=u$, set $k_u=d\gamma_u/dP_M$ and minimize
$T_j/k_u(M_j)$ over $j$. Let $K$ be the winning index. In the new
time coordinate the intensity is $ds\,d\gamma_u(m)$. Thus the
first time $\tau$ is unit exponential, independent of the winning
mark, and $M_K$ has conditional law $\gamma_u$.
Given the first point, the expected number of remaining points
that precede it in the original ordering is bounded by
$\tau k_u(M_K)$. Indeed their mean is the integral of
$\tau(k_u(M_K)-k_u(m))_+$ against $P_M$. Jensen's inequality twice
gives
\[
 \mathcopy{\mathbb{E}\log K\le \mathbb{E}\log(1+k_U(M))\le I_0+\log2,}
\]
since $\E[1/k_U(M)]=1$. Comparing to the probability proportional
to $j^{-2}$ yields $H(K)\le 2\E\log K+\log\sum_{j\ge1}j^{-2}$.
For any fixed realization of the marked process, the reproduction
point at index $j$ is $b(M_j)$, with $b$ as in \eqref{eq:cross}.
The average conditional entropy of the index is at most $H(K)$.
The average error is at most $2I_0$ by \eqref{eq:immse}.
Fixing a realization therefore gives a deterministic countable code
of total cost at most $4I_0+2$, since
$2\log 2+\log(\pi^2/6)<2$. This suffices for $I_0\ge e^{-4}$
even with an extra $I_0$ for the truncation below.

\emph{Small information.}
Suppose $0<I_0<e^{-4}$. Write $d(u)=D(\gamma_u\Vert P_M)$ and
choose $u_0$ with $d(u_0)\le2I_0$. For $r=|u-u_0|$ and
$B=\log(1/I_0)$ we claim
\begin{equation}\label{eq:binary}
 \copyeq{min(r^2,B) <= 25(d(u)+2 I_0)}
 {\min\{r^2,B\}\le25(d(u)+2I_0).}
\end{equation}
For $0\le r\le4$ the total variation distance between the two
translated Gaussians is $2\Phi(r/2)-1\ge r/5$ by concavity, where
$\Phi$ is the standard normal distribution function. Its square is
at most $d(u)+2I_0$ by the triangle inequality through $P_M$
and Pinsker's inequality. For $r>4$, the half-space closer to $u$
has $\gamma_u$-probability $p\ge\Phi(2)>9/10$. Its $P_M$-probability
is at most $e^{-r^2/8}+\sqrt{I_0}\le2e^{-m}$ for
$m=\min\{r^2/8,B/2\}\ge2$. The binary entropy $H_2(p)$ is at most
$\log(10e)/10$. Data processing gives
\[
 \mathcopy{d(u)\ge p(m-\log2)-H_2(p)\ge m/3,}
\]
which proves \eqref{eq:binary}.

Let $E=\{|U-u_0|^2>B\}$ have probability $\alpha$. Averaging gives
\[
 \mathcopy{\E[|U-u_0|^2\mathbf 1_{E^c}]+\alpha B\le75 I_0,\qquad
 H_2(\alpha)\le\alpha B+\log(1+e^{-B})\le\alpha B+I_0 .}
\]
The entropy bound compares to the binary law with weights proportional
to $1,e^{-B}$. Encode the indicator of $E$. Use $u_0$ on $E^c$ and
the preliminary code on $E$ when $\alpha>0$. Its conditional
information $I_E$ satisfies $\alpha I_E\le I_0$ by the chain rule,
so its contribution is at most $4I_0+2\alpha$. The total is at
most $(75+1+4+75/2)I_0$ since $B\ge4$.

In either regime merge the tail of the countable index into one
symbol with value zero. Entropy decreases and the possible increase
in distortion tends to zero by integrability of $|U|^2$. Make this
increase at most $I_0$. Both $5+2e^4$ and $81+75/2$ are below
$120$, as required.
\end{proof}

\begin{lemma}[Returning to the input]\label{lem:split}
One can choose a finite $L$, a function of the bridge at time $1/2$,
and $c_j=\E[X\mid L=j]$ such that
\begin{equation}\label{eq:split}
 \copyeq{H(L) + sum_j pi_j D(mu_j || gamma_(c_j)) <= C beta(X)}
 {H(L)+K\le C\beta(X),\qquad
 K=\sum_j\pi_jD(\mu_j\Vert\gamma_{c_j}).}
\end{equation}
If $\copyeq{J(X) < infinity}{J(X)<\infty}$ the same choice satisfies
$\E|v_1-c_L|^2\le C\delta_L$. For \eqref{eq:split} alone the
label may instead be chosen as a function of $X$.
\end{lemma}

\begin{proof}
Use $U,M,A,\widehat U$ from Section~\ref{sec:bridge} and write
$c_L^0$ for the reproduction vector of Lemma~\ref{lem:quant}.
Set $h=H(L)$, $q=\E|U-c_L^0|^2$, so $h+q\le120 I_0$.
The pair $V=(M,L)$ satisfies $\MI(B_t;V)\le I_0+h$ and
$\E|c_L^0-\widehat U|^2\le2(q+2I_0)$.
Project $A$ onto $V$ before applying Cauchy--Schwarz.
By \eqref{eq:cross2},
\[
 \mathcopy{\begin{aligned}
 |\E\langle A,c_L^0-\widehat U\rangle|
 &\le2\sqrt{(I_0+h)(q+2I_0)}\le h+q+3I_0,\\
 \E\langle A,c_L^0\rangle&\ge-h-q-5I_0 .
 \end{aligned}}
\]
For arbitrary centers $c_j$ the entropy chain rule gives
\begin{equation}\label{eq:identityK}
 \mathcopy{\begin{aligned}
 K&=D(X)+\mathcal{I}(X;L)-\mathbb{E}\langle X,c_L\rangle+\tfrac12\mathbb{E}|c_L|^2\\
  &=D(X)-\tfrac12m(t)+\mathcal{I}(X;L)+\tfrac12\mathbb{E}|U-c_L|^2
                       -\mathbb{E}\langle A,c_L\rangle .
\end{aligned}}
\end{equation}
Here $2D(X)-m(t)\le\int_{(t,1)}(1-u)\,dm(u)\le2\beta$.
Using $c_L^0$ first, then minimizing the entropy cost at
$c_L=\E[X\mid L]$, yields
\begin{equation}\label{eq:account}
 \copyeq{h+K <= beta+3h+(3/2)q+5 I_0 <= beta+365 I_0 <= 2320 beta, h+q <= 760 beta}
 {\begin{aligned}
 h+K&\le\beta+3h+\tfrac32 q+5I_0\le\beta+365I_0\le2320\beta,\\
 h+q&\le760\beta ,
 \end{aligned}}
\end{equation}
by \eqref{eq:driftinfo}. Furthermore $c_L=\E[U\mid L]+\E[A\mid L]$,
so orthogonality and \eqref{eq:cross2} give
$\E|U-c_L|^2\le q+2h$. If $J(X)<\infty$ then
$\E|v_1-U|^2=\int_{(t,1)}dm(u)\le4\delta_L$.
As $U=\E[v_1\mid B_t]$, the two squared errors add.

For the deterministic assertion, represent $L$ using $X$ and an
independent uniform seed. On fixing the seed, the entropy of the
resulting label averages to at most $H(L)$. Its mutual information
with $X$ equals its entropy. The remaining terms on the first line
of \eqref{eq:identityK} have unchanged averages for fixed centers.
The averaged total cost is thus at most $2H(L)+K$,
because fixing the seed costs at most $H(L)$ in additional mutual
information. Select a seed and recenter.
\end{proof}

\begin{proposition}\label{prop:fisher}
For finite $J(X)$ the randomized choice of Lemma~\ref{lem:split}
satisfies
\begin{equation}\label{eq:condJ}
 \copyeq{H(L) + (1/2) sum_j pi_j J(mu_j || gamma_(c_j)) <= C delta_L}
 {H(L)+\tfrac12\sum_j\pi_j J(\mu_j\Vert\gamma_{c_j})\le C\delta_L.}
\end{equation}
\end{proposition}

\begin{proof}
The label is a function of $X+G$ with $G$ independent standard
Gaussian. Thus $q_j(x)=\Prob(L=j\mid X=x)$ is a Gaussian smoothing
of an indicator. Each retained $q_j$ is strictly positive and smooth.
Differentiating and bounding the squared mean of a conditioned
Gaussian by twice its relative entropy yields
\begin{equation}\label{eq:labelgradient}
 \mathcopy{\nabla\log q_j(x)=\mathbb{E}[G\mid X=x,L=j],\qquad
 \mathbb{E}|\nabla\log q_L(X)|^2\le 2H(L\mid X)\le2H(L).}
\end{equation}
The conditional relative score against $\gamma_{c_j}$ is
$v_1-c_j+\nabla\log q_j(X)$ on $\{L=j\}$.
This follows locally by the product rule on square roots, and the
displayed integrability gives the global domain assertion. Apply
Lemma~\ref{lem:split}. A deterministic cut of $X$ could have
infinite conditional Fisher information at its boundary.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cost}]
Only the lower bounds remain. For any label of finite entropy cost
in the definition of $\mathcal R_D$, use independent noise given
$X$ and the label. With $K$ denoting the integrated entropy in
\eqref{eq:split}, the chain rule gives
\[
 \mathcopy{tD(X)-D_t
 =\int\{tD(\mu_j)-D(\mu_{j,t})\}\,d\pi(j)
   -t\mathcal{I}(X;L)+\mathcal{I}(X_t^\circ;L)
 \le tK+(1-t)\mathcal{I}(X;L),}
\]
where $\mu_{j,t}=\Law(X_t^\circ\mid L=j)$. The expression in braces
is unchanged if the respective references are shifted by $c_j$
and $\sqrt t\,c_j$. Integrate in $t$ to obtain the lower bound
in \eqref{eq:costD}.

For a label of finite Fisher cost, convexity of relative Fisher information
and the entropy chain rule imply
\[
 \mathcopy{\delta_L(\mu)\le\mathcal{I}(X;L)+\int\delta_L(\mu_j)\,d\pi(j)
 \le\mathcal{I}(X;L)+\tfrac12\int J(\mu_j\Vert\gamma_{c_j})\,d\pi(j).}
\]
The second step uses the invariance of the deficit under translation.
Indeed the relative score has mean equal to the mean of the law,
by integration by parts with cutoffs. Consequently
$|\int x\,d\mu_j-c_j|^2\le J(\mu_j\Vert\gamma_{c_j})$,
so that the centers are square-integrable. For entropy cost the same
conclusion follows by testing linear functions. These observations
justify the chain rules and the changes of origin for general labels.
\end{proof}

\section{One mixture for the three errors}\label{sec:mix}

We first give an estimate that also works for non-Gaussian references.
For a reference $\sigma$ let
\[
 \mathcopy{\Lambda(b)=\log\int e^{\langle b,x\rangle}\,d\sigma(x),\qquad
 d\sigma^b(x)=e^{\langle b,x\rangle-\Lambda(b)}d\sigma(x).}
\]
We only use parameters with finite normalizer. Write
$\mathcal A(\rho,\nu)=\int\sqrt{d\rho\,d\nu}=1-\Hel^2(\rho,\nu)/2$
for affinity.

\begin{lemma}[Posterior centers]\label{lem:post}
Let $X\sim\mu$, let $L$ have positive weights $w_l$ on a finite set,
and set $\mu_l=\Law(X\mid L=l)$, $Q=\sum_l w_l\sigma^{b_l}$.
Let $\bar b(x)=\sum_j w_j b_j(d\sigma^{b_j}/dQ)(x)$. Suppose $\mathcopy{a>0}$ and
\begin{equation}\label{eq:aff}
 \mathcopy{\sum_j\sqrt{w_j}\,e^{a|b_j-b_l|^2/2}
       \mathcal A(\sigma^{b_j},\sigma^{b_l})\le 1/\sqrt{w_l}
 \qquad\text{for all }l .}
\end{equation}
Then, writing $K_*=\sum_lw_lD(\mu_l\Vert\sigma^{b_l})$, we have
\begin{equation}\label{eq:posterior}
 \mathcopy{a\,\mathbb{E}|\bar b(X)-b_L|^2\le 2K_*+2H(L).}
\end{equation}
For the Gaussian and strongly log-concave references below, if
$J(\mu\Vert\sigma)<\infty$ and $V$ is the corresponding relative
score, then $J(\mu\Vert Q)=\E|V-\bar b(X)|^2$.
\end{lemma}

\begin{proof}
Put $R_l=\sum_jw_j e^{a|b_j-b_l|^2}d\sigma^{b_j}/d\sigma^{b_l}$.
Jensen's inequality for the posterior weights gives
$a|\bar b-b_l|^2\le\log R_l-\log w_l$, since
$dQ/d\sigma^{b_l}\ge w_l$. Apply the entropy inequality to
$\tfrac12\log R_l$ under $\mu_l$. The integral of $\sqrt{R_l}$
against $\sigma^{b_l}$ is bounded by the left side of \eqref{eq:aff}.
Multiply by $2w_l$ and sum. For the last assertion differentiate
$\log(dQ/d\sigma)$ and use the product rule on compact sets.
The derivative $\bar b$ is bounded because there are finitely many
tilts. Multiplying $\sqrt{d\mu/d\sigma}$ by $(dQ/d\sigma)^{-1/2}$
on compact sets gives the asserted score. Cutoffs tending to one
give convergence in the form norm since $V-\bar b$ is square
integrable under $\mu$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take the randomized $L$ and the conditional means $c_L$ of
the proof of Lemma~\ref{lem:split}, retaining $h,q$ and the bounds
in \eqref{eq:account}. Among all partitions $B=B(L)$ minimize
\[
 \mathcopy{\mathbb{E}|c_L-\mathbb{E}[c_L\mid B]|^2+8H(B).}
\]
Write $w_i=\Prob(B=i)$ and $b_i=\E[c_L\mid B=i]=\E[X\mid B=i]$.
The squared displacement is at most $8H(L)$. If groups $i,j$ merge,
the increase in squared displacement is
$w_iw_j|b_i-b_j|^2/(w_i+w_j)$, while the decrease in entropy is
\[
 \mathcopy{w_i\log(1+w_j/w_i)+w_j\log(1+w_i/w_j).}
\]
Comparing the two partitions, and keeping just the summand with
smaller prefactor, gives
\begin{equation}\label{eq:sep}
 \mathcopy{|b_i-b_j|^2\ge 8|\log(w_i/w_j)|.}
\end{equation}
The strict entropy gain also rules out coincident centers.
For $p=\Law(b_B)$, conditional Jensen gives the asserted convex order.
By the first line of \eqref{eq:identityK}, reducing the label decreases
mutual information and increases the centered entropy cost by at most
half the squared displacement. Thus
\[
 \mathcopy{K_*=\sum_iw_iD(\mathcal{L}(X\mid B=i)\Vert\gamma_{b_i})
 \le K+4H(L).}
\]
Relative entropy contracts upon forgetting $B$, so
$D(\mu\Vert p*\gamma)\le K_*$. Mix optimal couplings for the
individual terms and apply Talagrand's inequality to obtain
$W_2^2(\mu,p*\gamma)\le2K_*$. By \eqref{eq:account} the left side of
\eqref{eq:main} is at most
\[
 \mathcopy{3K_*+H(B)\le3(K+h)+10h\le(3\cdot2320+10\cdot760)\beta
 <2^{14}\beta}
\]
when $\beta>0$, with equality to zero otherwise. Use \eqref{eq:interior}.

For Gaussian translates the affinity is $e^{-|b_j-b_l|^2/8}$.
With $a=1/8$, the $j$th term of \eqref{eq:aff} is bounded by
$w_j/\sqrt{w_l}$ by \eqref{eq:sep}. Since $b_B$ is measurable at
time $1/2$, the estimate at the end of Lemma~\ref{lem:split} gives
\[
 \mathcopy{\begin{aligned}
 \E|v_1-b_B|^2
 &=\E|v_1-U|^2+\E|U-b_B|^2\\
 &\le4\delta_L+2(q+2h)+16h\le4\delta_L+15200\beta .
 \end{aligned}}
\]
Lemma~\ref{lem:post} applied to $B$ gives
$\E|\bar b(X)-b_B|^2\le16(K+5h)\le85760\beta$.
Doubling the sum and using $\beta\le2\delta_L$ proves
\eqref{eq:score}.
\end{proof}

\begin{example}[Linear order]\label{ex:scalar}
For $\mu=N(0,v)$ on the line,
\[
 \mathcopy{D_t=\tfrac12(t(v-1)-\log(1+t(v-1))),\qquad
 \delta_L=\tfrac12(v^{-1}-1+\log v),\qquad
 \Delta_T=2(\sqrt v-1)-\log v.}
\]
As $v$ increases to $1$, both deficits are asymptotic to
$(1-v)^2/4$. For every mixture $Q=p*\gamma$, the test function
$\cos x$ gives $\int\cos x\,d(\mu-Q)\ge e^{-v/2}-e^{-1/2}$.
Its Lipschitz bound and Pinsker's inequality show that each of
$W_2^2(\mu,Q)$ and $D(\mu\Vert Q)$ is bounded below by a positive
multiple of $(1-v)^2$. Thus the linear order cannot be improved.
\end{example}

\begin{example}[Transport deficit and Fisher information]\label{ex:oscillatory}
There are smooth densities converging uniformly to one relative to
$\gamma$ for which the transport deficit tends to zero but the least
relative Fisher information to \emph{any} mixture of translates
diverges. On the line, for an integer $m\ge4$ let $k=2\pi m$,
$a=m^{-1/2}$ and
\begin{equation}\label{eq:oscillatory}
 \copyeq{f_m(x) = (1+a cos(kx))/(1+a exp(-k^2/2)), mu_m = f_m gamma}
 {f_m(x)=\frac{1+a\cos(kx)}{1+a e^{-k^2/2}},\qquad \mu_m=f_m\gamma.}
\end{equation}
Then $1/3\le f_m\le3/2$ and
$\Delta_T(\mu_m)\le2D(\mu_m)\le2\int(f_m-1)^2d\gamma\le2/m$.
In the last step use the variance of $\cos(kX)$ for $X\sim\gamma$.
For any probability $p$ the function
\[
 \mathcopy{b(x)=\frac{d}{dx}\log\int e^{yx-y^2/2}\,dp(y)}
\]
is nondecreasing by convexity of the log normalizer.
All derivatives exist by Gaussian damping. The relative score of
$\mu_m$ against $p*\gamma$ is
$-ak\sin(kx)/(1+a\cos(kx))-b(x)$.
If $b(0)\ge0$, its magnitude is at least $ak/3$ where
$x\in[0,1]$ and $\sin(kx)\ge1/2$. If $b(0)<0$, use the reflection
of this set. Either set has length $1/3$. Thus, writing $\varphi$
for the standard normal density,
\begin{equation}\label{eq:oscmin}
 \copyeq{inf_p J(mu_m || p*gamma) >= phi(1) a^2 k^2 / 81 = (4 pi^2 phi(1)/81) m}
 {\inf_p J(\mu_m\Vert p*\gamma)\ge\frac{\varphi(1)a^2k^2}{81}
       =\frac{4\pi^2\varphi(1)}{81}\,m.}
\end{equation}
This also covers infinite Fisher information. The use of
$\delta_L$ in \eqref{eq:score} is therefore essential.
\end{example}

\section{Transport maps and strongly log-concave references}\label{sec:trans}

Let $\sigma(dx)=e^{-|x|^2/2-V(x)}dx$ be a probability measure,
where $V$ is convex and may take the value $+\infty$.
Use a lower semicontinuous version on the support, whose interior
is nonempty. Write $\sigma+b$ for translation, and $\sigma^b$
for the exponential tilt of Section~\ref{sec:mix}. These operations
agree on $\gamma$. For $X\sim\mu=f\sigma$ set
\[
 \mathcopy{D_\sigma=D(\mu\Vert\sigma)<\infty,\qquad
 \Delta_\sigma=2D_\sigma-W_2^2(\mu,\sigma),\qquad
 \delta_\sigma=\tfrac12J(\mu\Vert\sigma)-D_\sigma.}
\]
The weak domain for square roots is the closure of smooth compactly
supported functions in the weighted first-order Sobolev norm.
The gradient is uniquely determined in the interior, which has full
measure. Constants belong to this domain by truncation.
The affine lower bound on $V$ gives Gaussian tails, so every tilt
exists, and the entropy assumption gives a finite second moment.

\begin{theorem}[Displacement of the optimal map]\label{thm:map}
Let $\copyeq{Z ~ sigma}{Z\sim\sigma}$, and let $T$ be the quadratic optimal map from
$\sigma$ to $\mu$. There is a deterministic finite label $\copyeq{L=L(Z)}{L=L(Z)}$
and vectors $b_j$ such that, for $\copyeq{u(Z)=T(Z)-Z}{u(Z)=T(Z)-Z}$,
\begin{equation}\label{eq:map}
 \copyeq{H(L) + E|T(Z)-Z-b_L|^2 <= C Delta_sigma}
 {H(L)+\E|u(Z)-b_L|^2\le C\Delta_\sigma.}
\end{equation}
In particular $\copyeq{I(Z;F(u(Z))+G) <= C(1+a^2) Delta_sigma}{\MI(Z;F(u(Z))+G)\le C(1+a^2)\Delta_\sigma}$ for
every $a$-Lipschitz map $F$ into any Euclidean space and an independent
standard Gaussian $G$ there. Also, with a possibly different finite
label and with $\copyeq{mu_j = Law(X | L=j)}{\mu_j=\Law(X\mid L=j)}$,
\begin{equation}\label{eq:sigtrans}
 \mathcopy{H(L)+\sum_j\pi_j W_2^2(\mu_j,\sigma+b_j)\le C\Delta_\sigma.}
\end{equation}
\end{theorem}

\begin{proof}
By Caffarelli's contraction theorem \cite{Caff}, in the form of
\cite[Theorem~1 and the approximation following it]{FGP},
there is a $1$-Lipschitz convex gradient $F_0$ pushing $\gamma$ to
$\sigma$. It satisfies
\begin{equation}\label{eq:residual}
 \mathcopy{|F_0(y)-F_0(z)-(y-z)|^2\le |y-z|^2-|F_0(y)-F_0(z)|^2 .}
\end{equation}
Indeed, for a smooth map its averaged derivative along a segment
is symmetric between $0$ and $I$. Use convolution and pass to the
limit for the stated regularity. The lifted law
$\widetilde\mu=(f\circ F_0)\gamma$ has entropy $D_\sigma$ and
$\Delta_T(\widetilde\mu)\le\Delta_\sigma$ by contraction.
This argument proves the transport inequality for $\sigma$ as well.

For $Y\sim\widetilde\mu$ take $L$ from Lemma~\ref{lem:split},
$b_j=\E[Y\mid L=j]$. Couple $Y-b_j$ optimally, given $L=j$, to
$G'\sim\gamma$. Thus $G'$ is independent of $L$. By
\eqref{eq:identityK}, conditional centering and Talagrand's inequality,
\[
 \mathcopy{\mathbb{E}|Y-b_L-G'|^2\le2K,\qquad
 \mathbb{E}|Y-G'|^2\le 2K+\mathbb{E}|b_L|^2=2D_\sigma+2\mathcal{I}(Y;L).}
\]
Take $X=F_0(Y)$ and $Z'=F_0(G')$. The expected right side of
\eqref{eq:residual} is at most $\Delta_\sigma+2H(L)$. Hence
\begin{equation}\label{eq:sigcouple}
 \mathcopy{H(L)+\mathbb{E}|X-Z'-b_L|^2\le C\Delta_\sigma,\qquad
 \mathbb{E}|X-Z'|^2\le2D_\sigma+2H(L).}
\end{equation}
The conditional law of $Z'$ is $\sigma$, proving \eqref{eq:sigtrans}.

To estimate the prescribed map, supplied by Brenier's theorem
\cite{Brenier}, put $S=(I+T)/2$, $M=S(Z)$ and $\rho=\Law(M)$.
By displacement convexity of the entropy \cite{McCann} and convexity
of $V$, with $w=W_2^2(\mu,\sigma)$,
\[
 \mathcopy{D(\rho\Vert\sigma)\le D_\sigma/2-w/8,\qquad
 W_2^2(\rho,\sigma)=w/4,\qquad
 2D(\rho\Vert\sigma)-w/4\le\Delta_\sigma/2.}
\]
Here the Gaussian part of the potential gives the term $-w/8$.
Apply \eqref{eq:sigcouple} to $\rho$ and join its coupling to
$(Z,M)$ at $M$. Since $S$ is the gradient of a $1/2$-strongly
convex potential $\Psi$, the supporting inequality at $Z$ yields
\[
 \mathcopy{\tfrac12\mathbb{E}|Z-Z'|^2
 \le 2\mathbb{E}\langle M,Z-Z'\rangle
 =\mathbb{E}|M-Z'|^2-\mathbb{E}|M-Z|^2
 \le C\Delta_\sigma .}
\]
The expectations of $\Psi$ cancel because the marginals are the same.
Integrability follows from a fixed supporting plane and the upper
bound obtained by supporting at $Z$ and evaluating at a fixed
interior point. Now compare $u(Z)=2(M-Z)$ to $2b_L$.
Realize the conditional label given $Z$ by an independent uniform
seed and fix a seed by averaging entropy and error. Finally, reveal
the label before the noisy observation and compare its conditional
law given $Z$ to $\gamma_{F(2b_L)}$ in these original center
coordinates. The resulting bound is $H(L)+a^2\E|u(Z)-2b_L|^2/2$.
\end{proof}

\begin{corollary}[Large derivatives]\label{cor:derivative}
Let $u\in L^2(\gamma;\R^n)\cap W^{1,1}_{\rm loc}$ with symmetric
weak derivative $\mathcopy{H=Du\succeq-I}$. Denote its eigenvalues by $h_i$.
The label and noisy observation conclusions of \eqref{eq:map}
hold for $u$ under $\gamma$ with $\Delta_\sigma$ replaced by
\begin{equation}\label{eq:derivative}
 \mathcopy{\int\sum_i\min\{h_i^2,|h_i|\}\,d\gamma.}
\end{equation}
\end{corollary}

\begin{proof}
It suffices to treat finite \eqref{eq:derivative}, so $H$ is
integrable. For smooth $u$, $S(x)=x+u(x)/2$ is a strongly monotone
gradient onto $\R^n$ with Lipschitz inverse. Use change of variables
and Gaussian integration by parts with cutoffs to obtain
\[
 \Delta_T(S_\#\gamma)=2\int\sum_i\{h_i/2-\log(1+h_i/2)\}\,d\gamma .
\]
The scalar integrand is bounded by $C\min\{h_i^2,|h_i|\}$ on
$[-1,\infty)$. For general $u$, smooth by the Gaussian operator
$T_r u(x)=\E u(rx+\sqrt{1-r^2}G)$ for $0<r<1$.
Its derivative is $rT_rH$ by the weak derivative identity with
cutoffs. The matrix function
$B\mapsto\tr(B/2)-\log\det(I+B/2)$ is convex and vanishes at zero.
Jensen's inequality and invariance of $\gamma$ therefore give
the same upper bound for the smoothed maps. Let $r\uparrow1$.
The maps converge in $L^2$, hence the transport costs converge and
entropy is lower semicontinuous. The limiting coupling is optimal
by convergence of its cost. Apply Theorem~\ref{thm:map} to
$S_\#\gamma$ and double the centers. The use of a weak derivative
excludes jumps invisible to an almost everywhere classical derivative.
\end{proof}

\subsection{A score estimate under one Gaussian observation}

We record the transport inequality with a first variation used below.
If $\eta$ has potential $a|x|^2/2+V_0$ with $\mathcopy{a>0}$ and $V_0$ convex,
$\nu=h\eta$ and $(x,z)$ is an optimal pair for $(\nu,\eta)$, then
\begin{equation}\label{eq:hwi}
 \copyeq{D(nu || eta) <= E <grad log h(x), x-z> - a W_2(nu,eta)^2 / 2}
 {D(\nu\Vert\eta)\le\E\langle\nabla\log h(x),x-z\rangle
                  -\tfrac a2\E|x-z|^2 .}
\end{equation}
In particular
\begin{equation}\label{eq:hwi2}
 \mathcopy{aW_2^2(\nu,\eta)\le2D(\nu\Vert\eta),\qquad
 \mathbb{E}|\nabla\log h(x)-a(x-z)|^2\le J(\nu\Vert\eta)-2aD(\nu\Vert\eta).}
\end{equation}
The first bound follows also by scaling the contraction argument.
The second is completion of the square in \eqref{eq:hwi}.

For clarity we justify the Sobolev version of \eqref{eq:hwi}.
For smooth positive data it follows from the transport tangent
inequality of Cordero-Erausquin and Gozlan \cite[Eq.~(3.4)]{CG}
by bounding the potential remainder from below by $a|x-z|^2/2$.
First let $h$, up to normalization, be a positive constant plus
a smooth function of compact support, bounded away from zero.
Approximate $V_0$ by suprema of affine minorants with slopes in
increasing balls, then mollify with errors tending to zero.
A common affine minorant gives convergence of the normalized
measures, entropies and second moments by domination. Optimal
plans converge by tightness, convergence of costs and uniqueness.
The bounded continuous score allows passage in the pairing.
For general $\sqrt h$ in the form domain, approximate in that
norm by positive functions of this type, using
$u\mapsto\sqrt{u^2+\epsilon^2}$ on smooth approximants and normalizing.
The chain rule and vanishing of Sobolev gradients on a zero level
set justify the approximation by absolute values.
The logarithmic Sobolev inequality already obtained from
\eqref{eq:hwi2} on the smooth class gives
\[
 \mathcopy{\int |x|^2 u^2\,d\eta\le C_{\eta,a}\int (u^2+|\nabla u|^2)\,d\eta}
\]
by testing entropy of $u^2/\int u^2d\eta$ against a small multiple
of $|x|^2$, first with positive regularization. Apply this to
differences to pass second moments. For bounded continuous vector
fields $b$, the squared score approximation error is
$\int|2\nabla\sqrt h-b\sqrt h|^2d\eta$, continuous in this norm.
Approximate the limiting score in $L^2(\nu)$ by such fields to
pass the pairing. Lower semicontinuity on the left suffices.

\begin{lemma}\label{lem:scoresmooth}
Let $J=J(\mu\Vert\sigma)<\infty$ and $V_X=\nabla\log f(X)$.
For $Y=X+G$ with independent standard Gaussian noise set
$b(y)=\nabla\log(d(\mu*\gamma)/d(\sigma*\gamma))(y)$. Then
\begin{equation}\label{eq:recover}
 \copyeq{E|V_X - 2 b(X+G)|^2 <= 16 delta_sigma}
 {\E|V_X-2b(Y)|^2\le16\delta_\sigma.}
\end{equation}
\end{lemma}

\begin{proof}
Denote the output entropy and Fisher information against $\sigma*\gamma$
by $D_o,J_o$. Let $\nu_y,\eta_y$ be the input posteriors given $y$
under $\mu,\sigma$. The reference posterior has curvature at least
$2$ and the relative posterior score is $V_X$, since the likelihood
cancels. For fixed $y$ the change of weight from $\sigma$ to $\eta_y$
is bounded, so the Sobolev approximation applies. Differentiating
the two output densities identifies $b(y)$ as the difference of
posterior means. The reference output has curvature at least $1/2$.
In fact the Hessian of its negative log density is $I-\Cov(\eta_y)$,
and $\mathcopy{\operatorname{Cov}(\eta_y)\preceq I/2}$ by the Gaussian Poincar\'e inequality
and the scaled contraction theorem.

Let $d_y$ be the input minus the reference point under an optimal
posterior coupling. The entropy chain rule and \eqref{eq:hwi2} give
\[
 \mathcopy{J_o=\mathbb{E}|b(Y)|^2\le\mathbb{E}|d_Y|^2\le K:=D_\sigma-D_o\le J/4,\qquad D_o\le J_o .}
\]
These inequalities may be integrated after taking each conditional
expectation, so no choice of joint couplings across $y$ is required.
The smooth output ratio has square-integrable score by the first
bounds and hence belongs in square root to the form domain by cutoffs.
Consequently $K,J_o\ge J/4-\delta_\sigma$ and
\[
 \mathcopy{\mathbb{E}|V_X-2d_Y|^2\le J-4K\le4\delta_\sigma,\qquad
 \mathbb{E}|d_Y-b(Y)|^2\le K-J_o\le\delta_\sigma .}
\]
The squared triangle inequality gives \eqref{eq:recover}.
\end{proof}

\subsection{The same parameters for tilts and translations}

\begin{theorem}\label{thm:strong}
Under the assumptions of Theorem~\ref{thm:map}, suppose
$\copyeq{J(mu || sigma) < infinity}{J(\mu\Vert\sigma)<\infty}$. A finite label $L$ and vectors $b_i$ can
be chosen so that
\begin{equation}\label{eq:strongcond}
\copyeq{H(L) + sum_i pi_i [ W_2(mu_i,sigma+b_i)^2 + D(mu_i || sigma^(b_i)) + J(mu_i || sigma^(b_i)) ] <= C delta_sigma}
{\begin{aligned}
 H(L)+\sum_i\pi_i\big\{&W_2^2(\mu_i,\sigma+b_i)+
             D(\mu_i\Vert\sigma^{b_i})\\
             &+J(\mu_i\Vert\sigma^{b_i})\big\}\le C\delta_\sigma .
\end{aligned}}
\end{equation}
With the very same weights and parameters, set
$\copyeq{P = sum_i pi_i sigma^(b_i)}{P=\sum_i\pi_i\sigma^{b_i}}$ and $\copyeq{Q = sum_i pi_i (sigma+b_i)}{Q=\sum_i\pi_i(\sigma+b_i)}$. Then
\begin{equation}\label{eq:strongmix}
 \copyeq{H(L)+D(mu || P)+J(mu || P)+W_2(mu,P)^2+W_2(mu,Q)^2 <= C delta_sigma}
 {H(L)+D(\mu\Vert P)+J(\mu\Vert P)+W_2^2(\mu,P)+W_2^2(\mu,Q)
 \le C\delta_\sigma .}
\end{equation}
\end{theorem}

\begin{proof}
\emph{Constructing a label in observation space.}
Take $Z_0\sim\widetilde\mu$ and $X=F_0(Z_0)$ as above. The lifted
relative score is $\widetilde V=DF_0(Z_0)^*V_X$ by approximation
of $\sqrt f$ in the form domain and the Lipschitz chain rule.
Since $\mathcopy{0\preceq DF_0\preceq I}$ almost everywhere,
\[
 \mathcopy{\mathbb{E}|\widetilde V-V_X|^2
 \le J(\mu\Vert\sigma)-J(\widetilde\mu)\le2\delta_\sigma}
\]
by the Gaussian logarithmic Sobolev inequality. Thus
Lemma~\ref{lem:split} gives a finite label $K$, of weights $p_j$,
and vectors $c_j$ with $H(K)+\E|V_X-c_K|^2\le C\delta_\sigma$.

Add independent Gaussian noise as in Lemma~\ref{lem:scoresmooth}.
Choose $L$ minimizing $|2b(Y)-c_j|^2+\log(1/p_j)$, with ties broken
by index. Compare pointwise with $K$, use
$H(L)\le\E\log(1/p_L)$, and apply \eqref{eq:recover} twice to obtain
\begin{equation}\label{eq:pick}
 \mathcopy{H(L)+\mathbb{E}|V_X-c_L|^2\le C\delta_\sigma.}
\end{equation}
In this way the probabilities $q_i(x)=\Prob(L=i\mid X=x)$ have
the gradient bound \eqref{eq:labelgradient} even when the inverse
of $F_0$ has no usable derivative bound.

\emph{Conditional costs.}
For any label of this form satisfying \eqref{eq:pick}, the conditional
score relative to $\sigma$ is $V_i=V_X+\nabla\log q_i(X)$. Thus
\[
 \mathcopy{\sum_i\pi_i J(\mu_i\Vert\sigma^{c_i})=\mathbb{E}|V_L-c_L|^2\le C\delta_\sigma.}
\]
To justify the domain statements, first localize the square root
density on compact sets. Multiplication by $\sqrt{q_i}$ and by
the reciprocal square root of the tilt is smooth there. Removing
the cutoffs gives convergence in the form norm by the displayed
integrability and \eqref{eq:labelgradient}. By \eqref{eq:hwi2} with
$a=1$, the entropies and the squared transport distances to the
tilts are bounded on average by the same order. Also
$\E[\nabla\log q_L(X)\mid X]=0$, so
\[
 \mathcopy{\sum_i\pi_i\delta_\sigma(\mu_i)
 =\delta_\sigma+\tfrac12\mathbb{E}|\nabla\log q_L(X)|^2-\mathcal{I}(X;L)
 \le C\delta_\sigma .}
\]
Apply \eqref{eq:hwi2} between each $\mu_i$ and $\sigma$.
The optimal displacement from the reference point to the input is
within mean squared error $2\delta_\sigma(\mu_i)$ of $V_i$.
Comparing to $c_i$ proves \eqref{eq:strongcond} for these centers.
It also gives
$\sum_i\pi_i W_2^2(\sigma^{c_i},\sigma+c_i)\le C\delta_\sigma$.

\emph{Controlling overlap after mixing.}
Let $m,m_i$ be the means of $\sigma,\sigma^{c_i}$ and put
$R_i=|m_i-m-c_i|^2+\log(1/\pi_i)$. We have
$\sum_i\pi_iR_i\le C\delta_\sigma$.
Process indices in nondecreasing order of $R_i$. Retain $i$ unless
a retained $j$ has $|c_i-c_j|^2\le256R_i$, in which case reassign $i$
to such a $j$. The label remains a function of $Y$ and its entropy
does not increase. The mean squared change of centers is at most
$256\sum_i\pi_iR_i$. Hence \eqref{eq:pick} and the entire conditional
argument still apply.

Write $b_i$ for the retained vectors and $\pi_i$ now for the new
weights. For distinct retained indices
\[
 \mathcopy{|m_i-m_j|\ge\tfrac78|b_i-b_j|,\qquad
 |b_i-b_j|^2\ge256\max\{\log(1/\pi_i),\log(1/\pi_j)\}.}
\]
Here the original mean errors are each at most $|b_i-b_j|/16$
and the retained weights can only increase.
Every tilt has centered log moment generating function bounded
by $|v|^2/2$ at $v$, by entropy duality and the first inequality in
\eqref{eq:hwi2} applied to a further tilt. Insert $e^{\langle v,x\rangle/2}$
and its reciprocal in the affinity and apply Cauchy--Schwarz with
$v=(m_j-m_i)/2$. This gives
\[
 \mathcopy{\mathcal A(\sigma^{b_i},\sigma^{b_j})
 \le e^{-|m_i-m_j|^2/8}\le e^{-49|b_i-b_j|^2/512}.}
\]
For $a=1/8$ the off-diagonal terms of \eqref{eq:aff} are now at most
$\sqrt{\pi_j}e^{-|b_j-b_l|^2/32}\le\pi_j$.
The total is at most $\sqrt{\pi_l}+1-\pi_l\le1/\sqrt{\pi_l}$.
Lemma~\ref{lem:post} and \eqref{eq:pick} give the Fisher bound for $P$.
For the other terms use joint convexity of entropy and of squared
transport cost under mixing. This yields \eqref{eq:strongmix}.
\end{proof}

On a bounded convex support, translation can destroy absolute
continuity. This is why the relative entropy and the score in
Theorem~\ref{thm:strong} are compared to the mixture of tilts.

\section{A criterion for Gaussian Brascamp--Lieb stability}\label{sec:channels}

Let $A_i:\R^n\to\R^{n_i}$, $1\le i\le m$, be contractions,
$c_i>0$, $P_i=A_i^*A_i$, $\mathcopy{S=\sum_i c_iP_i\preceq I}$ and
$s=\sum_i c_i$. For independent standard Gaussian noises independent
of $X$ set
\begin{equation}\label{eq:defbl}
 \mathcopy{Y_i=A_iX+(I-A_iA_i^*)^{1/2}Z_i,\qquad
 \Delta(X)=D(X)-\sum_i c_iD(Y_i).}
\end{equation}
These are relative entropies with respect to standard Gaussians in
the indicated spaces. The entropy formulation of Brascamp--Lieb
inequalities and its duality with integral inequalities are developed
in \cite{CCE}. For stochastic channels see \cite{LCCV}.
Here the aim is to quantify the cost of resolving an arbitrary input
into translated Gaussians, uniformly on product spaces.

Let $E=\ker(I-S)$, and on symmetric matrices put
$\mathcal T(B)=\sum_i c_iP_iBP_i$, $\kappa=\|\mathcal T\|_{\HS\to\HS}$
and $g=1-\kappa$. An amplification replaces each $A_i$ by
$\mathcopy{A_i\otimes I_l}$ for any positive integer $l$. We suppress this
replacement in the notation.

\begin{theorem}[Gaussian channels]\label{thm:bl}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\copyeq{g>0}{g>0}$.
\item The only laws with $\copyeq{Delta=0}{\Delta=0}$ and finite entropy are
      $\gamma_a$ for $\copyeq{a in E}{a\in E}$.
\item In every amplification and for every input of finite entropy
      there is a deterministic finite label $\copyeq{L=L(X)}{L=L(X)}$ such that,
      with $\copyeq{a_j = E[X | L=j]}{a_j=\E[X\mid L=j]}$,
\begin{equation}\label{eq:blcost}
 \copyeq{H(L) + K_S(L) <= C_data Delta(X)}
 {H(L)+K_S(L)\le C_{\rm data}\Delta(X),}
\end{equation}
where
\[
 \mathcopy{K_S(L)=\sum_j\pi_j\big\{D(\mu_j\Vert\gamma_{a_j})+
                 \tfrac12\langle(I-S)a_j,a_j\rangle\big\}.}
\]
\end{enumerate}
For $\copyeq{g>0}{g>0}$ the least uniform constant in \eqref{eq:blcost} lies between
$1/g$ and $C/g$ for $n\ge1$, even if the lower bound is tested
only in the original space and the label cost is relaxed to mutual
information. On centered inputs with log-concave density ratio
relative to $\gamma$, the least constant is exactly $1/g$.
For arbitrary inputs and $\copyeq{g>0}{g>0}$ one has
\begin{equation}\label{eq:blbeta}
 \copyeq{g beta(X) <= C Delta(X)}
 {g\,\beta(X)\le C\Delta(X).}
\end{equation}
\end{theorem}

For any finite label coupled with $X$, take fresh output noises.
The reverse estimate is
\begin{equation}\label{eq:blrev}
 \mathcopy{\Delta(X)\le K_S(L)+(s-1)_+\mathcal{I}(X;L).}
\end{equation}
Indeed, the average conditional deficit is
$\Delta(X)+\MI(X;L)-\sum_i c_i\MI(Y_i;L)$. Subtracting conditional
means expresses this average as a nonnegative centered deficit plus
the quadratic part of $K_S$. Dropping the centered output entropies
and applying data processing proves \eqref{eq:blrev}. If
$\mathcopy{I-S\succeq hI}$ on $E^\perp$, $0<h\le1$, the centers can be
projected onto $E$ in the entropy terms of \eqref{eq:blcost} at
an additional factor at most $1/h$ in the bound.

\subsection{Two elementary identities}
The operator $\mathcal T$ is self-adjoint and positive semidefinite.
For symmetric $B$,
\begin{equation}\label{eq:gap}
 \mathcopy{\langle B,(I-\mathcal T)B\rangle_{\mathrm{HS}}
 =\operatorname{tr}((I-S)B^2)+\sum_i c_i\|(I-P_i)^{1/2}BP_i^{1/2}\|_{\mathrm{HS}}^2 .}
\end{equation}
This proves $0\le\kappa\le1$. Its value is unchanged on all real
matrices. Indeed if $B=U\Sigma V^*$ is a singular value decomposition,
then $2\langle B,\mathcal T B\rangle_{\HS}$ is bounded by the sum of
the two quadratic forms at $U\Sigma U^*$ and $V\Sigma V^*$.
Expand in the singular vectors and use $2xy\le x^2+y^2$ for the
entries of $U^*P_iU$ and $V^*P_iV$. Applying the bound blockwise
in the copy indices and testing $\mathcopy{B\otimes I_l}$ proves invariance
of $\kappa$ under amplification.

For $X_t^\circ$ as in Section~\ref{sec:bridge} write $v$ for its
relative score and $Y_{i,t}$ for its outputs. The output score is
$\E[A_iv\mid Y_{i,t}]$. Under the Gaussian reference, the conditional
input given output $y$ is $A_i^*y+(I-P_i)^{1/2}G$. Average the
input density ratio over $G$ and differentiate in $y$. Equivalently,
test the weak Gaussian derivative against smooth compactly supported
functions, which also handles singular noise. Thus
\begin{equation}\label{eq:loss}
 \mathcopy{\begin{aligned}
 e(t)&=J(X_t^\circ)-\sum_i c_iJ(Y_{i,t})\\
 &=\mathbb{E}|(I-S)^{1/2}v|^2+
       \sum_i c_i\mathbb{E}|A_iv-\mathbb{E}[A_iv\mid Y_{i,t}]|^2,
 \end{aligned}}
\end{equation}
\begin{equation}\label{eq:integralloss}
 \mathcopy{\Delta_t=\Delta(X_t^\circ)=\int_0^t e(u)\,\frac{du}{2u}.}
\end{equation}
For the last line use \eqref{eq:diss}, since the channels commute in
law with the Gaussian interpolation. In particular $\Delta_t$ increases
from zero to $\Delta(X)$, proving the nonnegativity used above.

If $\kappa=1$, choose $B\ne0$ attaining equality in \eqref{eq:gap}.
Then $W=\operatorname{im}B\subset E$, and
$BP_i=P_iBP_i=P_iB$. Thus each $P_i$ reduces $W$ and is a projection
there. For the orthogonal projector $\Pi_W$, each $A_i\Pi_W A_i^*$
is a projection and the sum of their ranks with weights $c_i$
is $\dim W$. For any $v_0>0$ different from $1$,
$N(0,I+(v_0-1)\Pi_W)$ has zero deficit. Indeed every entropy is
the corresponding rank times $(v_0-1-\log v_0)/2$.
This proves (ii) $\Rightarrow$ (i). The implication
(iii) $\Rightarrow$ (ii) follows by setting $\copyeq{Delta=0}{\Delta=0}$ and observing
that translations have deficit $\langle(I-S)a,a\rangle/2$.

\subsection{Gain from an imperfect observation}

\begin{lemma}\label{lem:gain}
Suppose $\xi$ is centered with covariance $C$ and $P$ is an
orthogonal projection. Write $\xi=(\xi_1,\xi_2)$ in range and
complement coordinates. From $\widehat\xi_1=\xi_1+e$ one can linearly
predict $\xi$ with reduction in mean squared error from the zero
predictor at least
\begin{equation}\label{eq:gain}
 \copyeq{tr(P C) + (1/8) ||(I-P) sqrt(C) P||_HS^2 - 6 E|e|^2}
 {\tr(PC)+\tfrac18\|(I-P)\sqrt{C}P\|_{\HS}^2-6\E|e|^2.}
\end{equation}
The error $e$ may depend arbitrarily on $\xi$.
\end{lemma}

\begin{proof}
Write $\mathcopy{C=\left(\begin{smallmatrix}A&B^*\\ B&D\end{smallmatrix}\right)}$
and $C_0=\diag(A,D)$. Omit the kernels of $A,D$ in the following
integrals, extending the map by zero there. Positivity gives
$|y^*Bx|\le(x^*Ax)^{1/2}(y^*Dy)^{1/2}$, justifying this convention.
Set
\[
 \mathcopy{L=\int_0^\infty e^{-tD}Be^{-tA}\,dt,\quad DL+LA=B,\quad
 b=\operatorname{tr}(B^*L)=\operatorname{tr}(L^*DL)+\operatorname{tr}(AL^*L).}
\]
The same positivity bound and Cauchy--Schwarz in $t$ give
\[
 \mathcopy{|y^*Lx|
 \le\left(\int_0^\infty |A^{1/2}e^{-tA}x|^2dt\right)^{1/2}
     \left(\int_0^\infty |D^{1/2}e^{-tD}y|^2dt\right)^{1/2}
 \le |x||y|/2 .}
\]
In particular $\|L\|_{\rm op}\le1/2$.

We claim
\begin{equation}\label{eq:sqrt}
 \mathcopy{\|(I-P)\sqrt{C}P\|_{\mathrm{HS}}^2\le4b .}
\end{equation}
Let $B_0=C-C_0$, $C_z=C_0+zB_0$ and
$\mathcal L_M(H)=MH+HM$. For $0\le z<1$ work on the support of $C_0$,
where $\mathcopy{C_z\succeq(1-z)C_0>0}$. Differentiating the square and using
$(\sqrt x+\sqrt y)^2\ge x+y$ in an eigenbasis gives
\[
 \mathcopy{\left\|\frac{d}{dz}\sqrt{C_z}\right\|_{\mathrm{HS}}^2
 \le\langle B_0,\mathcal L_{C_z}^{-1}B_0\rangle_{\mathrm{HS}}
 \le\frac{\langle B_0,\mathcal L_{C_0}^{-1}B_0\rangle_{\mathrm{HS}}}{1-z}
 =\frac{2b}{1-z}.}
\]
Integrate the norm, use continuity at $1$, square, and retain both
off-diagonal blocks of the difference to get \eqref{eq:sqrt}.

Use the predictor $(\widehat\xi_1,L\widehat\xi_1)$. With no error
the reduction is $\tr A+2b-\tr(AL^*L)\ge\tr A+b$.
Moreover $\E|L^*(\xi_2-L\xi_1)|^2\le 2b$ by the formula for $b$
and the norm bound on $L$. Thus the increase in loss is at most
\[
 \mathcopy{(1+\|L\|_{\rm op}^2)\mathbb{E}|e|^2+2\sqrt{2b\,\mathbb{E}|e|^2}
 \le b/2+6\mathbb{E}|e|^2 .}
\]
This proves the claim. The integral defining $L$ is measurable in
the covariance, so the proof applies conditionally.
\end{proof}

\subsection{An information inequality for projections}
Suppose for now $A_iA_i^*=I$. Let $U$ be any square-integrable vector
in the input space jointly distributed with $X$. Write
$M_a=\sqrt a\,U+Z$ with independent Gaussian noise, and set
\[
 \mathcopy{h(U)=\mathbb{E}|(I-S)^{1/2}U|^2+\sum_i c_i\mathbb{E}|A_iU-\mathbb{E}[A_iU\mid Y_i]|^2 .}
\]
We claim
\begin{equation}\label{eq:infogap}
 \copyeq{(g/8) I(U;M_1) <= Delta(X) + 3 h(U)}
 {\tfrac g8\MI(U;M_1)\le\Delta(X)+3h(U).}
\end{equation}
First the conditional entropy inequality given $M_1$ gives
\[
 \mathcopy{\sum_i c_i\mathcal{I}(Y_i;M_1)\le\Delta(X)+\mathcal{I}(X;M_1)
 \le\Delta(X)+\mathcal{I}(U;M_1).}
\]
All terms are finite by \eqref{eq:immse} and data processing.
Applying \eqref{eq:immse} with and without conditioning on $Y_i$
and subtracting gives
\[
 \mathcopy{2\mathcal{I}(Y_i;M_1)=\int_0^1\mathbb{E}|\mathbb{E}[U\mid M_a,Y_i]-\mathbb{E}[U\mid M_a]|^2\,da .}
\]
Given $M_a$, let $C=\Cov(U\mid M_a)$ and $\xi=U-\E[U\mid M_a]$.
Approximate $P_i\xi$ by $A_i^*\E[A_iU\mid Y_i]-P_i\E[U\mid M_a]$.
The conditional mean using $(M_a,Y_i)$ gains at least as much as
Lemma~\ref{lem:gain} applied to this observation. Since $A_i^*$
is an isometry, the integrated squared errors at each $a$ have
weighted sum $h(U)-\E|(I-S)^{1/2}U|^2$. By \eqref{eq:gap},
\[
 \mathcopy{\sum_i c_i\|(I-P_i)\sqrt C P_i\|_{\mathrm{HS}}^2
 \ge g\operatorname{tr} C-\operatorname{tr}((I-S)C).}
\]
In the sum of \eqref{eq:gain} the missing term
$\tfrac98\E\tr((I-S)C)$ is at most
$\tfrac98\E|(I-S)^{1/2}U|^2$. Integrating and dividing by two gives
$\sum_i c_i\MI(Y_i;M_1)\ge(1+g/8)\MI(U;M_1)-3h(U)$, as required.

Now take input $Y=X_q^\circ$, $1/3\le q\le2/3$, and signal $U$
its relative score. Then $h(U)=e(q)$ for these data.
Write $b=\E[U\mid M_1]$ and $I_q=\MI(U;M_1)$.
Here $Y-U$ is minus the Lebesgue score, and \eqref{eq:hessian}
gives $\mathcopy{\nabla U\succeq-qI/(1-q)\succeq-2I}$ as a function of $Y$.
By \eqref{eq:cross} and \eqref{eq:immse},
\[
 \mathcopy{\begin{aligned}
 0&\le \mathbb{E} D(\mathcal{L}(Y\mid M_1)\Vert\gamma_b)\\
  &=D_q-\tfrac12 J(Y)+I_q+\tfrac12\mathbb{E}|U-b|^2-\mathbb{E}\langle Y-U,b\rangle\\
  &\le D_q-\tfrac12 J(Y)+6 I_q .
\end{aligned}}
\]
Hence, for $\copyeq{g>0}{g>0}$,
\begin{equation}\label{eq:midbl}
 \mathcopy{J(X_q^\circ)-2D_q\le (96/g)(\Delta_q+3e(q)).}
\end{equation}

\subsection{Charging only increments of the deficit}
Near $q=1$ the Hessian bound used in \eqref{eq:midbl} degenerates.
We apply the estimate in the middle of a new bridge interval each time.
Fix $0\le a<1$ and condition on $B_a$ from Section~\ref{sec:bridge}.
Set
\[
 \mathcopy{X'=\frac{X-B_a}{\sqrt{1-a}},\qquad
 Y'_q=\frac{B_t-B_a}{\sqrt{t-a}},\qquad t=a+(1-a)q .}
\]
Conditionally, $Y'_q$ has the interpolated law of $X'$ at $q$.
Use a prime for the conditional quantities computed from $X'$.
Then
\begin{equation}\label{eq:increments}
 \copyeq{E D'_q = D_t - D_a, 0 <= E Delta'_q <= Delta_t - Delta_a}
 {\E D'_q=D_t-D_a,\qquad 0\le\E\Delta'_q\le\Delta_t-\Delta_a.}
\end{equation}
In fact, relative to Brownian motion the pair $(B_a,B_t)$ has
entropy $D_t$, since the backward transition is unchanged.
Disintegrate at $B_a$ to obtain the first equality, including $q=1$.
For each coisometry $A_i$, conditioning the projected increment on
$A_iB_a$ in place of $B_a$ can only decrease its average entropy
relative to a standard Gaussian. The smaller quantity is exactly
$D(A_iX_t^\circ)-D(A_iX_a^\circ)$ by the same argument for the
projected bridge. Subtract with weights to prove the second assertion.

Use \eqref{eq:diss} and Tonelli to differentiate the first identity
in \eqref{eq:increments}. For almost every $q$,
$\E J'_q=q(1-a)m(t)$, whence
\[
 \mathcopy{\mathbb{E}[J'_q-2D'_q]=\int_{(a,t]}(u-a)\,dm(u).}
\]
Integrate \eqref{eq:midbl} conditionally over $1/2\le q\le2/3$.
The conditional loss $e_{\rm cond}(q)$ satisfies
$\int_0^{2/3}e_{\rm cond}(q)\,dq\le 2\Delta'_{2/3}$ by
\eqref{eq:integralloss}. Thus
\begin{equation}\label{eq:interval}
 \mathcopy{\int_{(a,a+(1-a)/2]}(u-a)\,dm(u)
 \le \frac Cg\big(\Delta_{a+2(1-a)/3}-\Delta_a\big).}
\end{equation}
Let $a_j=1-(3/4)^j$. At $j=0$ the left side covers $(0,1/2]$.
Each $[a_{j+1},a_{j+2}]$ lies in the integration interval for
$a=a_j$ and satisfies $u(1-u)\le3(u-a_j)$. The right side uses
an increment at most $\Delta_{a_{j+4}}-\Delta_{a_j}$. The sum of
these increments is at most $4\Delta(X)$. This proves
\eqref{eq:blbeta} for coisometries.

\subsection{Dilation and optimal order}
For general $A_i$ choose integers $k_i\ge24c_i/g$. Enlarge the input by
independent standard Gaussians $z_j\in\R^{n_i}$ indexed by
$j=(i,\alpha)$, $1\le\alpha\le k_i$. Take both coisometries
\[
 \mathcopy{\widetilde A_{j,\pm}(x,z)=A_ix\pm (I-A_iA_i^*)^{1/2}z_j
 \qquad\text{with weights }c_i/(2k_i).}
\]
The sum of the weighted projections is block diagonal with blocks
$S$ and $(c_i/k_i)(I-A_iA_i^*)$, all at most the identity.
For a symmetric block matrix $M$ with original block $00$, average
the two squared norms to separate the odd and even parts. The
inequality $2uv\le(g/4)u^2+(4/g)v^2$ gives
\[
 \mathcopy{\begin{aligned}
 \tfrac12\sum_\pm
   \|\widetilde A_{j,\pm}M\widetilde A_{j,\pm}^*\|_{\mathrm{HS}}^2
 &\le (1+g/4)\|A_i M_{00} A_i^*\|_{\mathrm{HS}}^2\\
 &\quad +(1+4/g)\|M_{jj}\|_{\mathrm{HS}}^2+4\|M_{0j}\|_{\mathrm{HS}}^2.
\end{aligned}}
\]
After summation with weights $c_i/k_i$, the coefficient for the
original block is at most $(1+g/4)(1-g)\le1-g/2$, and those for the
other blocks are at most $5/24$. The new gap is at least $g/2$.
The independent Gaussian factors change neither $\beta$ nor $\Delta$.
This proves \eqref{eq:blbeta} in general.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:bl}]
Lemma~\ref{lem:split} now provides a deterministic label for which
the entropy cost including $H(L)$ is at most $C\Delta/g$.
The quadratic term is at most the average conditional deficit,
bounded by $\Delta+H(L)$. This proves (iii) in all amplifications.

For the lower bound take a positive semidefinite top eigenmatrix
$B$ of $\mathcal T$ of unit Hilbert--Schmidt norm. To see that
one exists, replace a symmetric maximizer by its absolute value.
In its eigenbasis the quadratic form is a sum of products of pairs
of eigenvalues with nonnegative coefficients, so this replacement
can only increase it. Let $X$ be centered Gaussian of covariance
$I-zB$ with $z\downarrow0$. Expanding the log
determinant gives $D_t=z^2t^2/4+O(|z|^3)$ uniformly in $t$. Each
output uses $A_iBA_i^*$ in place of $B$. Hence for the fixed datum
\[
 \mathcopy{\beta(X)=z^2/6+O(|z|^3),\qquad
 \Delta(X)=gz^2/4+O(|z|^3).}
\]
For this input, and indeed for every centered input with
log-concave ratio, one has
$\log\E\exp(\langle u,X\rangle)\le|u|^2/2$. This follows by
testing the transport inequality for the input law against its
linear tilts, as in Theorem~\ref{thm:strong}. Entropy duality
against linear functions gives
\[
 \mathcopy{\tfrac12\mathbb{E}|a_L|^2\le\sum_j\pi_jD(\mu_j\Vert\mu)=\mathcal{I}(X;L).}
\]
By \eqref{eq:identityK} this implies
\begin{equation}\label{eq:subgauss}
 \mathcopy{K_S(L)=D(X)+\mathcal{I}(X;L)-\tfrac12\mathbb{E}\langle Sa_L,a_L\rangle\ge D(X).}
\end{equation}
The constant label attains equality. These arguments also hold for
standard Borel labels by disintegration. Dividing $D(X)$ by $\Delta(X)$
on the Gaussian examples gives the limit $1/g$.
The matching upper bound for centered inputs with log-concave
ratio follows from Proposition~\ref{prop:exact} below, which gives
$\Delta(X)\ge gD(X)$ without using this part of the theorem.
\end{proof}

\section{Integral inequalities and hypercontractivity}\label{sec:functions}

Suppose $A_iA_i^*=I$, $\mathcopy{S\preceq I}$. For nonnegative $f_i$ with
$\int f_i\,d\gamma=1$, define
\[
 \mathcopy{Z=\int\prod_i f_i(A_ix)^{c_i}\,d\gamma(x),\qquad d=-\log Z.}
\]
First suppose that the functions have a finite upper bound and a strictly positive lower bound.
Take $X$ with density ratio $Z^{-1}\prod_i f_i(A_ix)^{c_i}$.
Integration of its logarithm gives
\begin{equation}\label{eq:duality}
 \mathcopy{d=\Delta(X)+\sum_i c_iD(Y_i\Vert f_i\gamma).}
\end{equation}
For general functions truncate at $1/k$ and $k$ and normalize. Fatou gives $Z\le1$
for all data. Applying the same bound to $(f_i+1)/2$ then gives
dominated convergence for $Z$. The squared Hellinger distances
of the truncated laws to any third laws converge uniformly in
the latter by the triangle inequality and $L^1$ convergence.

\begin{theorem}[Compatible translates]\label{thm:func}
For $\copyeq{g>0}{g>0}$, including all amplifications,
\begin{equation}\label{eq:func}
 \copyeq{inf_a [ <(I-S)a,a> + sum_i c_i H^2(f_i gamma,gamma_(A_i a)) ] <= C d/g}
 {\inf_a\left\{\langle(I-S)a,a\rangle+
    \sum_i c_i\Hel^2(f_i\gamma,\gamma_{A_i a})\right\}\le C d/g.}
\end{equation}
If $\copyeq{g=0}{g=0}$, the left side can be strictly positive for $\copyeq{d=0}{d=0}$.
\end{theorem}

\begin{proof}
In the bounded case use Theorem~\ref{thm:bl} on $X$. Put
$\nu_{ij}=\Law(Y_i\mid L=j)$. The conditional deficit inequality,
the chain rule and \eqref{eq:duality} give
\[
 \mathcopy{\sum_{i,j}c_i\pi_jD(\nu_{ij}\Vert f_i\gamma)
 =d-\Delta(X)+\sum_i c_i\mathcal{I}(Y_i;L)\le d+H(L).}
\]
After centering each conditional input the entropy inequality gives
\[
 \mathcopy{\sum_{i,j}c_i\pi_j D(\nu_{ij}\Vert\gamma_{A_i a_j})
 \le\sum_j\pi_j D(\mu_j\Vert\gamma_{a_j}).}
\]
Use $\Hel^2\le D$ and the triangle inequality. This proves the desired
bound averaged over $a_j$. Take one center and pass to general data
by the truncation argument above. When $\copyeq{g=0}{g=0}$, choose the output
density ratios of the covariance example following
\eqref{eq:integralloss}. Their weighted product is exactly the
input density ratio, since $\sum_i c_iP_i\Pi_W=\Pi_W$ and the
ranks add with weights. At least one output has altered covariance
and positive distance from every translate, uniformly over its mean.
\end{proof}

\begin{corollary}[Nelson hypercontractivity]\label{cor:nelson}
Let $1<p<q<\infty$, $\rho=\sqrt{(p-1)/(q-1)}$, and
$T_\rho F(x)=\int F(\rho x+\sqrt{1-\rho^2}y)\,d\gamma(y)$.
For $F\ge0$, $\|F\|_p=1$, put $c_1=1/p$, $c_2=1-1/q$ and
\[
 \mathcopy{g=1-\tfrac12\big(c_1+c_2+\sqrt{(c_1-c_2)^2+4c_1c_2\rho^4}\big)>0 .}
\]
Then
\begin{equation}\label{eq:nelson}
 \copyeq{inf_b ||F^(p/2) - exp(<b,x>/2-|b|^2/4)||_2^2 <= (C p/g)(1-||T_rho F||_q)}
 {\inf_b\int\big(F^{p/2}-e^{\langle b,x\rangle/2-|b|^2/4}\big)^2d\gamma
       \le \frac{Cp}{g}(1-\|T_\rho F\|_q).}
\end{equation}
For fixed $p$ the order $(q-p)^{-1}$ as $q\downarrow p$ is necessary.
\end{corollary}

\begin{proof}
Use $A_1(x,y)=x$ and $A_2(x,y)=\rho x+\sqrt{1-\rho^2}y$.
The identity $(1-c_1)(1-c_2)=c_1c_2\rho^2$ makes the top eigenvalue
of $S$ equal to $1$. In two dimensions the quadratic operator is
a sum of two rank-one operators with unit directions of inner
product $\rho^2$. Its weighted Gram matrix gives the displayed $g$,
with $g(2-c_1-c_2-g)=c_1c_2\rho^2(1-\rho^2)$.
Amplification leaves this gap unchanged.
Take $f_1=F^p$, $f_2=(T_\rho F/\|T_\rho F\|_q)^q$.
Finiteness of the norm also follows by duality from $Z\le1$.
Now $Z=\|T_\rho F\|_q$. Use $d\le2(1-Z)$ when $Z\ge1/2$ and
$\Hel^2\le2$ otherwise. For sharpness, take
$F(x)=v^{-1/(2p)}e^{-(v^{-1}-1)x^2/(2p)}$ in dimension one with
$0<v<1$. The left side is positive and fixed. Writing
$k=(v^{-1}-1)/p$ and $r=1+k(1-\rho^2)$ gives
$\|T_\rho F\|_q=v^{-1/(2p)}r^{-1/2}(1+q k\rho^2/r)^{-1/(2q)}$.
This is smooth at $q=p$ with value one, whereas $g$ is of order $q-p$.
\end{proof}

Nelson's hypercontractive inequality \cite{Nelson} gives the underlying
norm bound. Bez, Nakamura and Tsuji \cite{BNT} give quantitative
estimates under curvature conditions on the input.
Corollary~\ref{cor:nelson} uses only integrability and nonnegativity.
If $I-S$ has positive gap $h$ off $E$, projecting $a$ onto $E$
in \eqref{eq:func} costs at most a factor $C/h$, since
$\Hel^2(\gamma_u,\gamma_v)\le |u-v|^2/4$ and $\mathcopy{S\preceq I}$.
Here $h=2-c_1-c_2$, and the two output centers after projection
have the form $b,(q\rho/p)b$.

\subsection{Exact contraction for centered strongly log-concave inputs}

The quadratic operator $\mathcal T$ of Theorem~\ref{thm:bl} also
gives an exact constant for a more restrictive class. This comparison helps
distinguish the role of centering from the general finite-label
estimate. For a single scalar contraction $A=bI$ the factor is
$b^4$ for unit weight. In the entropy case this also follows from
the improved logarithmic Sobolev inequality of Fathi, Indrei and
Ledoux \cite[Theorem~1]{FIL}. The centered interpolated laws have
Poincar\'e constant at most one by contraction, so
$D_t\le J(X_t^\circ)/4$ and $D_t/t^2$ is nondecreasing.
Here we determine the joint coefficient for any family of linear
maps. No condition on $S$ is needed in this subsection.

\begin{proposition}\label{prop:exact}
Suppose $\E X=0$ and $d\Law(X)/d\gamma$ is log-concave.
For arbitrary contractions and positive weights in \eqref{eq:defbl},
\begin{equation}\label{eq:exact}
 \copyeq{sum_i c_i D(Y_i) <= kappa D(X), sum_i c_i J(Y_i) <= kappa J(X)}
 {\sum_i c_iD(Y_i)\le\kappa D(X),\qquad
   \sum_i c_iJ(Y_i)\le\kappa J(X).}
\end{equation}
Here the second inequality is for finite input Fisher information.
The common constant $\kappa$ is optimal in each inequality, also in
every amplification.
\end{proposition}

\begin{proof}
Write $f_t$ for the density ratio of $X_t^\circ$ and
$H=-\nabla^2\log f_t$. By log-concavity under Gaussian marginalization
and \eqref{eq:hessian}, $\mathcopy{0\preceq H\preceq tI/(1-t)}$.
For the output ratio define $H_i$ in the same manner. Differentiating
the conditional Gaussian integral twice at $Y_{i,t}$ gives
\[
 \mathcopy{0\preceq H_i
 =A_i\mathbb{E}[H\mid Y_{i,t}]A_i^*
   -\operatorname{Cov}(A_i\nabla\log f_t(X_t^\circ)\mid Y_{i,t}).}
\]
The conditional expectation uses the actual input law.
Log-concavity here follows directly by integrating the log-concave
product of a density ratio composed with a linear map and a Gaussian
density, by Pr\'ekopa's theorem \cite{Prekopa}. These derivatives
are justified on compact time subintervals by the Hessian bound
and the at most exponential growth of the ratio, from an affine
upper support of its logarithm. By monotonicity of the squared
Hilbert--Schmidt norm on positive matrices and Jensen,
\[
 \mathcopy{\sum_i c_i\mathbb{E}\|H_i\|_{\mathrm{HS}}^2
 \le\sum_i c_i\mathbb{E}\|A_iHA_i^*\|_{\mathrm{HS}}^2\le\kappa\mathbb{E}\|H\|_{\mathrm{HS}}^2 .}
\]

The bridge martingale in Lemma~\ref{lem:bridge} has diffusion
matrix $\nabla v_t(B_t)=-H(X_t^\circ)/t$ by \eqref{eq:hessian}.
It\^o's formula on interior intervals and the Hessian bound imply
$dm(t)=t^{-2}\E\|H\|_{\HS}^2dt$. The mean of $\nabla\log f_t(X_t^\circ)$
vanishes by centering. Its Lipschitz bound and comparison of two
independent copies give $J(X_t^\circ)=O(t^2)$ at zero in the
fixed dimension. Hence $m(0+)=0$ and
\[
 \mathcopy{2D(X)=\int_0^1(1-t)\mathbb{E}\|H\|_{\mathrm{HS}}^2\frac{dt}{t^2},\qquad
 J(X)=\int_0^1\mathbb{E}\|H\|_{\mathrm{HS}}^2\frac{dt}{t^2}.}
\]
For the second identity use finite $J$ and the endpoint assertion
of Lemma~\ref{lem:bridge}. The output has finite $J$ in this case
by conditional projection of the score. Apply the same formulas
to all outputs to prove \eqref{eq:exact}.

Use the positive semidefinite unit top eigenmatrix $B$ constructed
in the proof of Theorem~\ref{thm:bl}. Take $X\sim N(0,I-zB)$
as $z\downarrow0$. The ratio is log-concave
and $D(X)=z^2/4+O(z^3)$, $J(X)=z^2+O(z^3)$. The corresponding output
coefficients acquire factors $\|A_iBA_i^*\|_{\HS}^2$. The two ratios
therefore tend to $\kappa$.
\end{proof}

\section{Geometric data and their extremizers}\label{sec:geo}

Assume from now on that $A_iA_i^*=I$ and $\sum_i c_iP_i=I$.
By an isometry we identify the $i$th output with the range of $P_i$.
Multiplying the input functions of Section~\ref{sec:functions}
by the standard Gaussian densities on these ranges gives the
ordinary Euclidean geometric Brascamp--Lieb inequality \cite{BL}.
Indeed $\sum_i c_i|P_i x|^2=|x|^2$ and $\sum_i c_i\rank P_i=n$.
The identity matrix is fixed by $\mathcal T$. Thus allowing the
covariance to vary is essential.

\subsection{Parameters and statement}
For each pattern of membership in the ranges and kernels of the
$P_i$, take the intersection of the indicated ranges and kernels.
List the nonzero intersections as $H_1,\ldots,H_r$ and let $H_*$
be their joint orthogonal complement. The spaces are orthogonal
and reduce every projection. Write
\[
 \mathcopy{J_j=\{i:P_i|_{H_j}=I\},\qquad S_i=\{j:i\in J_j\},\qquad
 P_{i*}=P_i|_{H_*}.}
\]
In particular $\sum_{i\in J_j}c_i=1$. On $H_*$ define the commutant
$\mathcal C_*=\{B:BP_{i*}=P_{i*}B\ \forall i\}$, identified with
a space of two-tensors. Let
$\mathcopy{K_k=\sum_i c_iP_{i*}^{\otimes k}}$ on the full tensor power.
Use the two gaps
\[
 \mathcopy{\ell_2=1-\|K_2|_{\mathcal C_*^\perp}\|,\qquad \ell_3=1-\|K_3\|.}
\]
Use norm zero on the zero space. Let $\theta$ be the minimum of
$1,\ell_2,\ell_3$ and the following numbers for the available indices.
\begin{equation}\label{eq:theta}
 \mathcopy{1-\sum_{i\in J_j\cap J_k}c_i\quad(j\ne k),\qquad
 1-\left\|\sum_{i\in J_j}c_iP_{i*}\right\|\quad(1\le j\le r).}
\end{equation}
Define
\begin{equation}\label{eq:family}
 \mathcopy{\mathcal E=\left\{N(a,\Sigma)\otimes\nu_1\otimes\cdots\otimes\nu_r:
   a\in H_*,\quad 0\prec\Sigma=\Sigma^*\in\mathcal C_*\right\},}
\end{equation}
where $\nu_j$ is any probability with a Lebesgue density on $H_j$.
A zero-dimensional factor is omitted.

\begin{theorem}[Uniform geometric stability]\label{thm:geo}
For every finite geometric datum, $\copyeq{theta>0}{\theta>0}$ and is unchanged by
amplification. For every $\copyeq{mu=Law(X)}{\mu=\Law(X)}$ of finite entropy put
$\mathcopy{d_*=\inf_{\nu\in\mathcal E}\mathsf{H}^2(\mu,\nu)}$.
There is a numerical constant $C$ such that
\begin{equation}\label{eq:geom}
 \copyeq{d_* <= C Delta(X)/theta}
 {d_*\le C\Delta(X)/\theta .}
\end{equation}
For the functions and $Z$ of Section~\ref{sec:functions}, set
\[
 \copyeq{d_out = inf_(nu in E) sum_i c_i H^2(f_i gamma, pushforward(A_i,nu))}
 {d_{\rm out}=\inf_{\nu\in\mathcal E}\sum_i c_i
        \Hel^2(f_i\gamma,(A_i)_\#\nu).
}
\]
Then
\begin{equation}\label{eq:geomfunc}
 \copyeq{min(1,d_out) <= C (1-Z)/theta}
 {\min(1,d_{\rm out})\le C(1-Z)/\theta .}
\end{equation}
In particular, if $\mathcopy{1-Z\le c\theta}$ for a sufficiently small
numerical $c$, the same bound holds for $d_{\rm out}$ without
truncation. For any fixed copy number, including one, both
inequalities hold with $\ell_2,\ell_3$ computed on symmetric
tensors in that space. The full tensor gaps are independent
of the copy number.
\end{theorem}

The extremizing family is classical. See Bennett, Carbery, Christ
and Tao \cite{BCCT} and Valdimarsson \cite{Val}. In particular,
a common covariance commuting with the projections is compatible
with all the marginals. Bennett and Christ \cite{BC} study Gaussian
stability for exponents strictly between one and two. Ammari
\cite[Theorem~1.4]{Amm} gives a squared Hellinger bound to the full
extremizing family for each fixed extremizable datum.
Ammari and Figalli \cite[Theorem~1.1]{AF} also treat finite data
without optimizers, giving Gaussian approximation under a restriction
on nested critical subspaces. Chen \cite{Chen} gives dimension-uniform
estimates for twisted Young inequalities, including the untwisted case.
On the entropy side, Mergen \cite[Table~I]{Mergen} reports sharp
relative entropy bounds for commuting projections and collapse for
noncommuting data. His noncommuting total variation estimate uses a
transfer from the functional result of \cite{Amm}. Our estimate
controls squared Hellinger distance directly, with no separate cost
for small individual weights.

In Theorem~\ref{thm:geo} the dimensions, ranks, number of maps,
total weight and individual reciprocal weights do not enter
separately. The cutoff in \eqref{eq:geomfunc} matters because the
total weight can be arbitrarily large. To prove the estimates we
first relate all the separation parameters to one operator on
matrices. The low Hermite degrees also enter the argument of
\cite[Theorem~3.13]{Amm}. Our use of them concerns the noise
conditional on each fixed endpoint. This gives a global bound with
one inverse power of the gap. We do not use a quantitative stability
theorem for Brascamp--Lieb inequalities as an input.

Section~\ref{sec:path} treats the Gaussian factor using an affine
approximation theorem for heat scores. The proof of this theorem,
including a uniform estimate near the terminal time, is in
Appendix~\ref{sec:heat}. Section~\ref{sec:cover} treats dependence
between the independent factors and the Gaussian factor.
Section~\ref{sec:mixed} combines the bounds and passes to the
integral inequality.

\begin{proof}[Positivity and amplification of the parameters]
For each $k\ge1$, $\mathcopy{K_k\preceq I}$ by retaining just one position in
each tensor of projections. Equality on a vector forces every
one-position projection to agree on that vector with the corresponding
all-position projection, since the differences are positive and all
weights are positive. In degree two this says $P_{i*}B=BP_{i*}$,
so the fixed space is $\mathcal C_*$. In degree three suppose a
nonzero tensor $v$ is fixed. Then
$P_{i*}^{(1)}v=P_{i*}^{(2)}v=P_{i*}^{(3)}v$, with superscripts
indicating the position. For a product of two projections on the
first position, move the right one to position two and the left
one to position three. Interchanging their order gives the same
tensor, by assigning the same positions to the two operators.
Thus all commutators in the first position annihilate $v$.
The span of contractions of $v$ in its last two positions is a
nonzero invariant subspace of $H_*$, by the same movement identity.
On it the projections commute and hence have a joint eigenvector,
contrary to the definition of $H_*$.

The first gaps in \eqref{eq:theta} are positive since the patterns
are distinct and have weight one. Equality in the second operator
norm would give a unit vector in all the ranges indexed by $J_j$
and, by geometricity, in the kernels of the other projections.
This is again impossible in $H_*$. Under amplification each
intersection is amplified, and $K_k$ becomes $\mathcopy{K_k\otimes I_{l^k}}$
after permuting indices. This proves the assertions for full tensor
powers. The symmetric version will only be used for a fixed space.
\end{proof}

\subsection{The quadratic gap controls the higher degrees}

The tensor parameters above reduce to one spectral calculation.
On the whole space let $\mathcal K=\sum_i c_i P_i^{\otimes2}$,
$\mathcal C=\ker(I-\mathcal K)$, and set
$\lambda=1-\|\mathcal K|_{\mathcal C^\perp}\|$.
This removes all commuting matrices before taking the norm, in
contrast to $g$ in Section~\ref{sec:channels}.

\begin{proposition}\label{prop:angles}
With the zero-space conventions above,
\begin{equation}\label{eq:quadtheta}
 \copyeq{ell_3 >= (3/128) ell_2, (3/128) lambda <= theta <= lambda}
 {\ell_3\ge(3/128)\ell_2,\qquad
 (3/128)\lambda\le\theta\le\lambda.}
\end{equation}
The first bound holds on full tensor powers, and also when the
two gaps are both taken on symmetric tensors.
\end{proposition}

\begin{proof}
Suppose $H_*$ is nonzero. Let $G$ be the closed subgroup of the
orthogonal group of $H_*$ generated by $I-2P_{i*}$. Let $F_{12}$
be the space of three-tensors fixed by the simultaneous action of
$G$ in the first two positions, and define $F_{13}$ similarly.
The fixed pair is precisely the commutant, by the identification
with matrices. For a three-tensor $T$ put
$d=\max(\operatorname{dist}(T,F_{12}),\operatorname{dist}(T,F_{13}))$.
For $g,h\in G$, the operators $g_1g_2$ and $h_1h_3$ and their
inverses each move $T$ by at most $2d$. Their commutator acts
by $[g,h]=ghg^{-1}h^{-1}$ in the first position alone. Hence
$\|([g,h]_1-I)T\|\le8d$.

Every irreducible constituent of the complexified representation on
$H_*$ has dimension $m\ge2$. On an invariant line the generating
reflections would act by signs, and a real or imaginary part would
give a common real eigenvector. On each irreducible constituent
the average of $[g,h]$ over normalized Haar measures is $I/m^2$.
Indeed averaging $ghg^{-1}$ gives $(\tr h)I/m$ by Schur's lemma.
The remaining average is scalar and has trace $1/m$, since
$\int|\tr h|^2dh=1$ by taking the trace of the averaging projection
onto invariant endomorphisms. Consequently the mean squared movement
is at least $3\|T\|^2/2$, so
\begin{equation}\label{eq:angle}
 \mathcopy{d^2\ge(3/128)\|T\|^2 .}
\end{equation}
For a symmetric tensor the two distances coincide. On either pair
$I-K_3$ dominates $I-K_2$ acting on that pair, by dropping the
remaining projection in the positive sum defining $K_3$. Apply
the quadratic gap on each pair. For symmetric $T$ the slices are
symmetric matrices, so the symmetric quadratic gap suffices.

On $\mathcopy{H_j\otimes H_j}$ the full operator $\mathcal K$ is the identity.
On $\mathcopy{H_j\otimes H_k}$ for distinct blocks it is multiplication by the
overlap weight. On $\mathcopy{H_j\otimes H_*}$ it is the identity on the first
factor tensored with $\sum_{i\in J_j}c_iP_{i*}$, and similarly in
the reverse order. Thus $\lambda=\min(\ell_2,\xi)$, where $\xi$
is the minimum of one and the available quantities in
\eqref{eq:theta}. This proves the other bounds, also if $H_*=0$.
\end{proof}

\subsection{Optimal order and the effect of a second copy}\label{sec:doublegap}

Let $\lambda_{\rm s}$ denote the gap defining $\lambda$ with the
operator restricted to symmetric matrices, again removing its fixed
space. If all the projections are zero or the identity, every law is
an extremizer. We exclude that case in the next result.

\begin{proposition}\label{prop:doubling}
For a nontrivial geometric datum the local and global constants satisfy
\begin{equation}\label{eq:localorder}
 \copyeq{1/(2 lambda) <= lim_(h to 0+) sup_(l>=1,0<Delta<=h) d_*/Delta <= sup_(l>=1,Delta>0) d_*/Delta <= C/lambda}
 {\frac{1}{2\lambda}\le
  \lim_{h\downarrow0}\ \sup_{\substack{l\ge1\\0<\Delta\le h}}
    \frac{d_*}{\Delta}\le \sup_{\substack{l\ge1\\\Delta>0}}
    \frac{d_*}{\Delta}\le\frac C\lambda .}
\end{equation}
The lower bound already holds with two copies and centered Gaussian
inputs. For one copy replace $\lambda$ by $\lambda_{\rm s}$
and take only $l=1$. For the integral inequality one has the same
bounds with $\Delta$ replaced by $1-Z$ and $d_*$ by
$\min(1,d_{\rm out})$, provided at least one nonzero output
has weight strictly less than one.
\end{proposition}

\begin{proof}
The upper bounds follow from Theorem~\ref{thm:geo} and
Proposition~\ref{prop:angles}. Indeed the block calculation for
$\lambda$ is unchanged on symmetric matrices if the two transposed
off-diagonal blocks are paired. For the lower bounds first work in
a fixed space. Put $\alpha=1-\lambda_{\rm s}$, choose a symmetric
unit Hilbert--Schmidt eigenmatrix $B\perp\mathcal C$ with eigenvalue
$\alpha$, and write
\[
 \mathcopy{\mu_z=N(0,I+zB),\qquad B_i=A_i B A_i^*,\qquad
   \sum_i c_i\|B_i\|_{\HS}^2=\alpha.}
\]
Such a direction exists since a proper nonzero projection fails to
commute with some symmetric matrix. For small $z$ the Gaussian
entropy formula gives $\Delta(\mu_z)=(1-\alpha)z^2/4+O(|z|^3)$.
In $L^2(\gamma)$,
\begin{equation}\label{eq:tangentexp}
 \copyeq{sqrt(d mu_z/d gamma) = 1 + z w_B + O(z^2), w_B = (x^T B x - tr B)/4, norm(w_B)^2 = 1/8}
 {\sqrt{d\mu_z/d\gamma}=1+z w_B+O(z^2),\qquad
 w_B(x)=\frac{x^*Bx-\tr B}{4},\qquad \|w_B\|_2^2=\frac18 .}
\end{equation}
The Gaussian Taylor expansions here are in fixed dimension. The
derivatives through order three are bounded by a polynomial times
$\exp(|x|^2/8)$ in a sufficiently small parameter neighborhood.

We claim $d_*(\mu_z)=z^2/8+o(z^2)$. The standard Gaussian gives
the upper bound. Consider any competing product with distance
$O(|z|)$ to $\mu_z$. By contraction each factor has distance
$O(|z|)$ to its standard Gaussian. On $H_*$ this bounds the mean
and covariance perturbations by $O(|z|)$, by the Gaussian affinity
formula in Section~\ref{sec:path}. The first-order change of its
square root ratio is linear plus a commuting centered quadratic.
On each $H_j$ the whole change is a function of that block alone.
All products of two or more changes have $L^2$ norm $O(z^2)$
by independence. The vector $w_B$ is orthogonal to the linear
and commuting directions, and to every function of a single $H_j$,
since the corresponding diagonal block of $B$ vanishes. Testing the
difference against $w_B$ proves the claim, without regularity of
the competing factors. The joint quotient therefore tends to
$1/(2\lambda_{\rm s})$.

The matching perturbation for the integral problem, including
the degenerate case $\alpha=0$, is given for general Gaussian
channels in Section~\ref{sec:functionalall}.

Finally the full operator commutes with transposition. A maximizing
direction off its fixed space may therefore be chosen symmetric or
skew-symmetric. In the latter case tensor it with a nonzero skew
matrix of order two, and in the former with $I_2$. The result,
after normalization, is a symmetric eigenmatrix in the two-copy
space with the same eigenvalue. Thus the symmetric gap of two
copies is exactly $\lambda$, which proves \eqref{eq:localorder}.
\end{proof}

\begin{example}[A loss visible only on parallel inputs]\label{ex:skew}
Let $0<u<1/4$, $w=(1-u)/3$ and set
\[
 \mathcopy{Z_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 X_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad J_0=Z_0 X_0.}
\]
On $\R^2\otimes\R^2$ take the four symmetric involutions
\[
 \mathcopy{R_1=Z_0\otimes I,\qquad R_2=X_0\otimes I,\qquad
 R_3=J_0\otimes J_0,\qquad R_4=I\otimes Z_0.}
\]
Use both projections $(I\pm R_j)/2$ with weight $w$ for $j\le3$
and $u$ for $j=4$. The first two involutions anticommute, so
there is no common eigenvector. Each of the sixteen matrices
$U\otimes V$ with $U,V\in\{I,Z_0,X_0,J_0\}$ commutes or
anticommutes with each $R_j$. Its eigenvalue for $I-\mathcal K$
is the total weight of the involutions with which it anticommutes,
because the two projections together send $B$ to $(B+R_jBR_j)/2$.
Commuting with the first two requires $U=I$, and then the third
requires $V=I$ or $J_0$. Thus only scalars commute with all four.
The skew direction $I\otimes J_0$ has gap $u$, while the symmetric
direction $I\otimes Z_0$ has gap $w$. All other nonfixed directions
in this basis have gap at least $w$. Hence
\begin{equation}\label{eq:skewgap}
 \copyeq{lambda_s = (1-u)/3 for one copy, lambda = u for two or more copies}
 {\lambda_{\rm s}=(1-u)/3,\qquad \lambda=u.}
\end{equation}
In particular the global joint coefficient stays bounded on one
copy by Theorem~\ref{thm:geo}. On two copies it grows as
$1/u$, even if the lower bound is tested only near equality.
\end{example}

\subsection{A local estimate for the marginal distances}
We state a transfer bound also suited to the discrete coordinates
needed below. Let $Q$ be a probability and $T_i$ be probability
kernels with $Q_i=QT_i$. Write $T_i u$ for conditional averaging
of an output function given the input. Suppose
\[
 \mathcopy{\delta(P)=D(P\Vert Q)-\sum_i c_iD(P_i\Vert Q_i)\ge0}
\]
for all $P$ of finite entropy, where $P_i=PT_i$. Measurable maps
are included by using point masses. For integrable $a_i\ge0$,
\begin{equation}\label{eq:kerndual}
 \mathcopy{\int\exp\left(\sum_i c_i T_i\log a_i\right)dQ
       \le\prod_i\left(\int a_i\,dQ_i\right)^{c_i} .}
\end{equation}
For bounded $a_i$ bounded away from zero normalize and integrate
the log of the normalized integrand as in \eqref{eq:duality}.
In general the positive log parts are integrable. Truncate
above and below, use monotone convergence for each log part and
apply Fatou's lemma. We allow $-\infty$ in a conditional logarithm.

\begin{lemma}\label{lem:transfer}
Put $\epsilon=\Hel^2(P,Q)$. For $\epsilon+\delta(P)\le1/4$,
\begin{equation}\label{eq:transfer}
 \copyeq{sum_i c_i H^2(P_i,Q_i) <= 4 epsilon + 6 delta(P)}
 {\sum_i c_i\Hel^2(P_i,Q_i)\le4\epsilon+6\delta(P).}
\end{equation}
\end{lemma}

\begin{proof}
Let $f=dP/dQ$, $f_i=dP_i/dQ_i$, and
$h=\exp(\sum_i c_i T_i\log f_i/2)$. By \eqref{eq:kerndual},
$\|h\|_2\le1$.
By Jensen under $P$,
$\langle\sqrt f,h\rangle\ge\exp(-\delta(P)/2)$.
Indeed the logarithm of $h/\sqrt f$ is integrable under $P$ by
finiteness of the entropies, and only the support of $P$ is needed.
Consequently $\|\sqrt f-h\|_2^2\le\delta(P)$ and
$1-\|h\|_2^2\le\delta(P)$. Therefore
\[
 \mathcopy{1-\epsilon-\tfrac32\delta(P)
 \le\int h\,dQ
 \le\prod_i\left(\int\sqrt{f_i}\,dQ_i\right)^{c_i}
 \le\exp\left(-\tfrac12\sum_i c_i\mathsf{H}^2(P_i,Q_i)\right).}
\]
The first inequality uses the identity for $\|1-h\|_2^2$ and the
triangle inequality, the second uses duality again. Take negative
logarithms and use $-\log(1-x)\le2x$ on $[0,1/2]$.
\end{proof}

For geometric data and $Q=\nu\in\mathcal E$ the relative entropy
deficit is unchanged by the choice of reference whenever the terms
are finite. On $H_*$ translate and apply a positive definite linear
map commuting with the projections. Its log determinant equals the
weighted sum of the log determinants of its restrictions, by tracing
its logarithm against $\sum_i c_iP_{i*}=I$. The quadratic terms also
cancel. Each factor on $H_j$ occurs with total weight one.
For use with arbitrary factors of $\nu$, one can approximate their
density ratios relative to the standard Gaussians by bounded ratios
bounded away from zero and normalize. The deficit for $\mu$ against
each such reference equals $\Delta(X)$, and the relative inequality
for any finite-entropy law against the approximating reference follows
by the same cancellation. Passing to the limit gives the local
bound whenever $\Hel^2(\mu,\nu)+\Delta(X)<1/4$.

\subsection{Excess after a bounded change of scale}
The following estimate applies both to a Brownian path and to a path
with additional finite-valued observations. Assume the relative
entropy inequality of Lemma~\ref{lem:transfer}. On a real separable
Hilbert space let $P_i$ be orthogonal projections with
$\sum_i c_iP_i=I$. They act on the values of a signal $V$, and need
not act on the sample space. Let $V_i$ be functions of the respective
observations $Y_i$. Set $\chi(s)=s/(1+s)$ for $s\ge0$ and write
\[
 \mathcopy{b=|V|^2,\quad a_i=|P_iV|^2,\quad H=\chi(b),\quad
 h=\mathbb{E}_P H,\quad e=\sum_i c_i\mathbb{E}_P|P_iV-V_i|^2.}
\]
Then for $h$ smaller than a universal constant,
\begin{equation}\label{eq:excess}
 \copyeq{0 <= E_P [sum_i c_i chi(a_i)-chi(b)] <= C(delta(P)+e+h^2)}
 {0\le L:=\E_P\left[\sum_i c_i\chi(a_i)-\chi(b)\right]
           \le C\big(\delta(P)+e+h^2\big).}
\end{equation}
The same upper bound holds for the excess with $\chi(s)$ replaced by
$1-e^{-s}$ inside the expectation.

\begin{proof}
Put $u_i=a_i/(1+b)$, $\rho_i=\chi(a_i)$, $\tilde\rho_i=\chi(|V_i|^2)$.
Then
\begin{equation}\label{eq:rhos}
 \mathcopy{\sum_i c_i u_i=H,\quad 0\le u_i\le\rho_i\le H,\qquad
 \rho_i-u_i=\rho_i(H-u_i).}
\end{equation}
In particular $L\ge0$. Given the sample, generate a sign $J$ of
conditional mean $(H-h)/2$. Under $P$ the sign is fair. Conditioning
the entropy inequality on the sign and using the chain rule gives
\[
 \mathcopy{\sum_i c_i\mathcal{I}_P(J;Y_i)
 \le \delta(P)+\mathbb{E}_P\phi(H-h),\qquad
 \phi(x)=\tfrac12\sum_{\pm}(1\pm x/2)\log(1\pm x/2).}
\]
Here $\phi''(x)=1/(4-x^2)$, so
$\E_P\phi(H-h)\le\E_P\phi(H)+Ch^2$.
For $G_H(x)=\phi(x)+(H-x)\phi'(x)$ the tangent inequality at
$\tilde\rho_i$, measurable in $Y_i$, gives
\[
 \mathcopy{\mathcal{I}_P(J;Y_i)\ge \mathbb{E}_P[G_H(\tilde\rho_i)-h\phi'(\tilde\rho_i)].}
\]
On $[0,H]$ one has
$G_H''(x)=-\phi''(x)+(H-x)\phi'''(x)\le-1/12$.
Comparing with the chord from zero to $H$ and using
$\phi(H)\ge H^2/8$ gives
\[
 \mathcopy{G_H(\rho_i)-(u_i/H)\phi(H)
 \ge c\{\rho_i(H-\rho_i)+H(\rho_i-u_i)\}
 =c(\rho_i-u_i)(1+H-\rho_i),}
\]
with the quotient term set to zero for $H=0$.

Write $d_i=|P_iV-V_i|$. Since $x\mapsto\sqrt{\chi(|x|^2)}$
is $1$-Lipschitz,
\[
 \mathcopy{|\tilde\rho_i-\rho_i|\le\min(2d_i,2\sqrt{\rho_i}\,d_i+d_i^2).}
\]
The second derivatives of $G_H$ are bounded on $[0,1]$ and
$G'_H(\rho_i)=(H-\rho_i)\phi''(\rho_i)$. Thus the replacement of
$\rho_i$ by $\tilde\rho_i$ in the weighted sum costs at most
$C(\sqrt{eL}+e)$ in expectation. Here we used
$\sum_i c_i\E_P\rho_i(H-\rho_i)^2\le L$ from \eqref{eq:rhos}.
Also $\sum_i c_i\E_P\tilde\rho_i\le2(h+L+e)$.
Together these inequalities give
$cL\le\delta(P)+C(\sqrt{eL}+e+h^2+hL)$, proving \eqref{eq:excess}.

For the exponential version, the nonnegative excess equals
$\sum_i c_i\int_0^1 a_i(e^{-sa_i}-e^{-sb})\,ds$.
For $0\le x\le y$ one has
$e^{-x}-e^{-y}\le C((1+x)^{-2}-(1+y)^{-2})$ by integrating
$e^{-z}\le C(1+z)^{-3}$. Use $\chi'(z)=(1+z)^{-2}$ to conclude.
\end{proof}

\section{Variable covariance on the Gaussian factor}\label{sec:path}

Throughout this section $r=0$. Put $\ell=\min(\ell_2,\ell_3)$,
allowing the symmetric versions of the gaps. We first reduce the
global estimate to one statement about the heat equation. This
statement involves no weights and no estimate of principal angles.

\subsection{What is visible in bridge noise}

Write $\mu=f\gamma$, $\Delta=\Delta(X)$ and $\mathcal H_s$ for
convolution with $N(0,sI)$. On the coordinate path space let
$Q$ be Wiener measure and $dP=f(B_1)dQ$. With
$f_i=d\Law(A_iX)/d\gamma$, put
\[
 \mathcopy{\begin{array}{ll}
 F_t=\mathcal H_{1-t} f(B_t),&
 v_t=\nabla\log\mathcal H_{1-t}f(B_t),\\
 F_{it}=\mathcal H_{1-t}f_i(A_iB_t),&
 u_{it}=A_i^*\nabla\log\mathcal H_{1-t}f_i(A_iB_t).
\end{array}}
\]
Gradients act on the spatial argument before evaluation. The
drift of the projected bridge, lifted to the original space, is
$\mathcopy{u_{it}=\E_P[P_iv_t\mid A_iB_t]}$ by the conditional mean
formula of Lemma~\ref{lem:bridge}. Hence that lemma gives
\begin{equation}\label{eq:pathloss}
 \mathcopy{2\Delta=\mathbb{E}_P\int_0^1\sum_i c_i|P_iv_t-u_{it}|^2dt .}
\end{equation}
Indeed the cross terms cancel by conditional expectation and
$\sum_i c_iP_i=I$. This argument requires just finite entropy.
\begin{proposition}\label{prop:affine}
For $\copyeq{r=0}{r=0}$ let $X\sim\mu$ and $Z\sim\gamma$ be independent.
Write $v_s(x)$ for the drift in Lemma~\ref{lem:bridge}. Then
\begin{equation}\label{eq:affnoise}
 \copyeq{ell int_0^1 E_X inf_(b,A) E_Z |v_s(sX+sqrt(s(1-s)) Z)-b-AZ|^2 ds <= 2 Delta(X)}
 {\ell\int_0^1\E_X\inf_{b,A}\E_Z
     |v_s(sX+\sqrt{s(1-s)}Z)-b-AZ|^2\,ds\le2\Delta(X),}
\end{equation}
where $b$ is arbitrary and $A=A^*\in\mathcal C_*$. Both may
depend on $s$ and $X$.
\end{proposition}

\begin{proof}
At fixed $s,X$ relax the projected drift to an arbitrary function
of $P_i Z$ with values in the range of $P_i$.
For the degree $k$ Hermite coefficient $T_k$ of the vector field
as a function of $Z$, normalized by the $L^2$ isometry, the sum of
the optimal squared errors in this degree is
\[
 \mathcopy{\sum_i c_i\|(P_i\otimes I^{\otimes k}-P_i^{\otimes(k+1)})T_k\|^2
              =\langle T_k,(I-K_{k+1})T_k\rangle .}
\]
The tensors are symmetric in all $k+1$ positions because the
field is a gradient. Indeed integrate the equality of mixed
derivatives against the Gaussian density times a Hermite polynomial
of degree $k-1$. The adjoint Gaussian derivatives raise the degree
by one and exchange the vector index with a polynomial index.
Cutoff errors vanish by square integrability, valid for almost every
$s,X$. The constant term has no loss. The linear term loses at least
$\ell$ times the squared norm off the commuting symmetric matrices.
Higher terms lose at least $\ell$ times their squared norms by the
cubic gap. Sum and integrate.
\end{proof}

\subsection{A criterion in terms of the heat score}\label{sec:ranks}

Let $\mathcal S$ be the symmetric matrices commuting with a
family of orthogonal projections in $\R^k$. The family may be empty.
Write $\mathcal N_{\mathcal S}$ for all nondegenerate Gaussians
with covariance in $\mathcal S$. For a probability density $p$
put $p_s=\mathcal H_s p$ and define
\begin{equation}\label{eq:heatres}
 \copyeq{R_s(x)=inf_(a in R^k,A in S) E_Z |grad log p_s(x+sqrt(s) Z)-a-AZ|^2, R_S(p)=integral_0^infinity integral p R_s dx ds}
 {\begin{aligned}
 R_s(x)&=\inf_{a\in\R^k,\,A\in\mathcal S}
       \E_Z|\nabla\log p_s(x+\sqrt s Z)-a-AZ|^2,\\
 \mathcal R_{\mathcal S}(p)&=\int_0^\infty\int p(x)R_s(x)\,dx\,ds .
 \end{aligned}}
\end{equation}
The noise $Z$ is standard normal. The coefficients can vary with
both $s$ and $x$. For the empty family use $\mathcal R(p)$.
In that case allowing all matrices gives the same value by
symmetry of the first Hermite coefficient of a gradient.

\begin{theorem}[Affine approximation of heat scores]\label{lem:heat}
Let $p$ have finite entropy relative to the standard Gaussian.
Let $q$ be a closest member of $\mathcal N_{\mathcal S}$ in
Hellinger distance, with covariance $V$ satisfying
$\mathcopy{I/2\preceq V\preceq2I}$. There are numerical constants
$\mathcopy{c,C>0}$ such that
\begin{equation}\label{eq:coercive}
 \copyeq{H^2(p,q) <= c implies H^2(p,q) <= C R_S(p)}
 {\Hel^2(p,q)\le c\quad\Longrightarrow\quad
        \Hel^2(p,q)\le C\mathcal R_{\mathcal S}(p).}
\end{equation}
The constants are independent of $k$ and of the projections.
\end{theorem}

The proof occupies Appendix~\ref{sec:heat}. If the covariance
of the closest Gaussian is arbitrary, one can instead compute
the right side after making that Gaussian standard. This is a
choice of coordinates for the test, not an invariance property
of $\mathcal R_{\mathcal S}$.

\begin{proof}[Proof of \eqref{eq:geom} for the Gaussian factor]
First choose a closest compatible Gaussian. To justify existence,
consider a Gaussian with covariance eigenvalues $s_j$ and mean
coordinates $a_j$ in the same eigenbasis. Its affinity with
$\gamma$ is
\[
 \mathcopy{\prod_j\left(\frac{2\sqrt{s_j}}{1+s_j}\right)^{1/2}
                 \exp\left(-\sum_j\frac{a_j^2}{4(1+s_j)}\right).}
\]
This tends to zero along any sequence of parameters escaping every
compact set in the space of means and positive definite covariances.
The square root ratios then converge weakly to zero in $L^2(\gamma)$
by testing bounded functions and using density. A maximizing sequence
for affinity with $\mu$ thus has a convergent subsequence in the
parameter space. The maximum is positive and the commutation
conditions are closed there.
Move a closest Gaussian to $\gamma$ by translation and the inverse
square root of its covariance. The latter commutes with each $P_i$,
so the change preserves $\mathcal E$, $d_*$ and $\Delta$.
Indeed the log determinants in the entropy changes cancel by
$\sum_i c_iP_i=I$, and the Gaussian quadratic terms cancel too.

Take $\mathcal S$ to be the symmetric part of $\mathcal C_*$.
For $s=(1-t)/t$ the density of $B_t$ is $t^{-k}p_s(\cdot/t)$
in dimension $k$, and $v_t$ is its score relative to $N(0,tI)$.
Consequently
\[
 \mathcopy{v_t(t x+\sqrt{t(1-t)}Z)
       =t^{-1}\nabla\log p_s(x+\sqrt s Z)+x+\sqrt s Z .}
\]
The last two terms are allowed in the fit. Since $|ds|=dt/t^2$,
the integral in \eqref{eq:affnoise} is precisely
$\mathcal R_{\mathcal S}(p)$ in the normalized coordinates.
Proposition~\ref{prop:affine} and Theorem~\ref{lem:heat} therefore give
\begin{equation}\label{eq:local}
 \copyeq{d_* <= c implies d_* <= C Delta/ell}
 {d_*\le c\quad\Longrightarrow\quad d_*\le C\Delta/\ell .}
\end{equation}
The radius $c$ is independent of the gap.
The distance of $X_t^\circ$ to the compatible family is continuous
on $[0,1]$ by strong $L^1$ continuity of the ratios, including
convergence to one at zero. This follows first on bounded continuous
ratios and then by $L^1$ contraction. If the squared distance,
starting at zero, reaches $c$, then \eqref{eq:local} applied there
and \eqref{eq:integralloss} give $\Delta(X)\ge c'\ell$. In that
case use $d_*\le2$. Otherwise apply \eqref{eq:local} at the endpoint.
\end{proof}

\subsection{A Gaussian determined by the first two moments}
The preceding result chooses a Gaussian by minimization. A different
question is whether one can prescribe its mean and covariance.
A small amount of mass far from the origin can affect the moments
without a comparable change in Hellinger distance.

Let $\Pi_{\mathcal C}$ denote Hilbert--Schmidt projection onto
$\mathcal C_*$. Center and apply $\bar\Sigma^{-1/2}$, where
$\bar\Sigma=\Pi_{\mathcal C}\Cov X$. Indeed $\bar\Sigma$ is symmetric,
and the projection onto its least eigenspace commutes with every $P_i$.
The trace on that subspace equals the corresponding trace of $\Cov X$
and is positive. Conjugation by $\bar\Sigma^{-1/2}$ preserves the
commutant and its orthogonal complement. Thus in the new coordinates
$\E X=0$ and $\Pi_{\mathcal C}\Cov X=I$, with $\Delta$ unchanged.

\begin{proposition}\label{prop:upper}
Use these normalized coordinates and the bridge notation of
Section~\ref{sec:path}. Put $s=1-t$ and
$\mathcopy{C_t=s^{-1}\operatorname{Cov}_P(B_1\mid B_t)}$.
If $\mathcopy{C_t\preceq M I}$ almost everywhere for $dt\,dP$ with $\mathcopy{M\ge1}$, then
\begin{equation}\label{eq:upper}
 \copyeq{H^2(mu,gamma) <= C M^2 Delta/ell}
 {\Hel^2(\mu,\gamma)\le CM^2\Delta/\ell.}
\end{equation}
In particular this holds with $\mathcopy{M=\max(1,1/a)}$ if the normalized
Lebesgue density is proportional to $e^{-V}$ with
$V-a|x|^2/2$ convex for $\mathcopy{a>0}$.
\end{proposition}

For the last assertion, the posterior potential has an additional
quadratic term of curvature $t/s$. With $b=a+t/s$, the posterior
log moment generating function at $q$ minus $|q|^2/(2b)$ is concave.
Indeed completing the square gives the logarithm of a Gaussian
convolution of a log-concave function at $q/b$, up to a constant
\cite{Prekopa,BLvar,CCEL}. Its Hessian at zero gives the claim since
$1/(sb)\le M$.

\begin{proof}
Write $K_t=\nabla^2\log\mathcal H_s f(B_t)$ and
$T_t=\nabla^3\log\mathcal H_s f(B_t)$. The Gaussian conditional
density formula gives $C_t=I+sK_t$. With
$L_i(K)=(I-P_i)KP_i$ and $A_t=\sum_i c_i\|L_i(K_t)\|_{\HS}^2$,
we first show
\begin{equation}\label{eq:crossenergy}
 \mathcopy{\int_0^1 s\mathbb{E}_P A_t\,dt\le 2M\Delta .}
\end{equation}
For $u=t/s$ the observation $N_u=\sqrt u X+Z$ has the information
of $B_t$ about the endpoint, by deterministic rescaling. Here $Z$ is
independent standard Gaussian noise. The quantity
\[
 \mathcopy{\sum_i c_i\mathcal{I}(P_i X;N_u)-\mathcal{I}(X;N_u)}
\]
is zero at $u=0$ and bounded above by $\Delta$ by subtracting
the mean conditional deficit. By \eqref{eq:immse} its derivative
is half the weighted sum of the reductions in mean squared prediction
error on additionally observing $P_i X$, less half the original error.
Conditionally on $N_u$, write $Y=X-\E[X\mid N_u]$. Predict $Y$ by
$P_iY+M^{-1}L_i(C_t)P_iY$. The reduction is at least
\[
 \mathcopy{s\operatorname{tr}(P_i C_t)+2s\|L_i(C_t)\|_{\mathrm{HS}}^2/M
              -s\|L_i(C_t)\|_{\mathrm{HS}}^2/M}
\]
by the covariance bound. The traces cancel the original error
after weighting. Use $L_i(C_t)=sL_i(K_t)$ and $du=dt/s^2$ to obtain
\eqref{eq:crossenergy}.

Differentiating the backward heat equation for the logarithm and
using $dB_t=dW_t+v_t\,dt$ under $P$ gives
\[
 \mathcopy{dv_t=K_t\,dW_t,\qquad dK_t=T_t[dW_t]-K_t^2\,dt .}
\]
All these identities hold on interior time intervals. In fact the
heat integrals there are smooth by Gaussian damping, and $K_t$ is
bounded on compact time intervals by the two bounds on $C_t$, one
of which is just positivity. Thus localization in the squared norm
identity for $K$ first gives local square integrability of $T$, then
the unstopped identity. At zero the conditional first and second
moments return to their expectations by reverse martingale convergence
and triviality of the initial germ. This gives $L^1$ convergence of
$C_t$ and then $L^2$ convergence by boundedness. Equivalently the
conditional moments have right-continuous martingale versions there.
The initial values are $K_0=\Cov X-I$ and $v_0=0$.

Set $\mathcopy{G_t=\sum_i c_i\|((I-P_i)\otimes P_i\otimes I)T_t\|^2}$.
Full symmetry gives
\[
 \mathcopy{2G_t\ge\langle T_t,(I-K_3)T_t\rangle\ge\ell_3\|T_t\|^2 ,}
\]
where $K_3$ here denotes the tensor operator of Section~\ref{sec:geo}.
Indeed with the middle index in the range, failure of the full
projection requires the first or last index to lie outside it.
The off-diagonal block of $K_t^2$ is the sum of the two products of
$L_i(K_t)$ with the adjacent diagonal blocks. Both diagonal blocks
are bounded above by $(M-1)I/s$. It follows that
\[
 \mathcopy{\frac{d}{dt}\mathbb{E}_P(s^2 A_t)\ge s^2\mathbb{E}_P G_t-(4M-2)s\mathbb{E}_P A_t.}
\]
By \eqref{eq:crossenergy} there is a sequence tending to one on
which $\E_P(s^2 A_t)$ tends to zero. At zero,
$A_0=\langle K_0,(I-K_2)K_0\rangle\ge\ell_2\|K_0\|_{\HS}^2$
by normalization. Integration therefore gives
\[
 \mathcopy{\|K_0\|_{\mathrm{HS}}^2+\int_0^1s^2\mathbb{E}_P\|T_t\|^2\,dt
 \le 16M^2\Delta/\ell=:D_* .}
\]

Let $\tau$ be the first time the least eigenvalue of $C_t$ is at
most $1/2$, with $\tau=1$ if there is no such time. A hit at zero
is allowed. The drift of $s^2\|K_t\|_{\HS}^2$ is
$s^2\|T_t\|^2-2s\tr(K_t^2 C_t)$.
Before the hit, $\mathcopy{2C_t\succeq I}$, and at a hit
$\|sK_t\|_{\HS}^2\ge1/4$. Stopping first at $\tau\wedge u$ for
$u<1$ and letting $u$ increase to one yields
\[
 \mathcopy{P(\tau<1)\le4D_*,\qquad
 \mathbb{E}_P\int_0^\tau s\|K_t\|_{\mathrm{HS}}^2\,dt\le D_* .}
\]
It\^o isometry for $v_{t\wedge\tau}$ integrated in $t$ bounds
$\E_P\int_0^\tau |v_t|^2dt$ by the same quantity.
The stopped law $dP^\tau=F_\tau dQ$ thus has entropy relative to
$Q$ at most $D_*/2$, by the log likelihood identity up to
$\tau\wedge u$ and lower semicontinuity. Its squared Hellinger
distance to $P$ is at most $2P(\tau<1)$, since the two densities
agree off the hit event and assign the same mass to it.
Apply the triangle inequality and project to the endpoint.
\end{proof}

\subsection{Compatibility of marginals and the moment fit}\label{sec:alignment}

Identify the $i$th observed law $\mu_i$ with the law of $P_iX$
on its range. Two comparisons are useful for passing between
individual approximations and a common one.

\begin{proposition}\label{prop:align}
For all inputs of finite entropy and every compatible Gaussian
$\nu$ with observed laws $\nu_i$,
\begin{equation}\label{eq:js}
 \copyeq{H^2(mu,nu) <= 2 Delta + 4 sum_i c_i H^2(mu_i,nu_i)}
 {\Hel^2(\mu,\nu)\le 2\Delta+4\sum_i c_i\Hel^2(\mu_i,\nu_i).}
\end{equation}
Moreover, the score errors with unrestricted linear terms satisfy
\begin{equation}\label{eq:margres}
 \copyeq{sum_i c_i R(mu_i) <= 8 Delta/ell}
 {\sum_i c_i\mathcal R(\mu_i)\le 8\Delta/\ell .}
\end{equation}
Here $\mathcal R$ is defined by \eqref{eq:heatres} with no projections.
\end{proposition}

\begin{proof}
Indeed, for laws $a,b$ put $m=(a+b)/2$ and
$S(a,b)=(D(a\Vert m)+D(b\Vert m))/2$.
The bounds $\Hel^2/4\le S\le\Hel^2$ follow from the triangle
inequality and $\Hel^2\le D$ for the lower bound, and from
$\log x\le x-1$ and
$(a-b)^2/(2(a+b))\le(\sqrt a-\sqrt b)^2$ for the upper bound.
By expansion of the entropies,
\[
 \mathcopy{S(\mu,\nu)-\sum_i c_i S(\mu_i,\nu_i)
   =\Delta/2-\Delta((\mu+\nu)/2)\le\Delta/2 .}
\]
Here we view $\Delta$ as a function of the law and use $\Delta(\nu)=0$.
To prove \eqref{eq:margres}, choose minimizing coefficients $b_t,A_t$
in \eqref{eq:affnoise} at each $X,t$. These are measurable by
Gaussian integration and orthogonal projection.
For fixed $X$
the function $P_i b_t(X)+P_i A_t(X)P_i Z$ is affine in $P_iZ$.
Its coefficients may use $X$ since the minimum error depends only
on $P_iX$. As $P_iA_t=P_iA_tP_i$, squaring after inserting $P_iv_t$
gives after integration twice the integral in \eqref{eq:pathloss}
and twice the error in
\eqref{eq:affnoise}, hence at most $4\Delta+4\Delta/\ell$.
We used the same change of variables as in the proof of
\eqref{eq:local} on each range separately.
\end{proof}

\begin{corollary}[Log-concave observations]\label{prop:seen}
Suppose just that each $\mu_i$ has a log-concave Lebesgue density
on its range. In the original coordinates let
$\mathcopy{G=N(\E X,\Pi_{\mathcal C}\Cov X)}$ and let $G_i$ denote its
observed laws. Then
\begin{equation}\label{eq:chosen}
 \copyeq{H^2(mu,G) + min(1,sum_i c_i H^2(mu_i,G_i)) <= C Delta/ell}
 {\Hel^2(\mu,G)+\min\left(1,\sum_i c_i\Hel^2(\mu_i,G_i)\right)
       \le C\Delta/\ell .}
\end{equation}
No log-concavity of the joint law is required.
\end{corollary}

\begin{proof}
It suffices to treat $\Delta/\ell$ below a small numerical constant.
Move a closest compatible Gaussian to $\gamma$. The choice $G$ is
equivariant under that change, since congruence by the symmetric
normalizing matrix preserves both the commutant and its orthogonal
complement. We have
\[
 \mathcopy{\epsilon=\Hel^2(\mu,\gamma)\le C\Delta/\ell,\qquad
 \epsilon_i=\Hel^2(\mu_i,\gamma_i)\le\epsilon,\qquad
 \sum_i c_i\epsilon_i\le4\epsilon+6\Delta}
\]
by the Gaussian-factor estimate and Lemma~\ref{lem:transfer}. Here
$\gamma_i$ is standard on the range. Milman's transference theorem
\cite[Theorem~2.1]{Mil}, applied with overlap at least $1/2$, gives
a numerical lower bound for the Cheeger constant of every nonzero
marginal. Cheeger's inequality gives a uniform Poincar\'e constant.

Write $m_i,\Sigma_i$ for the mean and covariance of $\mu_i$. We claim
\begin{equation}\label{eq:smallmarg}
 \mathcopy{|m_i|^2+\|\Sigma_i-I\|_{\HS}^2\le C\epsilon_i.}
\end{equation}
Indeed for $a=\E_{\mu_i}h-\E_{\gamma_i}h$, subtract the Gaussian mean
and factor the difference of densities into the sum and the difference
of their square roots. Cauchy's inequality gives
\[
 \mathcopy{|a|^2\le2\epsilon_i(\Var_{\mu_i} h+\Var_{\gamma_i} h+|a|^2).}
\]
Test first with unit linear functions. The variance bound gives
$\mathcopy{\Sigma_i\preceq CI}$ and $|m_i|^2\le C\epsilon_i$. Then take
$h=x^*D x$ with $D$ symmetric of Hilbert--Schmidt norm one.
Its variance is bounded by $C\E|D x|^2\le C$ under either law.
Duality bounds $\|\Sigma_i+m_i m_i^*-I\|_{\HS}$ by
$C\sqrt{\epsilon_i}$, proving the claim.

The squared norm of the joint mean is $\sum_i c_i|m_i|^2$.
For each symmetric $B$ in the commutant, the pairing of
$\Cov X-I$ with $B$ equals
$\sum_i c_i\langle\Sigma_i-I,P_i B P_i\rangle_{\HS}$, with
$\sum_i c_i\|P_i B P_i\|_{\HS}^2=\|B\|_{\HS}^2$.
Thus $|\E X|^2+\|\Pi_{\mathcal C}\Cov X-I\|_{\HS}^2\le C\Delta/\ell$.
The Gaussian affinity formula, applied jointly and on each range,
bounds $\Hel^2(G,\gamma)+\sum_i c_i\Hel^2(G_i,\gamma_i)$ by the same
order. The triangle inequality finishes the proof.
\end{proof}

\subsection{The infinitesimal constant for polynomial perturbations}

The linearization of Theorem~\ref{lem:heat} with no restrictions on
the covariance has an exact constant at the standard Gaussian. Let
$\mathcal N$ be the family of all nondegenerate Gaussian laws.

\begin{proposition}\label{prop:linearheat}
Let $h$ be a polynomial, bounded below, with zero Gaussian mean.
Write $h_m$ for its homogeneous Hermite components in $L^2(\gamma)$
and $\mathcopy{p_\tau=(1+\tau h)\gamma}$ for sufficiently small
positive $\tau$. Then
\begin{equation}\label{eq:heatcoeff}
 \copyeq{lim R(p_tau)/tau^2 = sum_(m>=3) (m-2)/(2(2m-1)) norm(h_m)^2, lim_(tau to 0+) [inf_G H^2(p_tau,G)]/tau^2 = sum_(m>=3) norm(h_m)^2/4}
 {\begin{aligned}
 \lim_{\tau\downarrow0}\frac{\mathcal R(p_\tau)}{\tau^2}
   &=\sum_{m\ge3}\frac{m-2}{2(2m-1)}\|h_m\|_2^2,\\
 \lim_{\tau\downarrow0}\frac{\inf_{G\in\mathcal N}\Hel^2(p_\tau,G)}{\tau^2}
   &=\tfrac14\sum_{m\ge3}\|h_m\|_2^2 .
 \end{aligned}}
\end{equation}
The optimal factor bounding the second limit by the first is
$\mathcopy{5/2}$ in every positive dimension.
\end{proposition}

\begin{proof}
For the distance, $\sqrt{1+\tau h}=1+\tau h/2+o(\tau)$ in
$L^2(\gamma)$ by domination. The tangent space of the Gaussian
family consists of degrees one and two. A minimizing Gaussian has
mean and covariance changes of order $O(\tau)$ by the affinity
formula. Taylor expansion as in \eqref{eq:tangentexp}, and the
realizability of each tangent vector by a straight line in the
parameters, give the second limit.

For the first let $t=(1+s)^{-1}$, $Y=\sqrt t X+\sqrt{1-t}Z$
with $X,Z$ independent standard Gaussians, and
$\mathcopy{h^{(t)}=\sum_{m\ge1} t^{m/2}h_m}$. By Gaussian conditioning the
ratio of the two heat convolutions at $X+\sqrt s Z$ is
$1+\tau h^{(t)}(Y)$. The reference score is affine in $Z$.
Dividing the score difference by $\tau$ gives
\[
 \mathcopy{\frac{\sqrt t\,\nabla h^{(t)}(Y)}{1+\tau h^{(t)}(Y)} .}
\]
Take its projection off affine functions of $Z$ at fixed $X$.
The denominator is at least $1/2$ by conditional expectation for
small $\tau$. The numerator is bounded by $t$ times a polynomial
in $1+|X|+|Z|$, canceling the singularity of $|ds|=dt/t^2$ after
squaring. The endpoint weight $1+\tau h(X)$
is bounded by another integrable polynomial in $1+|X|$. Thus the limit can be taken under
the integral.

For degree $m$ the gradient is in degree $m-1$ with squared norm
$\mathcopy{m\|h_m\|_2^2}$. Its evaluation at $Y$ places the fraction
$\mathcopy{\binom{m-1}{j}t^{m-1-j}(1-t)^j}$ of this norm in noise degree $j$.
These identities follow by differentiating the normalized Hermite
basis and expanding its generating function on the two independent
variables. Different total degrees remain orthogonal after removing
$j=0,1$. The first two input degrees contribute zero. For $m\ge3$
the coefficient left after integration is
\[
 \mathcopy{m\int_0^1t^{m-1}
  \big(1-t^{m-1}-(m-1)t^{m-2}(1-t)\big)\,dt
     =\frac{m-2}{2(2m-1)} .}
\]
It increases from $1/10$. On one coordinate take the normalized
third Hermite polynomial plus a positive multiple of the fourth.
This is bounded below, and sending that multiple to zero gives
the ratio $5/2$. The limits are taken first at fixed polynomial. The same example
embeds in every dimension. No uniform size for the perturbation
neighborhood follows from this calculation.
\end{proof}

\section{Separating the product factors}\label{sec:cover}

This section allows any number of arbitrary factors alongside a
Euclidean variable. The estimate for separating them has a single
inverse gap at every deficit. It does not require Gaussian stability
on the remaining space.

\subsection{A fractional cover with a Euclidean variable}
Let $D$ take values in a Euclidean space and $R_i$ be projections
there with $\sum_i c_iR_i=I$. Write $D_i=R_iD$ in range coordinates.
Let $X=(X_j)_{j=1}^r$ take values in a product of finite alphabets.
We use $D$ without arguments for a vector in this section.
For subsets $S_i\subseteq[r]$ write $J_j=\{i:j\in S_i\}$ and assume
\begin{equation}\label{eq:separation}
 \mathcopy{\sum_{i\in J_j}c_i=1,\qquad
 \sum_{i\in J_j\cap J_k}c_i\le1-\xi\quad(j\ne k),\qquad
 \sum_{i\in J_j}c_i R_i\preceq(1-\xi)I}
\end{equation}
with $0<\xi\le1$. Empty families of constraints are ignored.
For a joint law $P$ of $K=(D,X)$ and outputs $K_i=(D_i,X_{S_i})$
define the deficit against a reference consisting of a standard
Gaussian and independent positive laws on the alphabets. It is
independent of those positive laws and equals
\begin{equation}\label{eq:mixdelta}
 \mathcopy{\delta(P)=\Delta_D+\sum_i c_i H(X_{S_i}\mid D_i)-H(X\mid D),
 \qquad \Delta_D=D(P_D)-\sum_i c_iD(P_{D_i}).}
\end{equation}
Assume $D(P_D)<\infty$. Opening conditional entropies in order and
enlarging each past to $(D,X_{<j})$ gives $\delta(P)\ge\Delta_D\ge0$.
In dimension zero this is Shearer's inequality \cite{Shearer}.

\begin{theorem}[Separation]\label{thm:cover}
There are probability laws $B_j$ on the alphabets such that
\begin{equation}\label{eq:cover}
 \copyeq{H^2(P,P_D times product_j B_j) <= C delta(P)/xi}
 {\Hel^2\left(P,P_D\otimes\bigotimes_j B_j\right)
       \le C\delta(P)/\xi.}
\end{equation}
The same estimate in infimum holds on Euclidean blocks of a law
with finite entropy relative to the standard Gaussian.
\end{theorem}

The factors $B_j$ can be chosen freely. In the commuting case,
stability in relative entropy to the product of the marginals
can have larger constants \cite{Mergen}. For example, omit $D$, let
$r$ be even and use all sets of size $r/2$ with equal weights summing
to two. We may take $\xi=1/2$. If all coordinates are the same fair
bit, the deficit is $\log 2$, while the entropy relative to the
product of the marginals is $(r-1)\log2$.

\subsection{Reversal symmetry and a second variation}
First let $X$ be a sign vector and $\nu$ the uniform sign law.
Fix an orthogonal involution $J$ commuting with every $R_i$.
For laws invariant under $(D,X)\mapsto(JD,-X)$ we claim
\begin{equation}\label{eq:signs}
 \copyeq{xi H^2(P,P_D times uniform) <= C delta(P)}
 {\xi\Hel^2(P,P_D\otimes\nu)\le C\delta(P).}
\end{equation}

For fixed data and $\lambda>0$, take a minimizing sequence of
invariant laws of finite entropy for
$\mathcopy{\delta(P)-\lambda\xi\mathsf{H}^2(P,P_D\otimes\nu)}$, which is bounded below.
Write $P$ for a member of the sequence. Uniformly over invariant
functions $g$ with $|g|\le1$,
\begin{equation}\label{eq:variation}
 \mathcopy{\sum_i c_i\operatorname{Var}(\mathbb{E}[g\mid K_i])\le\operatorname{Var}(g)+o(1).}
\end{equation}
Indeed vary $P$ on its support by $1\pm s(g-\E g)$, $0<s<1/4$.
Both laws are admissible, and the Hellinger square is convex in $P$
by joint convexity. The average increase in relative entropy is
$s^2\Var(g)/2+O(s^4)$. For a marginal, replace $g$ by the corresponding
conditional expectation. The remainders are uniform by boundedness.
Take $s$ tending to zero so that the distance in value to the infimum
is $o(s^2)$. The finite total weight is fixed in this limit.
Thus \eqref{eq:variation} follows. It suffices to prove
\eqref{eq:signs} up to $o(1)$ on this sequence with a numerical $C$
independent of $\lambda$. Taking $\lambda<1/C$ then proves that the
infimum is nonnegative.

Set $[0]=\varnothing$, $X_{<j}=(X_1,\ldots,X_{j-1})$ and
\[
 \mathcopy{a_j=\mathbb{E}[X_j\mid D,X_{<j}],\qquad
 b_{ij}=\mathbb{E}[X_j\mid D_i,X_{S_i\cap[j-1]}]\quad(j\in S_i).}
\]
The functions can be chosen odd under the involution. By the chain
rule and binary Pinsker,
\begin{equation}\label{eq:binaryloss}
 \mathcopy{\sum_i c_i\sum_{j\in S_i}\mathbb{E}(a_j-b_{ij})^2\le2(\delta(P)-\Delta_D).}
\end{equation}
The corresponding sum of relative entropies of the full conditional
sign laws against the partial ones is exactly $\delta(P)-\Delta_D$.

Let $0<t\le t_0\le1$ and put
\[
 \mathcopy{U_j=\sqrt t\,a_j,\quad B_A=\sum_{j\in A}U_j^2,\quad H_A=\chi(B_A),
 \quad h_A=\mathbb{E} H_A,\quad H_0=H_{[r]},\quad h=h_{[r]}.}
\]
We choose $t$ so that $h\le h_0\le1/12$ and
\begin{equation}\label{eq:choose}
 \mathcopy{h\ge c\min(t_0,h_0)\mathsf{H}^2(P,P_D\otimes\nu).}
\end{equation}
Indeed $\mathcopy{\mathsf{H}^2(P,P_D\otimes\nu)\le C\mathbb{E}\min(1,\sum_j a_j^2)}$.
To see this, use the original $D$ and the original conditional sign laws up to and including
the first step at which the accumulated squares reach one. Use fair
independent signs afterwards. The modified law has squared Hellinger
distance to $P$ at most twice the hitting probability by coupling.
Its entropy relative to $\mathcopy{P_D\otimes\nu}$ is at most twice the displayed
expectation, since the entropy of a sign of mean $a$ relative to the
fair law is at most $a^2$ and the overshoot is at most one.
Use the triangle inequality. Now take $t=t_0$ if $h\le h_0$ there,
and otherwise take $t$ with $h=h_0$ by continuity.

\subsection{Intersecting the cover}
We show
\begin{equation}\label{eq:second}
 \mathcopy{\mathbb{E} H_0^2\le C\big((t+h)h+t\delta(P)/\xi\big)+o(1).}
\end{equation}
Fix $A\subseteq[r]$ and write
\[
 \mathcopy{\rho_i=H_{A\cap S_i},\quad r_i=\mathbb{E}\rho_i,\quad
 u_i=B_{A\cap S_i}/(1+B_A),\quad
 e_A=t\sum_i c_i\sum_{j\in A\cap S_i}\mathbb{E}(a_j-b_{ij})^2 .}
\]
These variables satisfy \eqref{eq:rhos} with $H_A$ in place of $H$.
Set
\[
 \mathcopy{L_A=\sum_i c_i r_i-h_A,\quad M_A=\sum_i c_i r_i^2-h_A^2,\quad
 Z_A=h_A L_A-M_A=\sum_i c_i r_i(h_A-r_i).}
\]
Both $L_A$ and $Z_A$ are nonnegative. We need an estimate with a
fixed coefficient on $M_A$, which can have either sign.

Let $\tilde\rho_i$ be $\rho_i$ computed using $b_{ij}$ in place of
$a_j$. Unlike $\rho_i$ it is observable from $K_i$. By
\eqref{eq:variation} applied to the invariant function $H_A$ and least
squares approximation,
\[
 \mathcopy{\sum_i c_i\{2\operatorname{Cov}(H_A,\tilde\rho_i)-\operatorname{Var}(\tilde\rho_i)\}
                  -\operatorname{Var}(H_A)\le o(1).}
\]
Write $D_A$ for the left hand side with $\rho_i$ instead.
The uncentered expression satisfies the pointwise identity
\begin{equation}\label{eq:uncentered}
 \mathcopy{\sum_i c_i(2H_A\rho_i-\rho_i^2)-H_A^2
 =\sum_i c_i(\rho_i-u_i)(1+H_A-\rho_i).}
\end{equation}
Subtracting the expression on the means gives
$D_A\ge(1-2h_A)L_A+M_A$. Conversely, expansion of the difference
gives
\[
 \mathcopy{\begin{aligned}
 D_A&\le\sum_i c_i\mathbb{E}\big[2|\tilde\rho_i-\rho_i|
       (H_A-\rho_i+h_A-r_i)+(\tilde\rho_i-\rho_i)^2\big]+o(1)\\
 &\le C\big(\sqrt{e_A L_A}+\sqrt{e_A Z_A}+e_A\big)+o(1).
\end{aligned}}
\]
For the last step use the Lipschitz estimate from the proof of
\eqref{eq:excess} with $d_i^2=t\sum_{j\in A\cap S_i}(a_j-b_{ij})^2$.
The weighted sums of $\E\rho_i(H_A-\rho_i)^2$ and
$r_i(h_A-r_i)^2$ are at most $L_A$ and $Z_A$, respectively.
Bound the two radicals including their constants by
$L_A/4+Z_A+C'e_A$. Since $h_A\le1/12$ this gives
$(3/4-3h_A)L_A\le-2M_A+C'e_A+o(1)$. As $L_A\ge0$, we obtain
\begin{equation}\label{eq:telescope}
 \mathcopy{L_A\le-4M_A+Ce_A+o(1).}
\end{equation}

Start with weight one on $[r]$. At each step send the weight $w_k(A)$
on $A$ to $A\cap S_i$ with multiplier $c_i$, adding all contributions.
The weights need not sum to one. The total weight of sets containing
a given coordinate stays one. For a distinct pair it is at most
$(1-\xi)^k$. Consequently $\sum_A w_k(A)e_A=e_{[r]}$, and
summing \eqref{eq:telescope} for $N$ steps telescopes to
\[
 \mathcopy{\sum_A w_N(A)h_A-h
 \le4\left(h^2-\sum_A w_N(A)h_A^2\right)+CN e_{[r]}+o(1).}
\]
On the other hand, writing $B=B_{[r]}$,
\[
 \mathcopy{H_A-\frac{B_A}{1+B}\ge\frac{B_A(B-B_A)}{(1+B)^2}.}
\]
Sum over $A$ with weights $w_N(A)$. Each ordered distinct pair
appears on the right with weight at least $1-(1-\xi)^N$.
Since $\sum_j U_j^4\le tB$, the left side in expectation is at least
$[1-(1-\xi)^N](\E H_0^2-th)$. Take $N=\lceil1/\xi\rceil$ and
use \eqref{eq:binaryloss} to obtain \eqref{eq:second}.
All errors still tend to zero since the cover and $N$ are fixed along
the minimizing sequence.

\subsection{How much information reaches the projections?}
With $U=(U_j)$ let $M=U+G$ for an independent standard Gaussian
vector, and $M_i=M_{S_i}$. Given $K$ the entries of $M$ are
independent, so $\sum_i c_i\MI(K;M_i)\ge\MI(K;M)$ by the entropy
chain rule on the observations. All differential entropies here are
finite since the shifts are bounded for fixed $r$. Compare the channel
given $K_i$ to a unit Gaussian with center
$(\sqrt t\,b_{ij})_{j\in S_i}$. The weighted sum of $\MI(K;M_i\mid K_i)$
is at most $t\delta(P)$ by \eqref{eq:binaryloss}. Therefore
\begin{equation}\label{eq:information}
 \mathcopy{\mathcal{I}(K;M)-\sum_i c_i\mathcal{I}(K_i;M_i)\le t\delta(P).}
\end{equation}
For the lower bound we reveal $D$ continuously and then the signs
one by one. At each past we will draw a new copy $\widetilde U$
from the posterior of $U$ given the past and $M$, independently
of the original sample conditional on these observations.
Under the fixed past the pair $(\widetilde U,M)$ has the law of
$(U,M)$. In particular $M$ has independent coordinates given the past
and $\widetilde U$. Each draw is used only for an integral at that
past, so no coupling across times is needed.

\paragraph{Continuous revelation.}
Attach a Brownian bridge $B$ ending at $D$, independent of the signs
and observations given $D$. Use its filtration $\mathcal F_s$
and the projected filtration $\mathcal F_{is}$ of $R_iB$.
Let $v_s$ be the drift from Lemma~\ref{lem:bridge}, $v_s^y$ the drift
conditional on $M=y$, and put $q_s(y)=v_s^y-v_s$.
For the likelihood against the observation Gaussian $\gamma_M$ write
\[
 \mathcopy{g_K(y)=e^{\langle U,y\rangle-|U|^2/2},\qquad
 f_s(y)=\mathbb{E}[g_K(y)\mid\mathcal F_s].}
\]
With $W_s=B_s-\int_0^s v_a\,da$ we have
\begin{equation}\label{eq:bridgechannel}
 \mathcopy{df_s(y)=f_s(y)q_s(y)\cdot dW_s,\qquad
 2\mathcal{I}(D;M)=\mathbb{E}\int_0^1|q_s(M)|^2ds .}
\end{equation}
For the first identity, $f_s(y)$ is the ratio of the heat extensions
of the endpoint density ratio times $\E[g_K(y)\mid D]$ and of the
endpoint ratio alone. Take the quotient by It\^o's formula.
For the second, apply the formula to $f_s(y)\log f_s(y)$ and
integrate against $\gamma_M$. At time one the likelihood depends
only on $D$, as the bridge supplies no further information.
For each fixed $y$ the likelihood is bounded above and away from
zero since $|U|\le\sqrt r$. The calculations hold on interior time
intervals by localization. The bounded likelihood martingale is
continuous in $L^2$ at both ends, by the bridge representation
and absolute continuity with respect to Wiener measure. Thus the
expectations of the entropy terms converge and the energy integral
passes to the limit by monotonicity. This also justifies using the
same formula for $D_i,M_i$ and for stopped likelihoods below.

The unconditioned projected drift is
$u_{is}=\E[R_i v_s\mid\mathcal F_{is}]$. Given $M_i$ it is
$\E[R_i v_s^M\mid\mathcal F_{is},M_i]$. Indeed these identities
follow by projecting the conditional mean of the endpoint in the
bridge drift formula. Condition the latter drift on the larger past
$(\mathcal F_s,M_i)$ before taking the squared norm. Since
$\E[q_s(M)\mid\mathcal F_s]=0$ by the same endpoint formula, the
cross term with $R_i v_s-u_{is}$ vanishes. Hence
\[
 \mathcopy{2\mathcal{I}(D_i;M_i)\le
 \int_0^1\mathbb{E}\left[|R_i v_s-u_{is}|^2+
             |R_i\mathbb{E}[q_s(M)\mid\mathcal F_s,M_i]|^2\right]ds .}
\]
The first integrals sum with weights to $2\Delta_D$, by expanding
the squares and applying Lemma~\ref{lem:bridge}.

For the second terms, also condition on the posterior draw at
$(s,\mathcal F_s)$. This can only increase the squared prediction norms.
Under the resulting product law of $M$, expand $q_s(M)$ in the
orthogonal tensor decomposition into constants and mean-zero
functions in each coordinate. The constant term contributes its
squared norm with factor one since $\sum_i c_iR_i=I$. A nonconstant
term supported on a set $A$ survives only if $A\subseteq S_i$.
For $j\in A$ the sum of those $c_i R_i$ is at most
$(1-\xi)I$ by \eqref{eq:separation}. It follows that
\begin{equation}\label{eq:continuous}
 \mathcopy{\begin{aligned}
 \mathcal{I}(D;M)-\sum_i c_i\mathcal{I}(D_i;M_i)&\ge \xi B_{\rm c}-\Delta_D,\\
 B_{\rm c}&=\tfrac12\int_0^1\mathbb{E}|q_s(M)-
            \mathbb{E}[q_s(M)\mid\mathcal F_s,\widetilde U]|^2\,ds .
 \end{aligned}}
\end{equation}
If $D$ is absent set $B_{\rm c}=0$.

\paragraph{Discrete revelation.}
Put $T_i=H(X_{S_i}\mid D_i)-\sum_{k\in S_i} H(X_k\mid D,X_{<k})$.
Their weighted sum is $\delta(P)-\Delta_D$. Expanding the conditional
entropy given $D_i,M_i$ and adding the missing past gives
\[
 \mathcopy{\mathcal{I}(X_{S_i};M_i\mid D_i)\le T_i+
              \sum_{k\in S_i}\mathcal{I}(X_k;M_i\mid D,X_{<k}).}
\]
Fix a past $a=(D,X_{<k})$ and use a subscript $a$ for the conditional
law. Since $X_k,M,\widetilde U$ form a Markov chain in that order,
\[
 \mathcopy{\mathcal{I}_a(X_k;M)-\mathcal{I}_a(X_k;M_i)\ge
 \mathcal{I}_a(X_k;M\mid\widetilde U)-\mathcal{I}_a(X_k;M_i\mid\widetilde U).}
\]
Indeed the difference is $\MI_a(X_k;\widetilde U\mid M_i)$.
Here $M_{\le k}$ is independent of $(X_k,M_{>k},\widetilde U)$
under the fixed past because its shifts are already determined.
For the remaining observations, conditioned on the posterior draw,
the coordinates are independent once $X_k$ has been averaged out.
To make the direction of comparison explicit, let $S\subseteq T$
be subsets of $\{k+1,\ldots,j-1\}$, and write $C=(a,\widetilde U)$.
By the mutual information chain rule,
\[
 \mathcopy{\begin{aligned}
 &\MI(X_k;M_j\mid C,M_T)-\MI(X_k;M_j\mid C,M_S)\\
 &\qquad=\MI(M_j;M_{T\setminus S}\mid C,M_S,X_k)\ge0 .
 \end{aligned}}
\]
The omitted term $\MI(M_j;M_{T\setminus S}\mid C,M_S)$ vanishes
under the product law. Expand each restricted information in
increasing index order and enlarge its past this way. Each $j>k$
occurs among $i\in J_k$ with weight at most $1-\xi$. Summation gives
\[
 \mathcopy{\mathcal{I}(X;M\mid D)-\sum_i c_i\mathcal{I}(X_{S_i};M_i\mid D_i)
 \ge\xi B_{\rm d}-(\delta(P)-\Delta_D),
 \quad B_{\rm d}=\sum_k \mathbb{E}_a\mathcal{I}_a(X_k;M\mid\widetilde U),}
\]
where $\E_a$ averages over pasts of the indicated depth.
Combining this with \eqref{eq:information} and \eqref{eq:continuous}
gives
\begin{equation}\label{eq:redraw}
 \copyeq{xi (B_c + B_d) <= (1+t) delta(P)}
 {\xi(B_{\rm c}+B_{\rm d})\le(1+t)\delta(P).}
\end{equation}

\subsection{One likelihood calculation for both stages}
We show
\begin{equation}\label{eq:tree}
 \mathcopy{B_{\rm c}+B_{\rm d}\ge c h-C\mathbb{E} H_0^2.}
\end{equation}
Let $a$ denote any past, including a continuous past $\mathcal F_s$.
Set
\[
 \mathcopy{f_a(y)=\mathbb{E}[g_K(y)\mid a],\quad
 G_a(y,y')=\mathbb{E}[g_K(y)g_K(y')\mid a],\quad
 A_a(y,y')=\sqrt{f_a(y)f_a(y')}.}
\]
For a continuous past put $r_s(y,y')=|q_s(y)-q_s(y')|^2/4$.
For a sign past $a=(D,X_{<k})$, let $r_a$ be the squared Hellinger
distance between the conditional laws of $X_k$ with $M=y$ and
$M=y'$ at that past. For any nonnegative weights $V_a(y,y')$ write
\[
 \mathcopy{\mathcal A_0(V)=\iint\left[\int_0^1\mathbb{E}[V_s r_s]\,ds+
          \sum_k\mathbb{E}_a[V_a r_a]\right]d\gamma_M(y)\,d\gamma_M(y').}
\]
Two independent observations given the same redrawn shift have
joint density $G_a$ against $\mathcopy{\gamma_M\otimes\gamma_M}$ at the
fixed past. Thus
\[
 \mathcopy{\mathcal A_0(G)\le B_{\rm c}+4B_{\rm d}.}
\]
The continuous terms equal $B_{\rm c}$ by the two-copy variance
identity. For the discrete terms insert the law of $X_k$ given the
past and the redrawn shift between the two posterior laws.
Use the triangle inequality, $\Hel^2\le D$ and the Markov property.

For the square root weights there is an exact identity,
\begin{equation}\label{eq:treeexact}
 \mathcopy{\mathcal A_0(A)=
  2\left[\left(\int\sqrt{f_0(y)}\,d\gamma_M(y)\right)^2
                            -\mathbb{E} e^{-|U|^2/4}\right].}
\end{equation}
Indeed the drift of $2A_s$ is $-A_s r_s$ by \eqref{eq:bridgechannel}.
At a sign step the conditional expected decrease of twice the
weight is $A_a r_a$ by Bayes' rule. The endpoint of the continuous
part and the start of the sign sequence have the same likelihood
because the bridge is independent given $D$. Telescope and use
$\int\sqrt{g_K}\,d\gamma_M=e^{-|U|^2/8}$. For fixed $y,y'$ the
likelihoods have positive lower and finite upper bounds. This
calculation therefore also applies up to a stopping time.

For estimates only put $\bar U=U\mathbf1_{\{|U|\le1\}}$, and use
bars also on the likelihoods obtained from it. Symmetry gives
$\E\bar U=0$. For an independent copy $\bar U'$,
\[
 \mathcopy{\int(\bar f_0-1)^2\,d\gamma_M
   =\mathbb{E} e^{\langle\bar U,\bar U'\rangle}-1
   \le C\mathbb{E}|\bar U|^4\le C'\mathbb{E} H_0^2 ,}
\]
by Taylor's formula on $[-1,1]$.
Also $\int|f_0-\bar f_0|\,d\gamma_M
 \le2\Prob(|U|>1)\le8\E H_0^2$.
Thus the initial affinity squared is at least $1-C\E H_0^2$.
Since $1-e^{-x/4}\ge\chi(x)/4$ for $x\ge0$,
\eqref{eq:treeexact} is at least $h/2-C\E H_0^2$.

For fixed $(y,y')$ stop when one entry of
$(v_1,v_2,v_3)=(f_a(y),f_a(y'),G_a(y,y'))$ first leaves $(1/2,2)$.
This includes a possible stop at time zero. If the exit occurs at a
sign step retain the step causing the exit.
By telescoping from the stopping time, the discarded contribution
to \eqref{eq:treeexact} is at most the expectation of $v_1+v_2$
on the exit event. There
\[
 \mathcopy{v_1+v_2\le C\sum_{j=1}^3\big(|\bar v_j-1|^4+|v_j-\bar v_j|\big),}
\]
since at least one deviation on the right before taking powers
is at least $1/4$. Conditional Jensen bounds the expected cost by
the corresponding terminal expectation, with no factor for depth.
The integrated absolute errors at the terminal time are at most
$2\Prob(|U|>1)$ each, since the likelihoods agree for $|U|\le1$.
For a Gaussian shift of squared length $s$ and likelihood $g$,
$\int(g-1)^4d\gamma=e^{6s}-4e^{3s}+6e^s-3\le C s^2$ for $s\le2$.
Use this for $s=|\bar U|^2$ and $2|\bar U|^2$.
The integrated discarded cost is therefore at most $C\E H_0^2$.
On the retained part $G_a\ge A_a/4$. This proves \eqref{eq:tree}.

Combining \eqref{eq:second}, \eqref{eq:redraw} and \eqref{eq:tree},
\[
 \mathcopy{(1+t)\delta(P)/\xi\ge c h-C'\big((t+h)h+t\delta(P)/\xi\big)+o(1).}
\]
Choose $t_0,h_0$ small universal constants and use \eqref{eq:choose}.
This proves \eqref{eq:signs} along the minimizing sequence up to
$o(1)$, and hence for all laws with the stated symmetry.

\subsection{Recovering all factors at once}
We recall the product test of Harrow and Montanaro \cite{HM}.
For a unit vector $\psi$ in a finite tensor product of separable
Hilbert spaces, let $p$ be the supremum of the squared absolute
overlap with unit product vectors. On two copies let $S_j'$ swap
the two copies of factor $j$, and $\Pi=\prod_j(I+S'_j)/2$.
The following weak form suffices. We include the Schmidt argument
as in Soleimanifar and Wright \cite{SW}. For the sharp finite-dimensional
curve see Beckey, Granha Jeronimo and Wu \cite{BGJW}.
\begin{equation}\label{eq:prodtest}
 \mathcopy{r_0=1-\|\Pi(\psi\otimes\psi)\|^2\ge(1-p)/4.}
\end{equation}
Indeed induct on the number of factors, starting with one.
Write $\mathcopy{\psi=\sum_i\sqrt{\lambda_i}\,e_i\otimes\psi_i}$ in Schmidt
form across the first factor, with $\lambda_1=\lambda$ largest.
Use $p_i,r_i$ for the corresponding quantities on $\psi_i$.
For each unordered distinct pair, symmetrization in the first
factor leaves squared norm $\lambda_i\lambda_j$ by orthogonality.
The diagonal terms contribute $\sum_i\lambda_i^2(1-r_i)$ after all
tests. Thus
\[
 \mathcopy{r_0\ge (1-\sum_i\lambda_i^2)/2+\sum_i\lambda_i^2 r_i .}
\]
This is sufficient if $\lambda\le1/2$. Otherwise
\[
 \mathcopy{r_0\ge\lambda(1-\lambda)+\lambda^2(1-p_1)/4
 \ge(1-\lambda p_1)/4\ge(1-p)/4.}
\]
The Schmidt series converges in norm, which justifies the same
calculation in separable spaces.

\begin{proof}[Proof of Theorem~\ref{thm:cover}]
Take independent copies $(D,X),(D',X')$.
In each alphabet order the two entries and record the unordered pair
$V_j$ together with a sign $\sigma_j$ saying which entry belongs to
$X$. For equal entries supply an independent fair sign.
Given $V=(V_j)$ write $P^V$ for the conditional law of
$((D,D'),\sigma)$. It is invariant under swapping the two Euclidean
copies and reversing all signs, and the doubled projections still
satisfy \eqref{eq:separation}. Moreover
\begin{equation}\label{eq:double}
 \mathcopy{\mathbb{E}_V\delta(P^V)\le2\delta(P).}
\end{equation}
Indeed the joint deficit doubles. The extra entropy of the tie
signs is additive over coordinates and cancels. Expand the relative
entropies first in the unordered pairs, using the induced reference.
Their deficit alone is nonnegative by the exact cover. For projected
conditional relative entropies given $V_{S_i}$, conditioning instead
on all of $V$ increases the subtracted quantities, proving the bound.

Let $\psi$ be the square root of the joint density against the product
reference. For $\mathcopy{\psi\otimes\psi}$, averaging the independent swaps
of the alphabet entries projects onto functions of $(D,D',V)$.
Including the swap of $D,D'$ leaves that projection unchanged since
the simultaneous swap fixes the original vector. On the tie fibers
the added fair signs amount to constant unit factors and preserve
norms. At each $V$ the squared error of the conditional projection
is at most the squared Hellinger distance to the product of the
conditional Euclidean marginal and the uniform sign law.
In fact the square root of this product density against the
conditional reference is independent of the signs. Weighting the
conditional errors by the law of $V$, \eqref{eq:signs} gives
\[
 \mathcopy{1-\|\Pi(\psi\otimes\psi)\|^2
 \le\mathbb{E}_V\mathsf{H}^2(P^V,P^V_{D,D'}\otimes\nu)
 \le 2C\delta(P)/\xi.}
\]
Use \eqref{eq:prodtest}, taking absolute values in each product
factor since $\psi\ge0$. A unit nonnegative product vector is the
square root of a product density. For overlap $a\in[0,1]$ its squared
distance from $\psi$ is $2(1-a)\le2(1-a^2)$.
Replacing the Euclidean factor by $P_D$ costs at most another
factor four by marginal contraction and the triangle inequality.
Compactness of the finite probability simplices gives \eqref{eq:cover}.

For Euclidean blocks take increasing finite partitions generating
the Borel sigma fields modulo the reference law. Lift a block law
back to each cell using the conditional Gaussian reference.
The lifted joint density ratios, and those of all outputs, are
conditional expectations of the original ratios. They converge
in $L^1$ and in relative entropy by Jensen and lower semicontinuity.
Lifting preserves products and the respective distances. Taking
limits in the distance to the product family proves the assertion.
\end{proof}

\subsection{Completion of the geometric comparison}\label{sec:mixed}
Apply Theorem~\ref{thm:cover} with $D$ the $H_*$ component and the
remaining blocks the $H_j$ components. Before any finite partition of the
blocks the relative entropy deficit of the joint law is $\Delta(X)$,
where $X$ denotes the full vector as in Section~\ref{sec:geo}.
The separation parameter can be taken to be the minimum $\xi$
of one and just the quantities in \eqref{eq:theta}.
If $H_*$ is nonzero use Section~\ref{sec:path} on its marginal.
It has no common eigenvector and its deficit $\Delta_D$ is at
most $\Delta(X)$. The triangle inequality gives the more precise
bound
\begin{equation}\label{eq:separate}
 \mathcopy{d_*\le C\Delta(X)/\xi+C\Delta_D/\ell,
 \qquad \ell=\min(\ell_2,\ell_3).}
\end{equation}
Theorem~\ref{thm:cover} keeps the actual $H_*$ marginal and
optimizes the laws on the other blocks. Those factors may be
approximated in Hellinger distance by clipping and normalizing
their Gaussian density ratios. Thus we can take a finite-entropy
comparison arbitrarily close to the infimum. The last term is
omitted for $H_*=0$. This proves \eqref{eq:geom}.

For the functional inequality take the normalized product input
of \eqref{eq:duality} first for bounded positive ratios bounded
away from zero. Put $d=-\log Z$. For $d\le c'\theta$, the joint
estimate just proved and Lemma~\ref{lem:transfer} give
the following estimate, with the infimum over finite-entropy
members of $\mathcal E$.
\[
 \inf_\nu\sum_i c_i\Hel^2(\Law(Y_i),(A_i)_\#\nu)\le Cd/\theta.
\]
Here $\Delta(X)\le d$ and $c'$ is sufficiently small.
Use $\Hel^2\le D$ on the error terms in \eqref{eq:duality} and
the triangle inequality. Since $d\le2(1-Z)$ for $Z\ge1/2$,
this proves \eqref{eq:geomfunc} near equality. Beyond that range
the cutoff at one suffices. Use the truncation argument of
Section~\ref{sec:functions} to pass to general functions. This
finishes the proof of Theorem~\ref{thm:geo}.

The need for at least one inverse power already appears with two
coordinates. Give the joint projection weight $1-\xi$ and each
coordinate weight $\xi$. For a fixed correlated bivariate Gaussian
the deficit is $\xi$ times the mutual information. The distance to
products is bounded away from zero since convergence in Hellinger
distance implies convergence of both marginals in total variation.
To see the importance of handling all blocks together, condition a
standard Gaussian vector in dimension $n\ge2$ on the product of its
coordinate signs being positive. Its deficit for the coordinate
decomposition is $\log 2$, whereas each coordinate has mutual
information $\log 2$ with the rest.

\subsection{Prediction without a change of reference}
A related comparison explains the role of the last gap in
\eqref{eq:separation}. It uses the actual law of the Euclidean
variable, with no assumption of proximity to a Gaussian.

\begin{proposition}\label{prop:prediction}
Let $w(D)$ take values in the unit ball of a finite direct sum of
separable real Hilbert spaces indexed by $j$. Let $w_i(D_i)$ take
values in the unit ball of the sub-sum for $S_i$. Suppose just
the first and third conditions in \eqref{eq:separation} hold, with
$\alpha$ in place of $\xi$. Then
\begin{equation}\label{eq:predictD}
 \copyeq{alpha E |w-Ew|^2 <= C (Delta_D + sum_i c_i E |w_(S_i)-w_i|^2)}
 {\alpha\E|w-\E w|^2
   \le C\left(\Delta_D+\sum_i c_i\E|w_{S_i}-w_i|^2\right).}
\end{equation}
\end{proposition}

\begin{proof}
Use finite-dimensional ranges first. As in the continuous part
above, reveal $D$ along the bridge. Write $M_s$ for the conditional
mean of $w$ and $N_{is}$ for that of $w_i$ given the projected past.
With $e_i=R_iv-u_i$ the drift error, their differentials in the
full filtration are
\[
 \mathcopy{dM=B\,dW,\qquad dN_i=B_i\,dW+B_i e_i\,ds,\qquad B_i=B_iR_i .}
\]
Indeed conditional means are ratios of heat extensions. The projected
innovation is $R_i\,dW+e_i\,ds$. These formulas on interior intervals
follow by the same quotient rule as \eqref{eq:bridgechannel}.
Fix $i$ and write $x=M_{S_i}$, $y=x-N_i$, $b=B_{S_i}$,
$d=b-B_i$, and $a=2-|x|^2\in[1,2]$.
The second-order part in the drift of $|y|^2/a$ is
\[
 \mathcopy{\frac1a\left\|d+\frac2a y(x^*b)\right\|_{\mathrm{HS}}^2
            +\frac{|y|^2}{a^2}\|b\|_{\mathrm{HS}}^2
 \ge c\left(\|d\|_{\mathrm{HS}}^2+|y|^2\|b\|_{\mathrm{HS}}^2\right).}
\]
Use the triangle inequality to bound $d$ by the two terms.
The remaining drift $-2\langle y,(b-d)e_i\rangle/a$ is absorbed
by half this lower bound and $C|e_i|^2$, since $|y|\le2$.
Integrate, discarding the nonnegative initial value. Localization
can be removed by bounded convergence for $|y|^2/a$ and monotone
convergence for the nonnegative energy bounds. This gives
\[
 \mathcopy{\mathbb{E}\int_0^1\|B_{S_i}-B_i\|_{\mathrm{HS}}^2ds
 \le C\mathbb{E}\left[|w_{S_i}-w_i|^2+\int_0^1|e_i|^2ds\right].}
\]
For the left side retain only input directions in $\ker R_i$
and sum over $i$ with weights. By the third condition the result
is at least $\alpha\E\int_0^1\|B\|_{\HS}^2ds=\alpha\E|w-\E w|^2$.
The drift errors cost $2\Delta_D$. Approximation by finite-dimensional
orthogonal projections proves the general statement.
\end{proof}

\section{Coordinate projections and boxes}\label{sec:boxes}

Bennett and Oh \cite[Theorem~1.1 and Remarks~1.2--1.3]{BO} prove
the sharp square-root exponent for the $L^2$ distances of the
square roots of individual input densities to compatible product
square roots in Finner's inequality for a fixed separating cover. They can choose the factors from
the given marginals. Here the factors are free. We estimate a
weighted sum of squared distances, with a numerical constant times
the reciprocal of the separation, even as the cover varies.

For an exact fractional cover on a product probability space, with
coordinate spaces finite or Euclidean, let $f_i$ be nonnegative
probability densities on the corresponding subproducts. The integral
of $\prod_i f_i^{c_i}$, denoted by $Z$, is at most one by Finner's
inequality \cite{Finner}. When distinct coordinates are separated
as in \eqref{eq:separation}, the proof of \eqref{eq:geomfunc} gives
\[
 \mathcopy{\min\left(1,\inf_{B\ {\rm product}}\sum_i c_i
             \mathsf{H}^2(f_i\,dQ_i,B_{S_i})\right)\le C(1-Z)/\xi,}
\]
where $Q_i$ are the reference marginals.
Indeed on finite alphabets apply \eqref{eq:cover} without $D$, then
\eqref{eq:transfer} with strictly positive product approximations to
$B$. For general factors take finite partitions and replace $f_i$
by conditional averages. The integrals converge by replacing one
function at a time, using $|x^{c_i}-y^{c_i}|\le|x-y|^{c_i}$ and
Finner's inequality. We may omit empty sets, so $c_i\le1$.
Lift the product laws by the reference conditional laws in each
cell and use $L^1$ convergence of the densities. There are finitely
many functions and the constants in the resulting bound are uniform.

We give the set version separately because Hellinger distance to
a general product law must be converted into a symmetric difference
with a box, without summing rounding errors proportional to dimension.

\begin{corollary}[Uniform covers]\label{cor:box}
Let $A\subset\mathbb Z^r$ be finite and nonempty, $r\ge2$.
For coordinate sets $S_i$ with nonnegative weights $w_i$ put
\[
 \mathcopy{m=\min_j\sum_{i:j\in S_i}w_i,\qquad
 \sigma=\min_{j\ne k}\sum_{i:j\in S_i,\ k\notin S_i}w_i>0.}
\]
If $0\le\epsilon<1$ and
$|A|\ge(1-\epsilon)\prod_i|\pi_{S_i}A|^{w_i/m}$,
there is a box $B=\prod_j B_j$ with each $B_j$ a finite subset of
$\mathbb Z$ such that
\begin{equation}\label{eq:box}
 \copyeq{card(A symmetric_difference B) <= C (m/sigma) epsilon card(A)}
 {|A\mathbin{\triangle} B|\le C(m/\sigma)\epsilon|A|.}
\end{equation}
\end{corollary}

For unit weights this proves Conjecture~20 of Ellis, Friedgut, Kindler
and Yehudayoff \cite{EFKY}, who give a dimension-dependent factor
in their Theorem~1. Here $m$ is the minimum coverage multiplicity
as in their uniform cover inequality, and $\mathcopy{m/\sigma}$ is
their $\rho$. The empty set is handled by the empty box.

\begin{proof}
Set $c_i=w_i/m$ and $d_j=\sum_{i:j\in S_i}c_i\ge1$. Split each
weight among subsets of $S_i$ by retaining $j$ independently with
probability $1/d_j$. The new cover is exact. The joint weight of
$j,k$ is $\sum_{i:j,k\in S_i}c_i/(d_jd_k)$, at most $1/2$ if
$d_j\ge2$ and at most $1-\sigma/(m d_j)$ otherwise.
Thus $\xi=\sigma/(2m)$ works, since $\sigma\le m$.
Projection sizes can only decrease. The uniform law $P$ on $A$
therefore has deficit at most $-\log(1-\epsilon)$ for the new cover.
By \eqref{eq:cover} take a product law $Q=\bigotimes_j q_j$ on the
coordinate supports with $\eta=\Hel^2(P,Q)\le C m\epsilon/\sigma$,
assuming $\epsilon\le1/2$. We may take $m\epsilon/\sigma$ sufficiently
small, since otherwise one point of $A$ suffices.

For $X\sim Q$ put $T_j=\log q_j(X_j)$ and $R=\log|A|+\sum_jT_j$.
Then $\E_Q\min(1,R^2)\le C\eta$. On $A$ the Hellinger integrand
against $Q$ is $(1-e^{-R/2})^2$, and off $A$ it is one, ignoring
points of zero $Q$-mass. With primes denoting independent copies,
for $0\le t\le1$ we have
\[
 \mathcopy{\prod_j|\mathbb{E} e^{itT_j}|^2=\mathbb{E}\cos(t(R-R'))\ge1-C\eta.}
\]
Take negative logarithms and integrate in $t$. Using
$1-\sin x/x\ge c\min(1,x^2)$ with the continuous value at zero gives
\[
 \mathcopy{\sum_j\mathbb{E}\min(1,(T_j-T'_j)^2)\le C\eta.}
\]
Choose values $b_j$ of $T'_j$ so this bound holds after fixing them.
Take $B_j=\{x:q_j(x)>0,\ |\log q_j(x)-b_j|\le1\}$. Then
$\sum_j\|\sqrt{q_j}-e^{b_j/2}\mathbf1_{B_j}\|_2^2\le C\eta$
by the mean value theorem on the retained range and the tail bound
outside it. Normalize each second vector to unit length, at most
doubling each norm difference. Multiplication of affinities gives
$\Hel^2(Q,\mathrm{Unif}(B))\le C\eta$. Thus
$|A\cap B|/\sqrt{|A||B|}\ge1-C\eta$ by the triangle inequality.
Squaring shows that both relative intersection sizes are at least
$1-C'\eta$, proving \eqref{eq:box}.
\end{proof}

The factor $m/\sigma$ has the correct order. Give $\{1,2\}$ weight
$1-\xi$, and each singleton weight $\xi$ with $0<\xi<1$.
For $A=\{(0,0),(1,1)\}$ one has $m=1$, $\sigma=\xi$ and equality
in the hypothesis for $\epsilon=1-2^{-\xi}$. Every box differs
from $A$ on at least one point.

\section{The full family for general Gaussian channels}\label{sec:full}

We return to \eqref{eq:defbl}. Even when a nonzero matrix is fixed,
one can ask for distance to the entire set of equality cases.
There are two distinct costs, for changing an inadmissible mean
and for changing an inadmissible covariance. On symmetric matrices
let $\mathcal C_0=\ker(I-\mathcal T)$ and put
\begin{equation}\label{eq:generalparam}
 \copyeq{g_perp=1-norm(T restricted to C_0 perp), h=min eigenvalue of I-S on E perp, k=min(g_perp,h)}
 {g_\perp=1-\|\mathcal T|_{\mathcal C_0^\perp}\|,\quad
 h=\lambda_{\min}((I-S)|_{E^\perp}),\quad k=\min(g_\perp,h).}
\end{equation}
Each gap on an empty space is one. The distinction from $g$ of
Section~\ref{sec:channels} is that fixed matrices have been removed.
Use $\widehat g_\perp$ for the gap off the fixed space on all real
matrices and $\widehat k=\min(\widehat g_\perp,h)$.

Let $W$ be the span of the ranges of matrices in $\mathcal C_0$
and let $U=W^\perp$. By \eqref{eq:gap} and its consequences in
Section~\ref{sec:channels}, $W\subset E$ reduces every $P_i$, and
each $P_i|_W$ is a projection. Conversely the symmetric matrices on
$W$ commuting with all these projections, extended by zero on $U$,
give precisely $\mathcal C_0$. Decompose $W$ into $H_1,\dots,H_r,W_*$
by the rule of Section~\ref{sec:geo}. Commuting matrices preserve
each common eigenspace and its orthogonal complement.

\begin{theorem}[Equality and stability for Gaussian channels]\label{thm:all}
Among inputs of finite entropy the zero set of $\Delta$ consists of
the family $\mathcal E_0$ of laws
\begin{equation}\label{eq:allfamily}
 \copyeq{product_j nu_j times N(a,Sigma) on W_* times N(b,I_U) on U, a in W_*, b in E intersect U}
 {\left(\bigotimes_j\nu_j\right)\otimes N(a,\Sigma)\otimes N(b,I_U),
        \qquad a\in W_*,\quad b\in E\cap U .}
\end{equation}
Here $\nu_j$ is any law of finite entropy on $H_j$ and
$\mathcopy{\Sigma\succ0}$ on $W_*$ commutes with all the restricted
projections. If some law has positive deficit, the optimal constant
$A_1$ in
\begin{equation}\label{eq:allstable}
 \mathcopy{\inf_{\nu\in\mathcal E_0}\Hel^2(\mu,\nu)\le A_1\Delta(\mu)}
\end{equation}
and the corresponding constants $A_l$ on $l$ copies satisfy
\begin{equation}\label{eq:allsharp}
 \copyeq{1/(2k) <= A_1 <= C/k, 1/(2 k_hat) <= A_2 <= sup_(l>=1) A_l <= C/k_hat}
 {\frac{1}{2k}\le A_1\le\frac Ck,\qquad
  \frac{1}{2\widehat k}\le A_2\le\sup_{l\ge1} A_l\le
      \frac C{\widehat k} .}
\end{equation}
If the comparison allows arbitrary $\mathcopy{b\in U}$, the upper bound
uses just $g_\perp$ in place of $k$.
\end{theorem}

When $\mathcal C_0=0$, Theorem~\ref{thm:bl} gives the additional
control of mixing entropy and conditional relative entropy. In
\eqref{eq:allstable} there is no penalty for the number or size
of the freely varying factors.

\subsection{A finite geometric extension}

\begin{lemma}\label{lem:lift}
There is a finite geometric datum on the input space enlarged by
an auxiliary space $Z$ of dimension $d\ge\max(n,2)$ with
\begin{equation}\label{eq:lift}
 \copyeq{Delta_tilde(mu times gamma_Z) <= Delta(mu), C_tilde = R I + (C_0 direct sum 0), g_tilde_perp >= g_perp/24}
 {\widetilde\Delta(\mu\otimes\gamma_Z)\le\Delta(\mu),\qquad
 \widetilde{\mathcal C}_0=\R I+(\mathcal C_0\oplus0),\qquad
 \widetilde g_\perp\ge g_\perp/24 .}
\end{equation}
The maximal joint eigenspaces are exactly the $H_j$ above.
\end{lemma}

\begin{proof}
For each positive eigenvalue $d_j$ of $I-S$ in an orthonormal
eigenbasis $e_j$ add a channel with $P=e_j e_j^*/2$ and weight
$2d_j$. This brings $S$ to $I$ and subtracts a nonnegative quantity
from the deficit. The increase of the quadratic form of $\mathcal T$
at a symmetric $B$ is
\[
 \mathcopy{\tfrac12\sum_j d_j(e_j^*Be_j)^2
        \le\tfrac12\tr((I-S)B^2).}
\]
By \eqref{eq:gap} the new loss is at least half the original loss,
with the same kernel.

Use the enlarged list of channels for this paragraph. By singular
value decomposition we may work with $P_i^{1/2}$ as the linear part.
This changes the output only by isometries and addition or deletion
of independent standard Gaussian coordinates, preserving its entropy.
For each $i$ take an integer $q_i\ge\max(1,2c_i)$ and disjoint
orthogonal copies of $\R^n$ in $Z$, with coordinate maps
$L_{ij}:Z\to\R^n$, $1\le j\le q_i$. The maps
\[
 \mathcopy{T_{ij,\pm}=[P_i^{1/2},\ \pm(I-P_i)^{1/2}L_{ij}]}
\]
are coisometries. Give the projections $T_{ij,\pm}^*T_{ij,\pm}$
weights $c_i/(2q_i)$. Their sum with weights is $I\oplus D$, where
$D$ acts on each copy as $(c_i/q_i)(I-P_i)$ and is zero elsewhere.
In particular $\mathcopy{0\preceq D\preceq I_Z/2}$.

Supply $I_Z/2$ by rank-one projections $vv^*$ with total weight
$d/2$. With probability $2/(d+2)$ take a uniform coordinate vector,
and otherwise take a vector of independent uniform signs divided
by $\sqrt d$. Direct expansion gives
\begin{equation}\label{eq:finiteframe}
 \mathcopy{\E vv^*=I_Z/d,\qquad
  \E(v^*Fv)^2=\frac{(\tr F)^2+2\tr(F^2)}{d(d+2)}}
\end{equation}
for every symmetric $F$. Indeed the pure and mixed fourth moments
are $3/[d(d+2)]$ and $1/[d(d+2)]$, and the other monomials vanish.
Supply $I_Z/2-D$ by its spectral resolution. The auxiliary-only
outputs are standard, while the paired outputs give the prescribed
noisy laws on input $\mu\otimes\gamma_Z$. This proves the
deficit assertion.

For the full list of projections $Q$ with weights $w_Q$ write
$\mathcopy{\mathfrak e(M)=\sum_Q w_Q\|(I-Q)M Q\|_{\HS}^2}$.
For $\mathcopy{M=\left(\begin{smallmatrix}B&C\\ C^*&F\end{smallmatrix}\right)}$
put $\lambda=\tr F/d$. By \eqref{eq:finiteframe} the frame alone gives
\[
 \mathcopy{\mathfrak e(M)\ge\tfrac12\|C\|_{\HS}^2+
          \frac{d}{2(d+2)}\|F-\lambda I_Z\|_{\HS}^2.}
\]
Thus for $M_0=(B-\lambda I)\oplus0$ and
$M_1=M-\lambda I-M_0$, $\|M_1\|_{\HS}^2\le4\mathfrak e(M)$.
Since $\mathfrak e(I)=0$ and $\mathfrak e(M_1)\le\|M_1\|_{\HS}^2$,
$\mathfrak e(M_0)\le10\mathfrak e(M)$. The left side is the
quadratic loss at $B-\lambda I$ after adding the first channels,
since the compression by $T_{ij,\pm}$ equals
$P_i^{1/2}(B-\lambda I)P_i^{1/2}$. Hence
\[
 \mathcopy{\operatorname{dist}_{\HS}(B-\lambda I,\mathcal C_0)^2
        \le 20\mathfrak e(M)/g_\perp .}
\]
Adding the orthogonal error $\|M_1\|_{\HS}^2$ gives \eqref{eq:lift},
since every displayed candidate fixed matrix has zero loss.
A rank-one fixed projection must have zero auxiliary component
because $d\ge2$. The rank-one fixed projections are therefore the
original common eigenlines on $W$. Two such lines have the same
membership pattern exactly when the symmetric cross term commutes
with every projection. This too is preserved by \eqref{eq:lift}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
In the square representation by $P_i^{1/2}$ the channels split
over the displayed factors in \eqref{eq:allfamily}. The geometric
part gives equality by the same cancellations as after
Lemma~\ref{lem:transfer}. The deficit on the remaining Gaussian
is $\langle(I-S)b,b\rangle/2$, zero for the stated means.

Apply Theorem~\ref{thm:geo} with the symmetric gaps and
Proposition~\ref{prop:angles} to Lemma~\ref{lem:lift}.
By the description of the fixed space, the Gaussian on
$W_*\oplus U\oplus Z$ in each lifted comparison law is a product
over $W_*$ and $U\oplus Z$. On the second factor its covariance is
$\lambda I$ for some $\lambda>0$, with unrestricted mean. If the
squared distance to this law including the independent factors is
$e$, then
\[
 \mathcopy{\Hel^2(N(0,I_U),N(0,\lambda I_U))
  \le\Hel^2(\gamma_Z,N(b_Z,\lambda I_Z))\le e ,}
\]
since $d\ge\dim U$ and matching means increases affinity.
Fix the covariance on $U$, discard $Z$ and use the triangle
inequality. This gives the asserted bound with unrestricted $b$.
The independent factors may be taken of finite entropy, by
truncating their density ratios if necessary.

Let $R$ project onto $E^\perp\subset U$. We may add this
projection with weight $h$ to the original channels, since
$\mathcopy{S+hR\preceq I}$. Nonnegativity of the new deficit gives
\[
 \mathcopy{hD(RX)\le\Delta(X).}
\]
The cost in Hellinger distance of changing the mean $b$ to
$b-Rb$ is the distance between $N(Rb,I)$ and the standard law
on $E^\perp$. By marginal contraction this is at most the
distance already incurred plus $\sqrt{\Delta(X)/h}$. This proves
the upper bound. If the deficit vanishes, the Gaussian factors
are closed at an absolutely continuous limit by the affinity
argument in Section~\ref{sec:path}. The other marginals have finite
entropy by data processing. Convergence of the products and of
their marginals in total variation gives the asserted factorization.

For the lower bound take a unit symmetric eigenmatrix $B$ with
eigenvalue $1-g_\perp$ perpendicular to $\mathcal C_0$. If its
space is empty, \eqref{eq:gap} applied to $I$ forces $S=I$ and
each $P_i$ to be a projection. Commuting with every symmetric
matrix then makes every $P_i$ zero or the identity and every input
extremal. Otherwise use $N(0,I+zB)$ as in
Proposition~\ref{prop:doubling}. The output covariance changes are
$zA_i B A_i^*$, so the deficit is $g_\perp z^2/4+O(|z|^3)$.
The orthogonality argument of that proposition gives squared
distance $z^2/8+o(z^2)$, since on $U$ there is no covariance
variation. For $h<g_\perp$ instead use $N(zv,I)$ with $v$ a unit
eigenvector of $I-S$ of eigenvalue $h$ in $E^\perp$.
The deficit is $hz^2/2$ and the squared distance is exactly
$2(1-e^{-z^2/8})$ by projection onto $E^\perp$ and comparison
with the standard law.

Finally on all matrices the amplified quadratic operator acts
on each copy block by $\mathcal T$. The fixed space and its
orthogonal complement decompose blockwise, and the linear gap $h$
is unchanged. The skew-symmetric construction of
Proposition~\ref{prop:doubling} makes the symmetric gap on two
copies equal to $\widehat g_\perp$. This proves \eqref{eq:allsharp}.
\end{proof}

\subsection{The integral inequality for noisy outputs}\label{sec:functionalall}

Write $T_i$ for the transition kernel of $Y_i$ in \eqref{eq:defbl}.
For $f_i\ge0$ of integral one under the standard output law
$\gamma_i$, put
\begin{equation}\label{eq:noisyZ}
 \copyeq{Z=integral exp(sum_i c_i T_i log f_i) d gamma, L=inf_(nu in E_0) sum_i c_i H^2(f_i gamma_i, nu T_i)}
 {Z=\int\exp\left(\sum_i c_i T_i\log f_i\right)d\gamma,\quad
 L=\inf_{\nu\in\mathcal E_0}\sum_i c_i\Hel^2(f_i\gamma_i,\nu T_i).}
\end{equation}
The noise averages the logarithm. For coisometries the integral
is exactly that of Section~\ref{sec:functions}.

\begin{theorem}\label{thm:noisyfunc}
One has $Z\le1$ and
\begin{equation}\label{eq:noisyfunc}
 \copyeq{min(1,L) <= C(1-Z)/k, and L <= C(1-Z)/k if 1-Z <= c k}
 {\min(1,L)\le C(1-Z)/k,\qquad
 L\le C(1-Z)/k\quad\text{if }1-Z\le ck .}
\end{equation}
Unless all tuples have $\mathcopy{Z=1}$, the best coefficient of $1-Z$
is at least $1/(2k)$ even arbitrarily near equality. Over all
amplifications the bounds hold with $\widehat k$ in place of $k$,
and two copies suffice for the lower bound.
\end{theorem}

\begin{proof}
The first assertion is \eqref{eq:kerndual}. For functions bounded
above and bounded away from zero, normalizing the integrand gives
an input law $\mu$ satisfying \eqref{eq:duality}.
For a reference $\nu\in\mathcal E_0$ with the free density ratios
bounded above and bounded away from zero, one has
\[
 \mathcopy{D(\mu\Vert\nu)-\sum_i c_iD(\mu T_i\Vert\nu T_i)=\Delta(\mu).}
\]
Indeed on $W$ the changes of log densities cancel exactly as after
Lemma~\ref{lem:transfer}. On $U$ the reference change is linear
plus a constant, and both cancel since $Sb=b$. The identity holds
for every input of finite entropy relative to this reference since
its Gaussian factors have finite exponential moments of a small
multiple of the squared norm. Apply Lemma~\ref{lem:transfer} and
then approximate unrestricted free factors by truncation.
For $1-Z\le ck$ with $c$ small, Theorem~\ref{thm:all} supplies a
comparison within the transfer radius, since
$\Delta(\mu)\le-\log Z\le2(1-Z)$. Use \eqref{eq:duality} on the
remaining errors as in Section~\ref{sec:mixed}. Outside this range
use the cutoff. The truncation in Section~\ref{sec:functions}
still applies by \eqref{eq:kerndual} with $a_i=1+f_i$.

To see why the transfer argument is local, consider the coordinate
projections of weight one and a product of translates by one in
each coordinate. Its deficit is zero, the joint squared distance
to the standard law is at most two, and the sum of marginal
squared distances grows linearly with dimension. The two-law
identity in Proposition~\ref{prop:align} controls the joint error
from the marginal errors. It cannot be reversed for a fixed
comparison law in this example.

For the lower bound work in centered Gaussian $L^2$ spaces and
weight the output direct sum by $c_i$. Put
\[
 \mathcopy{\mathcal L u=\sum_i c_i T_i u_i,\qquad
     (\mathcal L^*v)_i=\E_\gamma[v(X)\mid Y_i] .}
\]
The action of $\mathcal L\mathcal L^*$ in degrees one and two
is $S$ and $\mathcal T$, respectively, by the conditional Gaussian
formula following \eqref{eq:gap}. For $k<1$ take a unit linear
or centered quadratic eigenfunction $v$ of eigenvalue $1-k$.
Then $u=\mathcal L^*v/\sqrt{1-k}$ has norm one. For small real $z$
take $f_i=\exp(zu_i)/\int\exp(zu_i)d\gamma_i$. Expansion of log
moment generating functions gives
\begin{equation}\label{eq:fluct}
 \copyeq{-log Z = z^2 (norm(u)^2-norm(L u)^2)/2 + O(|z|^3)=k z^2/2 + O(|z|^3)}
 {-\log Z=\tfrac12 z^2(\|u\|^2-\|\mathcal L u\|^2)+O(|z|^3)
        =kz^2/2+O(|z|^3).}
\end{equation}

We claim $L=z^2/4+o(z^2)$. The square root tuple differs from
one by $zu/2+O_{L^2}(z^2)$, giving the upper bound. Every competing
tuple within $O(|z|)$ has, at fixed data, the same order of
distance from one in each output. The observed factors on $H_j$
are isometric images, so the square root change on each $H_j$
is $O(|z|)$ in $L^2$, with mean $O(z^2)$. The Gaussian output
means and covariance changes are $O(|z|)$ by the affinity formula.
This is also true of the joint Gaussian parameters since
$\sum_i c_i|A_i a|^2=|a|^2$ on $E$ and
$\sum_i c_i\|A_i D A_i^*\|_{\HS}^2=\|D\|_{\HS}^2$ on $\mathcal C_0$.
Expanding the products of square roots as in
Proposition~\ref{prop:doubling}, their changes therefore have the form
$\mathcal L^*w+O_{L^2}(z^2)$. Here $w$ is the sum of the centered
changes on the independent factors, a linear function with
coefficient in $E$ and a centered quadratic with matrix in
$\mathcal C_0$. Indeed each free factor is either fully
observed or independent of the output, and the Gaussian terms
follow by conditional expectation of \eqref{eq:uniformtangent}.
All these terms are fixed by $\mathcal L\mathcal L^*$.
Thus $\langle u,\mathcal L^*w\rangle=0$, proving the claim.

If $k=1$, then $S$ is an orthogonal projection, all $P_i$ vanish
on $E^\perp$, and $\mathcal T$ is an orthogonal projection on
symmetric matrices. For $y\in\operatorname{im}P_i$, $yy^*\in
\mathcal C_0$, since every $B\in\ker\mathcal T$ satisfies
$P_i^{1/2}B P_i^{1/2}=0$. Thus all these ranges lie in $W$ and
each consists of common eigenvectors. Each nonzero $P_i$ is the
projection onto a single full block $H_j$ by the membership rule.
If an output has an extra pure noise coordinate, use a linear
function of this coordinate. If a block is repeated, take cancelling
linear functions on two of its images. Either choice gives after
normalization a unit tuple $u$ with $\mathcal L u=0$. The preceding
expansions apply unchanged. Otherwise the positive-dimensional
outputs observe distinct independent blocks with weight one and
$\mathcopy{Z=1}$ for every tuple. This also proves the assertion about the
boundary case in Proposition~\ref{prop:doubling}. The same
two-copy argument as in Theorem~\ref{thm:all} completes the proof.
\end{proof}

\appendix
\section{Affine approximation of heat scores}\label{sec:heat}

We prove Theorem~\ref{lem:heat}. A fit made with the endpoint
fixed carries information about the whole density, since different
endpoints can lead to the same observation. We first exploit this on
a fixed interior interval. A second argument rules out a loss of
Hellinger affinity concentrated at late times. In that argument the
Gaussian reference may have nonstandard covariance. We will see that
the allowed range of covariances is preserved under time restriction.

\subsection{Two bridge laws}

Subtract the mean of the reference Gaussian. Write $Q$ for the
law of a Brownian bridge from zero to a random endpoint with law
$q=N(0,V)$, where $\mathcopy{I/2\preceq V\preceq2I}$ and $V\in\mathcal S$.
Until the last step $q$ need not be a closest Gaussian. Under $P$
the endpoint has law $p$ and the conditional bridge is unchanged.
Use the coordinate process $B$, its filtration $\mathcal F_t$ and
the notation
\begin{equation}\label{eq:Vbridge}
 \copyeq{V_t=I+t(V-I), F_t=E_Q[(p/q)(B_1)|B_t], v_t=grad log F_t, d(t)=2(1-E_Q sqrt(F_t)), epsilon=d(1)}
 {\begin{aligned}
 V_t&=I+t(V-I),& F_t&=\E_Q[(p/q)(B_1)\mid B_t],\\
 v_t&=\nabla\log F_t,& d(t)&=2(1-\E_Q\sqrt{F_t}),\qquad\epsilon=d(1).
 \end{aligned}}
\end{equation}
The gradient is in the current position. The density ratio on
$\mathcal F_t$ is $F_t$, so $d(t)$ is the squared Hellinger distance
on this sigma field or, equivalently, at time $t$.
It is nondecreasing and continuous, including at both endpoints,
by martingale convergence and continuity of the heat integrals.
Under $Q$ the drift is $H_t B_t$ with
$\mathcopy{H_t=(V-I)V_t^{-1}}$ and the time marginal is $N(0,tV_t)$.
Under $P$ the drift is $H_t B_t+v_t$. These formulas follow by
subtracting the two scores relative to $N(0,tI)$, as in
Section~\ref{sec:path}. With $L_t=\log F_t$, on interior intervals
one has
\begin{equation}\label{eq:logbridge}
 \copyeq{dL_t=v_t dot dW_t^P + |v_t|^2 dt/2 = v_t dot dW_t^Q - |v_t|^2 dt/2}
 {dL_t=v_t\cdot dW_t^P+\tfrac12|v_t|^2dt
        =v_t\cdot dW_t^Q-\tfrac12|v_t|^2dt,}
\end{equation}
where the two Brownian motions refer to the indicated laws.
The identities follow from It\^o's formula, first with the drifts
stopped. Under $P$ the relative drift has finite energy by
Lemma~\ref{lem:bridge} and the finite second moment.

Write $\sigma_t=\sqrt{t(1-t)}$ and, with standard Gaussian $Z$, put
\begin{equation}\label{eq:timefit}
 \copyeq{rho_t(x)=inf_(b in R^k,A in S) E_Z |v_t(tx+sigma_t Z)-b-AZ|^2, R_S(p)=integral_0^1 E_P rho_t(B_1) dt}
 {\begin{aligned}
 \rho_t(x)&=\inf_{b\in\R^k,\,A\in\mathcal S}
      \E_Z|v_t(tx+\sigma_t Z)-b-AZ|^2,\\
 \mathcal R_{\mathcal S}(p)&=\int_0^1\E_P\rho_t(B_1)\,dt .
 \end{aligned}}
\end{equation}
The second identity follows from $s=(1-t)/t$ as before, since
$H_t\in\mathcal S$. Denote by $\rho_t^0$ the error with all symmetric
matrices allowed. We will use the unrestricted error after cutting
the time interval.

Under $Q$ put $U=V^{-1/2}B_1$ and $Y_t=(tV_t)^{-1/2}B_t$.
Both are standard Gaussians. At a fixed time their coupling is
\begin{equation}\label{eq:splitV}
 \mathcopy{Y_t=D_t U+E_tZ,\qquad
 D_t^2=tV V_t^{-1},\qquad E_t^2=(1-t)V_t^{-1},}
\end{equation}
with positive square roots and independent $U,Z$. Here $D_t$
denotes a matrix only in this appendix.
On $0<t\le b<1$, $\mathcopy{\|D_t\|_{\rm op}^2\le 2b/(1+b)<1}$.

\subsection{An affine fit seen on part of Gaussian space}

We need a uniqueness observation uniform in the number of variables.

\begin{lemma}\label{lem:rotation}
Let $w(U)=\sum_{j\ge0}w_j(U)$ be the Hermite decomposition of
a vector-valued function of a standard Gaussian. Consider a sequence
in possibly different finite dimensions. Suppose for some fixed
$\beta>0$ that
$\mathcopy{\sum_j e^{\beta j}\|w_j\|_2^2\le C}$.
If $\Prob(U\in A)\ge a>0$ and
$\E[1_A(U)|w(U)|^2]\to0$, then $\|w\|_2\to0$.
\end{lemma}

\begin{proof}
Take an independent copy $U'$ and set
$\mathcopy{U_\phi=U\cos\phi+U'\sin\phi}$. On the circle with normalized
measure, the Fourier coefficients $d_l$ of $w(U_\phi)$ satisfy
\[
 \mathcopy{\E\sum_{l\in\mathbb Z} e^{\beta|l|}|d_l|^2\le C .}
\]
Indeed $w_j(U_\phi)$ has frequencies at most $j$ in absolute value
and belongs to degree $j$ in $(U,U')$ for every $\phi$. Apply
orthogonality and Parseval, first to finite sums. The Fourier series
gives an analytic version on a strip almost surely and agrees in
$L^2$ at each fixed angle, by the weighted bound and approximation.

Let $b_A$ be the fraction of the circle with $U_\phi\in A$.
Rotation invariance gives
$\mathcopy{\Prob(U\in A,\ b_A<\eta)=\E[b_A1_{\{b_A<\eta\}}]\le\eta}$.
The expected squared integral over the part in $A$ tends to zero.
On circles with $b_A\ge\eta$ and weighted coefficient sum at most
$M$, smallness of this integral forces smallness at $\pi/2$,
uniformly for fixed $\eta,M$. Otherwise take the scalar component
in the direction of the value at $\pi/2$. The resulting functions
have a subsequence converging uniformly on a smaller closed strip
over a period, by the exponential bound. A nonzero analytic limit
cannot have arbitrarily small squared integral on sets of measure
at least $\eta$, since its zero set has measure zero.

Use Markov's inequality and then let $M$ increase and $\eta$
decrease. This gives $\Prob(U\in A,\ |w(U')|>s)\to0$ for every
$s>0$. Independence gives convergence in probability. Nelson's
inequality \cite{Nelson}, applied componentwise, gives a uniform
$L^p$ bound for $2<p<1+e^\beta$ by the triangle inequality in
$L^{p/2}$ for the squared components. This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:affinepart}
Let $Y=D U+E Z$ for independent standard Gaussians $U,Z$,
where $D,E$ are positive semidefinite, $D^2+E^2=I$ and
$\|D\|_{\rm op}^2\le b_0<1$. For $g(Y)\in L^2$ let $g_{\le1}$
be its orthogonal projection onto constants and linear functions of
$Y$. For every event $A$ determined by $U$ of probability at least
$a>0$ and every $\eta>0$,
\begin{equation}\label{eq:affinepart}
 \copyeq{E[1_A |g(Y)-g_(<=1)(Y)|^2] <= eta E|g(Y)|^2 + C(a,b_0,eta) r}
 {\E[1_A|g(Y)-g_{\le1}(Y)|^2]\le
       \eta\E|g(Y)|^2+C(a,b_0,\eta)r ,}
\end{equation}
where $r$ is the mean over $U$ in $A$, without normalization, of
the least squared error of an affine fit in $Z$ at fixed $U$.
\end{lemma}

\begin{proof}
Normalize $\E|g(Y)|^2=1$. It suffices to prove that the left side
tends to zero whenever $r\to0$, since it is at most one.
Let $W$ be the optimal fit at each $U$, without restriction to $A$.
Diagonalize $D,E$ and use the orthonormal Hermite basis $h_\alpha$
of $Y$. For a multi-index of degree $j$ list $j$ numbers
$t_1,\ldots,t_j$ by repeating each diagonal entry of $D^2$
according to its multiplicity in $\alpha$. Put
\begin{equation}\label{eq:expandfit}
 \mathcopy{b_\alpha=\prod_{l=1}^j t_l+
       \sum_{l=1}^j(1-t_l)\prod_{m\ne l}t_m .}
\end{equation}
The Hermite generating function expands $h_\alpha(Y)$ in the
variables $U,Z$. The terms of $Z$-degree zero or one have total
squared norm $b_\alpha$. Distinct multi-indices remain orthogonal
because the two multi-indices on $U,Z$ sum to the original one.
Thus if $g=\sum g_\alpha h_\alpha$, then
$\mathcopy{\E[W\mid Y]=\sum b_\alpha g_\alpha h_\alpha(Y)}$.
Indeed the adjoint of the isometric substitution into $(U,Z)$
is conditional expectation. For $j\ge2$,
\[
 \mathcopy{b_\alpha\le(j+1)b_0^{j-1},\qquad
      1-b_\alpha\ge(1-b_0)^2 .}
\]
For the second bound, already the first two positions can both
choose noise.

Given $Y$, draw two independent pairs $(U,Z),(U',Z')$ from the
conditional law, with fits $W,W'$. Both events $A$ hold with
probability at least $a^2$ by Jensen's inequality, and the integral
of $|W-W'|^2$ there is at most $4r$. Each pair is a linear image with orthonormal rows of a common standard Gaussian vector, using $Y$ and
two independent Gaussian complements. The fits in total degree
$j$ have squared norms $\sum_{|\alpha|=j} b_\alpha |g_\alpha|^2$.
The exponential bound just proved permits Lemma~\ref{lem:rotation}
for their difference. It gives
\[
 \mathcopy{2\sum_\alpha b_\alpha(1-b_\alpha)|g_\alpha|^2
       =\E|W-W'|^2\longrightarrow0 .}
\]
Hence $\|W-g_{\le1}(Y)\|_2^2=\sum_{|\alpha|\ge2}b_\alpha
|g_\alpha|^2\to0$. Insert $W$ on $A$ to conclude.
\end{proof}

\subsection{Approximation on an interior interval}

\begin{lemma}\label{lem:earlyaff}
Consider a sequence with
$\mathcopy{\E_Q\sqrt{F_1}\ge a>0}$, $\epsilon>0$ and
$\mathcal R_{\mathcal S}(p)=o(\epsilon)$. For each fixed $0<b<1$
the law of $Y_b$ under $P$ is within squared Hellinger distance
$o(\epsilon)$ of a member of $\mathcal N_{\mathcal S}$.
Dimensions, projections and reference covariances may vary.
\end{lemma}

\begin{proof}
Put $\kappa=a^2/4$, $A=\{F_1\ge\kappa\}$ and
$N_t=Q(A\mid B_t)$. Cauchy's inequality gives $Q(A)\ge a^2/4$.
Also $Q(A^c)\le C_a\epsilon$ and $F_t\ge\kappa N_t$.

\paragraph{Energy in the reference law.}
We claim, for some $\beta>0$ depending only on $b$, that
\begin{equation}\label{eq:Ncontrol}
 \copyeq{E_Q |log N_b|^j <= C_(a,b,j), Q(inf_(t<=b) N_t <= 1/2) <= C_(a,b) epsilon^(1+beta), E_Q integral_0^b |v_t|^2 dt <= C_(a,b) epsilon}
 {\begin{aligned}
 \E_Q|\log N_b|^j&\le C_{a,b,j}\quad(j<\infty,\ j\ge1),\\
 Q\left(\inf_{t\le b}N_t\le1/2\right)&\le C_{a,b}\epsilon^{1+\beta},\\
 \E_Q\int_0^b|v_t|^2dt&\le C_{a,b}\epsilon .
 \end{aligned}}
\end{equation}
To see the first bound, condition $U$ on $Y_b=y$ in
\eqref{eq:splitV}, so $U=D_b y+E_b Z'$ with standard noise $Z'$.
The gradient of $\log N_b$ in $y$ is $D_b E_b^{-1}$ times the
mean of $Z'$ conditional on the event in this representation.
That mean has norm at most $\sqrt{-2\log N_b}$, by testing
exponentials of linear functions and optimizing. Hence
$\sqrt{-\log N_b}$ is Lipschitz with constant depending only on $b$
(the constant case is immediate). It is bounded on a set of
probability bounded below in terms of $a$, since $\E_Q N_b\ge a^2/4$.
Gaussian concentration gives all the indicated bounds.

Write $b_0=2b/(1+b)$. The conditional expectation of $1_{A^c}$
in $Y_b$ is a Gaussian channel with squared operator norm at most
$b_0$. Factor it through scalar correlation $\sqrt{b_0}$ and use
hypercontractivity \cite{Nelson}. Doob's inequality gives the
second bound with $1+\beta=2/(1+b_0)$ since the probability is at
most $4\|1-N_b\|_2^2\le4Q(A^c)^{2/(1+b_0)}$.
For $x\ge\kappa/2$ one has
$\mathcopy{x-1-\log x\le C_\kappa(1-\sqrt x)^2}$.
On $\{F_b<\kappa/2\}$ use $-\log F_b\le-\log(\kappa N_b)$
and H\"older's inequality with $j>(1+\beta)/\beta$ in the first
two bounds. Thus $-\E_Q\log F_b\le C_{a,b}\epsilon$.
Stop \eqref{eq:logbridge} under $Q$ and use conditional Jensen
to bound the expected negative log likelihood by its value at $b$.
Nonnegativity of the initial relative entropy and monotone
convergence give the third bound. We also have
\begin{equation}\label{eq:lowstop}
 \mathcopy{Q(\inf_{t\le b}N_t\le\eta)
      \le\E_Q[-\log N_b]/\log(1/\eta)\quad(0<\eta<1)}
\end{equation}
by the submartingale inequality.

\paragraph{A deterministic affine drift.}
Let $b_t+K_tB_t$ be the best affine fit to $v_t$ in $L^2(Q)$.
Apply Lemma~\ref{lem:affinepart} at time $t$ to this field as
a function of $Y_t$, using the event $A$. The error at a fixed
endpoint on $A$, integrated against $Q$, costs at most
$\kappa^{-1}\E_P\rho_t(B_1)$ since $F_1\ge\kappa$ there.
Integrate \eqref{eq:affinepart} up to $b$, divide by $\epsilon$,
take the limit superior and then let $\eta\downarrow0$. This gives
\[
 \mathcopy{\E_Q\int_0^b N_t|v_t-b_t-K_tB_t|^2dt=o(\epsilon).}
\]
We may project $K_t$ onto $\mathcal S$ in Hilbert--Schmidt norm.
Indeed at a fixed endpoint the noise coefficient in the affine
fit is $\sigma_t K_t$. Comparison on $A$ with the fit defining
$\rho_t$ gives
\[
 \mathcopy{Q(A)\int_0^b t(1-t)\operatorname{dist}_{\HS}(K_t,\mathcal S)^2dt
       =o(\epsilon).}
\]
This controls the cost of the replacement since $1-t\ge1-b$ and
$\mathcopy{\E_Q B_t B_t^*=tV_t\preceq2tI}$. Write $K_t$ for the projected
matrix and $g_t=b_t+K_t B_t$. Orthogonality of the original fit
and $\mathcopy{V_t\succeq I/2}$ also give
\begin{equation}\label{eq:Gdrift}
 \copyeq{E_Q integral_0^b N_t |v_t-g_t|^2 dt=o(epsilon), integral_0^b (|b_t|^2+t norm(K_t)_HS^2) dt<=C_(a,b) epsilon}
 {\E_Q\int_0^b N_t|v_t-g_t|^2dt=o(\epsilon),\qquad
 \int_0^b (|b_t|^2+t\|K_t\|_{\HS}^2)dt\le C_{a,b}\epsilon .}
\end{equation}

\paragraph{The Gaussian change of law.}
Let $Z_t$ be the stochastic exponential of $\int g_t\cdot dW_t^Q$.
We verify that it defines a probability $G$ on $\mathcal F_b$.
Stop at a bound on the energy, and denote the stopped drift by
$g'_t$. In the stopped law,
$\mathcopy{B_t=B_t^0+V_t\int_0^t V_s^{-1}g'_s\,ds}$,
where $B^0$ has law $Q$ by the linear equation for the reference
drift and Girsanov's theorem. Thus
\[
 \mathcopy{|g'_t|^2\le 2|b_t+K_tB_t^0|^2+
   C t\|K_t\|_{\HS}^2\int_0^t |g'_s|^2ds .}
\]
Gronwall's inequality and \eqref{eq:Gdrift} bound the expected
energy in the stopped law by $C_{a,b}\epsilon$, uniformly in
the stop. This bounds the entropy of the stopped densities, giving
uniform integrability. Removing the stop gives
$\mathcopy{\E_G\int_0^b|g_t|^2dt=2D(G\Vert Q|_{\mathcal F_b})
 \le C_{a,b}\epsilon}$.

The resulting law is Gaussian. Indeed the displayed linear
integral equation with $g'=g$ can be solved successively for $g$
in time $L^2$ on finitely many intervals where
$C\int t\|K_t\|_{\HS}^2dt<1/2$. On each such interval the
integral operator on the unknown part is a contraction, with
the previous part known. This gives an affine function of the
Gaussian process in the $L^2$ sense, and the equation for $B$
gives Gaussian marginals. All linear coefficients commute with the
projections, as do the covariances of $B^0$ at pairs of times.
It follows by the same iteration that the covariance of $Y_b$
belongs to $\mathcal S$. It is nonsingular by equivalence of laws.

\paragraph{The error after changing law.}
Stop at $\tau$, the first time up to $b$ that $N_t\le\eta$
or $Z_t\ge M$, using $\tau=b$ if neither occurs. Take
$\eta<\min(1/2,a^2/4)$ and $M>e$. Under $G$ the stopped log
likelihood of $G$ relative to $P$ has expected value
\begin{equation}\label{eq:stoppedG}
 \mathcopy{D(G|_{\mathcal F_\tau}\Vert P|_{\mathcal F_\tau})
   =\tfrac12\E_G\int_0^\tau |g_t-v_t|^2dt
   \le\frac{M}{2\eta}\E_Q\int_0^b N_t|g_t-v_t|^2dt .}
\end{equation}
This follows by subtracting the log likelihood equations.
The right side gives the integrability to remove localization.

Under $G$, $\log Z$ is a martingale plus half the energy.
Doob's inequality and the energy bound give probability at most
$C_{a,b}\epsilon/\log M$ of reaching the upper barrier. For the
event of reaching the lower one, let $p_0,q_0$ be its probabilities
under $G,Q$ respectively. Data processing gives
$\mathcopy{p_0\log(p_0/q_0)-p_0\le C_{a,b}\epsilon}$.
Along any subsequence where $\epsilon\to0$,
$q_0\le C_{a,b}\epsilon^{1+\beta}$ forces $p_0=o(\epsilon)$.
If $\epsilon$ is bounded below, \eqref{eq:lowstop} instead gives
$\lim_{\eta\downarrow0}\limsup p_0/\epsilon=0$.

Let $d_\tau$ be the squared distance of the stopped laws.
On $J=\{\tau<b\}$ we have
$P(J)\le 2G(J)+2d_\tau$, by the triangle inequality for square
roots on $J$. Off $J$ the likelihoods agree with the respective
stopped likelihoods, so the squared distance at $b$ is at most
$3d_\tau+3G(J)$. By \eqref{eq:stoppedG}, $d_\tau=o(\epsilon)$
for fixed barriers. Now let $M$ increase and $\eta$ decrease.
Contraction to $Y_b$ proves the assertion.
\end{proof}

\subsection{Preventing a sudden loss of affinity}

A conditional experiment on a shorter interval may have arbitrarily
small affinity. To apply Lemma~\ref{lem:earlyaff} before that happens,
we need continuity uniform in the experiment.

\begin{lemma}\label{lem:nodrop}
If $\mathcal R(p)\to0$, $0<c\le s<t\le1-c$ and $t-s\to0$,
then $d(t)-d(s)\to0$.
\end{lemma}

\begin{proof}
First fix an endpoint $x$ and an interior time $u$. We claim that
if $\Prob(|L_u|\le M\mid B_1=x)\ge\eta>0$, then
\begin{equation}\label{eq:anti}
 \copyeq{E[|v_u|^2 given B_1=x] <= C_eta (M^2/(u(1-u)) + rho_u^0(x))}
 {\E[|v_u|^2\mid B_1=x]\le C_\eta\big(M^2/[u(1-u)]+\rho_u^0(x)\big).}
\end{equation}
The conditional noise is the same under both laws. The function
$g(Z)=\log F_u(ux+\sigma_u Z)$ has gradient $\sigma_u v_u$.
It has at most quadratic growth for fixed $u,x$ since the numerator
of the likelihood is a Gaussian convolution, bounded above and
bounded below by integrating over a ball of positive mass.
Integrate the best affine fit to the gradient, whose linear part
is symmetric, to obtain a quadratic polynomial $q_2$ with mean
$\E g$. Gaussian Poincar\'e gives
\[
 \mathcopy{\E|g-q_2|^2\le\E|\nabla(g-q_2)|^2=\sigma_u^2\rho_u^0(x).}
\]
It is enough to consider finite errors. With probability at least
$\eta/2$ the absolute value of $q_2$ is at most
$M+\sqrt{2\sigma_u^2\rho_u^0(x)/\eta}$. Its standard deviation is
at most $C_\eta$ times this bound, as we now verify.
Together with $\E|\nabla q_2|^2\le2\Var q_2$ this proves \eqref{eq:anti}.

For a quadratic of variance one subtract the mean and diagonalize,
writing it as $\sum_j (a_j Z_j+b_j(Z_j^2-1))$. Its characteristic
function has absolute value
\[
 \mathcopy{\prod_j(1+4b_j^2 y^2)^{-1/4}
       \exp\left(-\sum_j\frac{a_j^2y^2}{2(1+4b_j^2y^2)}\right).}
\]
For $|y|\ge4$, if $\sum b_j^2\ge1/|y|$ the product is at most
$C|y|^{-1/4}$. Otherwise $\sum a_j^2\ge1/2$ and the exponential
is at most $e^{-c'|y|}$. Majorize an interval indicator of radius
$h\le1$ by a constant times a Gaussian of height one and width $h$
at the same center. Fourier inversion gives mass at most
$Ch\int (1+|y|)^{-1/4}e^{-h^2y^2/2}dy\le C'h^{1/4}$.
Scaling gives the assertion, including the trivial constant case.

Let $A=\{|L_s|\le M\}$ and let $\tau$ be the first time after $s$
with $|L_u-L_s|\ge b$, taking $\tau=\infty$ if there is no hit by
$t$. For each $x$ consider the decreasing, left-continuous function
$\mathcopy{p_x(u)=P(A,\tau\ge u\mid B_1=x)}$ on $[s,t]$.
Let $t_x$ be its last time at or above $\eta$, or $s$ if none.
This is measurable by the conditional bridge representation and
rational approximation. For $s<u<t_x$ we may use \eqref{eq:anti}
with $M+b$. Hence
\begin{equation}\label{eq:window}
 \mathcopy{\E_P\int_s^{t_{B_1}}|v_u|^2du
     \le C_{c,M,b,\eta}(t-s+\mathcal R(p))\longrightarrow0 .}
\end{equation}

The random upper limit here is not used as a stopping time.
Stop the martingale part of \eqref{eq:logbridge} when its quadratic
variation since $s$ reaches $\kappa<b$. The probability that the
absolute value of its stopped increment ever reaches $b/2$ is at
most $4\kappa/b^2$. By \eqref{eq:window} and Markov's inequality
the probability of a hit by $t_{B_1}$ therefore vanishes, letting
$\kappa$ tend to zero after taking the limit. Conditionally on the
endpoint, $P(A,t_{B_1}<\tau\le t\mid B_1)\le\eta$ by the right
limit of $p_x$ when $t_x<t$. Letting $\eta\downarrow0$ shows that
$P(A,\tau\le t)\to0$.

Finally $d(t)-d(s)=2\E_P[e^{-L_s/2}-e^{-L_t/2}]$.
The contribution from $A^c$ is at most $4e^{-M/2}$, using $P$
on the upper tail and $Q$ on the lower. On $A$ the part with a
hit is at most $2e^{M/2}P(A,\tau\le t)$, and the remaining part
is at most $2(1-e^{-b/2})$. Send $b$ to zero and $M$ to infinity.
\end{proof}

\subsection{Restriction and a terminal interval estimate}

For $0\le a<b\le1$, condition on $B_a$ and use the process
\[
 \mathcopy{\frac{B_{a+(b-a)u}-B_a}{\sqrt{b-a}}
       -u\sqrt{b-a}\,(V-I)V_a^{-1}B_a,\qquad 0\le u\le1 .}
\]
Under $Q$ it is a bridge with centered Gaussian endpoint of
covariance $V_b V_a^{-1}$. Indeed $\Cov_Q(B_b,B_a)=aV_b$ and
the conditional covariance of $B_b$ is $(b-a)V_b V_a^{-1}$.
The eigenvalues of the new reference covariance are ratios
$(1+b(\lambda-1))/(1+a(\lambda-1))$, still in $[1/2,2]$.
Under $P$ the conditional likelihood ratio is $F_b/F_a$, and
the new relative drift is $\sqrt{b-a}\,v_{a+(b-a)u}$.
The new terminal law has finite relative entropy almost surely
by the chain rule. Write $d_{a,b}(u)$ for the conditional squared
distance and $R_{a,b}$ for the unrestricted error in this experiment.
Then
\begin{equation}\label{eq:distcut}
 \mathcopy{d(a+(b-a)u)-d(a)=\E_Q[\sqrt{F_a}\,d_{a,b}(u)],}
\end{equation}
\begin{equation}\label{eq:cutcost}
 \mathcopy{\E_P R_{a,b}\le\int_a^b \E_P\rho_t^0(B_1)\,dt .}
\end{equation}
The first identity follows by factoring the likelihood.
For the second, fix $B_a,B_b,B_1$. Inside the interval the
conditional bridge depends only on $B_a,B_b$. An affine fit in the original noise at fixed $B_1$
is affine in the new noise
as well, since both noises are scalar affine functions of $B_t$.
The conditional minimum is independent of $B_1$. Average and use
the cancellation of time and squared drift factors.

\begin{lemma}\label{lem:endinc}
For every fixed $0<h\le1/8$, with a universal $C$ and a finite
$C_h$ depending only on $h$,
\begin{equation}\label{eq:endinc}
 \copyeq{d(1-h)-d(1-2h) <= C h^(1/8) d(1) + C_h R(p)}
 {d(1-h)-d(1-2h)\le Ch^{1/8}d(1)+C_h\mathcal R(p).}
\end{equation}
This holds without a lower bound on the affinity at time one.
\end{lemma}

\begin{proof}
We begin with a comparison for a Gaussian passed through a standard
Gaussian channel. Let $e^{-L(u)}$ be the affinity of $N(0,I)$
with the image of $N(m,\Sigma)$ at scalar correlation $\sqrt u$.
In an eigenbasis of $\Sigma$ put $s_j=1+u(\lambda_j-1)$. Then
\[
 \mathcopy{L(u)=\tfrac12\sum_j\log\frac{1+s_j}{2\sqrt{s_j}}
            +\sum_j\frac{u m_j^2}{4(1+s_j)} .}
\]
For $1/2\le u<1$, let $s_*=\min(1,\min_j s_j)$.
Termwise differentiation gives $(s_j-1)^2/(4u s_j(1+s_j))$
and $m_j^2/(2(1+s_j)^2)$, respectively. The scalar logarithm
bounds a constant times $(s_j-1)^2/(1+s_j)^2$ from below.
It follows that $L'(u)\le C L(u)/s_*$. The smallest eigenvalue
alone gives $e^{-L(u)/2}\le C s_*^{1/8}$.
Since $s_*\ge1-u$ and $x e^{-x/2}\le C(1-e^{-x})$ for $x\ge0$,
\[
 \mathcopy{-\frac{d}{du}e^{-L(u)}
       \le C(1-u)^{-7/8}(1-e^{-L(1)}) .}
\]
Integrating shows that the squared distance lost by applying the
channel is at most $C(1-u)^{1/8}$ times the initial squared distance.

For $1/2\le s<t<1$, the conditional channel from $Y_t$ to $Y_s$
is common to $P,Q$ because the past conditional on the current
position is a Brownian bridge. Its linear part has square
$(s/t)V_t V_s^{-1}$, with eigenvalues at least $1-4(t-s)$,
since $I-(s/t)V_t V_s^{-1}=(1-s/t)V_s^{-1}$.
For $t-s\le1/8$ we may follow it by a Gaussian contraction so the
composition has scalar correlation $\sqrt{1-4(t-s)}$.
By data processing the preceding loss bound therefore applies,
with $C(t-s)^{1/8}$, to this channel on every Gaussian input.

Suppose \eqref{eq:endinc} fails for fixed $h$ and a first constant
larger than the Gaussian bound just obtained. Taking $C_h$ to
infinity yields a sequence with $\mathcal R(p)=o(\epsilon)$ and
increment divided by $\epsilon$ above that threshold. Use
$s=1-2h$, $t=1-h$ and pass to a subsequence.
If $\epsilon\to0$, apply Lemma~\ref{lem:earlyaff} at $t$ with
all symmetric matrices allowed. At both $s,t$, replacing the law
at $t$ by its Gaussian approximant changes the squared distances
by $o(\epsilon)$, by contraction and the triangle inequality.
The Gaussian bound contradicts the choice of sequence.

Otherwise assume $\epsilon$ is bounded below.
Lemma~\ref{lem:nodrop} and monotonicity give a subsequence with
$d$ converging locally uniformly on $(0,1)$ to a continuous
nondecreasing $d_\infty$. If $d_\infty(s)=2$ the increment is zero.
For any $s<v\le t$ with $d_\infty(v)<2$, choose $v<b<1$ with
$d_\infty(b)<2$. Apply \eqref{eq:cutcost} on $[0,b]$.
Its experiment has affinity bounded below and error tending to zero.
If $d_\infty(b)>0$, Lemma~\ref{lem:earlyaff} at relative time $v/b$
gives a Gaussian approximant at $v$ with vanishing error. The
standardized position there is still $Y_v$. If $d_\infty(b)=0$
both distances vanish. Thus in either case
\[
 \mathcopy{d_\infty(v)-d_\infty(s)\le Ch^{1/8}d_\infty(v) .}
\]
The constant is independent of $b$. At a first point of value two
use continuity from the left, and thereafter constancy.
This proves the same bound at $t$, again a contradiction.
\end{proof}

\subsection{Orthogonality and summation over scales}

\begin{proof}[Proof of Theorem~\ref{lem:heat}]
We now use the minimizing property of $q$. If the assertion were
false, we could take a sequence with $\epsilon>0$ tending to zero
and $\mathcal R_{\mathcal S}(p)=o(\epsilon)$ by choosing the radius
$1/j$ and the constant $j$ at step $j$.

\paragraph{The interior error.}
Let $\mathcal L$ be the subspace of standard Gaussian $L^2$
spanned by linear functions and $x^*Ax-\tr A$ with $A\in\mathcal S$.
The function $w=\sqrt{F_1}-1$ of $U$ is orthogonal to $\mathcal L$
by first variation in the mean and covariance at $q$.
Indeed congruence by $V^{-1/2}$ maps $\mathcal S$ onto itself.
The conditional expectation of $w$ given $Y_t$ is orthogonal
to the same space in $Y_t$, since $D_t A D_t\in\mathcal S$
in \eqref{eq:splitV}. Write
\[
 \mathcopy{\sqrt{F_t}-1=\E_Q[w\mid Y_t]+r_t,\qquad
   r_t\ge0,\qquad \E_Q r_t\le\epsilon/2,\qquad \E_Q r_t^2\le4\epsilon .}
\]
The mean is the difference of the two affinities, and positivity
is Jensen's inequality. Every unit vector of $\mathcal L$ has
bounded fourth norm by Gaussian hypercontractivity. Interpolation
therefore gives
\[
 \mathcopy{\|\Pi_{\mathcal L}(\sqrt{F_t}-1)\|_2
        \le C\|r_t\|_{4/3}\le C\epsilon^{3/4}.}
\]

At each fixed $0<t<1$, Lemma~\ref{lem:earlyaff} gives a Gaussian
$G=N(m,I+D)$, $D\in\mathcal S$, with square root ratio within
$o(\sqrt\epsilon)$ of $\sqrt{F_t}$ in standard Gaussian $L^2$.
The affinity formula implies
$\mathcopy{|m|^2+\|D\|_{\HS}^2=O(\epsilon)}$: each eigenvalue of
$I+D$ lies in $[1/2,2]$ for small $\epsilon$, and minus the log
of each affinity factor controls the squared eigenvalue deviation.
Uniformly in dimension,
\begin{equation}\label{eq:uniformtangent}
 \copyeq{sqrt(dG/d gamma)-1 = m dot x/2 + (x^T D x-tr D)/4 + O_(L^2)(epsilon)}
 {\sqrt{dG/d\gamma}-1=\tfrac12 m\cdot x+
    \tfrac14(x^*Dx-\tr D)+O_{L^2}(\epsilon).}
\end{equation}
To verify uniformity, differentiate the log density of
$N(um,I+uD)$ for $0\le u\le1$. In its standard coordinates the
first derivative is a linear plus a centered quadratic polynomial
of fourth norm $O(\sqrt\epsilon)$. With $K=(I+uD)^{-1}$ and
$y=x-um$, the second derivative is
\[
 \mathcopy{\tfrac12\tr(KDKD)-m^*Km-2m^*KDKy-y^*KDKDKy .}
\]
Its second norm is $O(\epsilon)$ by the Gaussian second and fourth
moment formulas and $\|K\|_{\rm op}\le2$. Thus the second derivative
of the square root ratio is $O(\epsilon)$ in $L^2(\gamma)$.
This proves the expansion. Its first variation belongs to
$\mathcal L$, so the projection bound and the error of the
approximant imply
\begin{equation}\label{eq:interiorzero}
 \mathcopy{d(t)=o(\epsilon)\qquad(0<t<1\ \text{fixed}).}
\end{equation}

\paragraph{Reaching the endpoint.}
Put $r=3/4$, $t_j=1-r^j$. Fix a large integer $m$, and for
$j\ge m$ put
\begin{equation}\label{eq:annuli}
 \mathcopy{a_j=t_{j-m},\qquad b_j=1-r^j/2,\qquad
 h=\frac{1}{4(r^{-m}-1/2)} .}
\end{equation}
In $[a_j,b_j]$ the relative positions of $t_j,t_{j+1}$
are $1-2h,1-h$. Each point is in at most $m+4$ long intervals,
since $b_j<t_{j+3}$. In particular none of the long intervals
ends at one.

Use \eqref{eq:distcut} to express $d(t_{j+1})-d(t_j)$ as the
expectation of a nonnegative conditional increment times
$\sqrt{F_{a_j}}$. On $\{F_{a_j}\ge\eta\}$, apply
Lemma~\ref{lem:endinc} to the conditional experiment. Its first
term costs at most $Ch^{1/8}(d(b_j)-d(a_j))$ by
\eqref{eq:distcut}. For the error use
$\sqrt{F_{a_j}}\le F_{a_j}/\sqrt\eta$ on this event and
\eqref{eq:cutcost}. Summing both costs gives at most
\begin{equation}\label{eq:longsum}
 \mathcopy{Ch^{1/8}(m+4)\epsilon+
            C_h\eta^{-1/2}(m+4)\mathcal R(p) .}
\end{equation}

For the remaining contribution let $\tau$ be the first $a_j$
with $F_{a_j}<\eta$, taking $\tau=1$ in the absence of a hit.
Enlarge each exceptional event to $\{\tau\le a_j\}$ by nonnegativity
of the conditional increment. On the event of first hitting at
$a_k$ the sum for $j\ge k$ telescopes in expectation to
\[
 \mathcopy{2\E_Q[1_{\{\tau=a_k\}}(\sqrt{F_{t_k}}-\sqrt{F_1})]
     \le 2\E_Q[1_{\{\tau=a_k\}}\sqrt{F_{a_k}}] .}
\]
Indeed the event is known at $a_k$ and $\sqrt F$ is a supermartingale.
Summing over hits and using the submartingale $(1-\sqrt F)^2$,
this costs at most
\[
 \mathcopy{2\sqrt\eta\,Q(\tau<1)
       \le\frac{2\sqrt\eta}{(1-\sqrt\eta)^2}\epsilon .}
\]
One can first take finite sums and then pass to the limit.
Choose $\eta$ small and then $m$ large so the two coefficients
of $\epsilon$ sum to less than $1/2$. This is possible since
$(m+4)h^{1/8}\to0$. The remaining term of \eqref{eq:longsum}
is $o(\epsilon)$ for these fixed choices. But the increments sum
to $\epsilon-d(t_m)=\epsilon-o(\epsilon)$ by \eqref{eq:interiorzero}.
This contradiction proves the theorem.
\end{proof}

\section{Explicit examples and calculations}\label{sec:examples}

The accompanying programs run individually with Python 3.10 or
later using only the standard library. The calculations below illustrate
the estimates and are independent of the proofs.

\paragraph{Constants for the finite mixture.}
The program \texttt{mixture\_bounds.py} bounds the exponential
constants in Lemma~\ref{lem:quant} by rational Taylor sums with
geometric tails. It checks the two branches of that lemma and
propagates the bounds through \eqref{eq:account} and the grouping
argument. The coefficients before rounding up in \eqref{eq:main}
and \eqref{eq:score} are $14560$ and $403848$, respectively.

\paragraph{One-dimensional Gaussian laws.}
For Example~\ref{ex:scalar}, integration of $D_t$ gives
\[
 \mathcopy{\beta(N(0,v))=\frac{v+1}{v-1}\log v-2\quad (v\ne1),\qquad
 \beta(N(0,1))=0 .}
\]
The same expression follows from $dm(t)=(v-1)^2dt/(1+t(v-1))^2$.
In particular exchanging $v$ with $1/v$ preserves $\beta$.
The program \texttt{bridge\_costs.py} compares the integrals using
80-digit decimal arithmetic. It also compares the scores in
\eqref{eq:recover} for $\sigma=N(0,r)$, $\mu=N(x,r)$, $0<r\le1$.
These are $x/r$ before smoothing and $x/(1+r)$ afterwards.
For $r=1/2$, $x=1$, the tilt by the initial score has mean one,
whereas the translate by the same parameter has mean two.

\paragraph{Grouping centers.}
The six centers are $-12,-11,0,1,9,10$. Their masses in this
order are proportional to $1,2,5,4,1,2$. For these data the program
\texttt{cluster\_centers.py} evaluates the objective of
Section~\ref{sec:mix} on the $203$ set partitions. The program uses exact
fractions for means and quadratic costs, and 60-digit decimal arithmetic
for entropies and affinities. The three successive pairs give centers
$(-34/3,4/9,29/3)$, weights $(1/5,3/5,1/5)$ and squared displacement
$32/135$. The two smallest objective values are approximately
$7.83920135$ and $8.81317958$.

\paragraph{Spectral gaps.}
For rank-one projections onto unit directions $u_i$ the nonzero
spectrum of $\mathcopy{\sum_i c_iP_i^{\otimes k}}$ equals the nonzero spectrum
of the matrix with entries $c_j\langle u_i,u_j\rangle^k$.
Indeed, interchange the two factors in the product of the weighted
synthesis matrix with its transpose and conjugate by the diagonal matrix
of square root weights. The program \texttt{channel\_gaps.py} computes the
characteristic polynomials by exact rational evaluation. For
$p=2$, $q=5$ in Corollary~\ref{cor:nelson} the quadratic operator
on the two generating directions gives
$z^2-13z/10+3/8$, hence $g=(7-\sqrt{19})/20$.
For three planar unit vectors at pairwise angle $120^\circ$ with
weights $2/3$, the polynomials on the three coefficient coordinates
at degrees one, two and three are respectively
\[
 \mathcopy{z(z-1)^2,\qquad(z-1)(z-1/2)^2,\qquad(z-1/2)(z-3/4)^2.}
\]
Here $\copyeq{g=0}{g=0}$, the only compatible covariances are scalar and
$\ell_2=1/2$, $\ell_3=1/4$.

For Example~\ref{ex:skew}, \texttt{amplified\_gaps.py} computes
the gap eigenvalues on the $16$ and $64$ basis matrices on one
and two copies. For $B=(I\otimes J_0)\otimes J_0$, one has
$B^2=I$ and $\tr B=0$. At $\Sigma=I+zB$, $|z|<1$,
the first three cuts preserve the covariance blocks, while the
last has standard Gaussian marginals on both sides. Consequently
\[
 \mathcopy{\det\Sigma=(1-z^2)^4,\qquad
      \Delta(N(0,\Sigma))=-2u\log(1-z^2).}
\]
The program verifies the determinant and the $24$ compressed
determinants for $z=-2/3,1/5,3/4$ by rational elimination.

\paragraph{A finite extension with two fixed directions.}
For one channel with $P=\diag(1,1/2)$ and weight one, the
symmetric quadratic gap off the fixed space is $1/2$. The added
effect in Lemma~\ref{lem:lift} is $\diag(0,1/2)$ of weight one.
Take two auxiliary copies for each of these effects and $d=8$.
The program \texttt{finite\_lift.py} forms the $150$ weighted
projections, counting terms before combining repeated ranges.
In the $55$-dimensional space of symmetric matrices it verifies
by rational elimination that the loss is positive semidefinite
of rank $53$, also after subtracting $1/48$ times squared distance
from the predicted fixed space.

\paragraph{The linearized heat score.}
The program \texttt{heat\_scores.py} checks the Hermite addition
identity at coefficients $3/5,4/5$ through degree ten and computes
the integral in Proposition~\ref{prop:linearheat} by two exact
methods. For each $m=3,\ldots,80$ it expands $(1-t)^j$ in the
retained degrees and separately uses the beta integral. Both
give $(m-2)/(2(2m-1))$.

The program \texttt{bridge\_windows.py} checks \eqref{eq:expandfit}
by multiplying the generating functions for the noise degree, and
\eqref{eq:distcut} on two consecutive binary experiments with rational
square root likelihoods. It checks \eqref{eq:annuli} for
$m=5,\ldots,26$ and $64$ intervals per value of $m$, including the
conditional covariance and backward contraction on five eigenvalues.

\paragraph{Imperfect prediction.}
The program \texttt{projection\_gain.py} evaluates \eqref{eq:gain}
using rational arithmetic for $144$ planar covariance matrices,
including rank-one matrices, with $25$ linear errors for each.

\paragraph{Three fractional covers.}
In the following table $123$ denotes the set $\{1,2,3\}$ and each
row uses a common weight for its listed occurrences. The last
column gives the smallest value of
$\delta(P)/(\xi\Hel^2(P,\nu))$ in a finite family of sign laws,
with no Euclidean variable.
\[
 \mathcopy{\begin{array}{lccc}
\text{Sets}&c_i&\xi&\text{Minimum}\\[2pt]
123,123,14,24,34&1/3&1/3&1.07224196\\
12,13,24,34&1/2&1/2&1.07224196\\
123,124,134,234&1/3&1/3&0.53612098
\end{array}}
\]
The program \texttt{sign\_information.py} assigns a common weight
to both strings in each of the eight opposite pairs. It normalizes
all $3^8-3=6558$ nonconstant assignments from $\{0,1,2\}$ and
checks \eqref{eq:binaryloss} with floating point arithmetic.
The program \texttt{cover\_moments.py} tests \eqref{eq:uncentered}
using exact fractions for all $16$ subsets and $256$ choices of
the four squared entries of $U$ from $\{0,1/32,1/8,1/2\}$,
for each row. It also computes the intersection weights and checks
the lower bound after $\lceil1/\xi\rceil$ intersections.

\paragraph{Projection sizes.}
For the three coordinate pairs of the binary cube $\{0,1\}^3$,
the program \texttt{box\_stability.py} compares the product of three
projection sizes with $|A|^2$ for all $255$ nonempty subsets.
The $27$ boxes give equality. For the other $228$ subsets the
smallest ratio is $64/49$, attained by the eight sets missing just
one vertex. The program also checks the two-point example following
Corollary~\ref{cor:box} at $\xi=1/k$, $1\le k\le20$. On the
seven nonempty subsets of three coordinates it enumerates all
weights from $\{0,1,2\}$. For the $1248$ assignments with
$\sigma>0$ it verifies exact coverage after thinning and pair
separation at least $\sigma/(2m)$ using rational arithmetic.

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\raggedright

\bibitem{Amm}
B.~Ammari,
\emph{Sharp quantitative stability of extremizable Brascamp--Lieb inequalities},
preprint, arXiv:2611.39551v1 (2026).
\url{https://arxiv.org/abs/2611.39551v1}.

\bibitem{AF}
B.~Ammari and A.~Figalli,
\emph{Quantitative stability without optimizers: sharp Gaussian approximation for Brascamp--Lieb inequalities},
preprint, arXiv:2612.02326v1 (2026).
\url{https://arxiv.org/abs/2612.02326v1}.

\bibitem{BGJW}
J.~Beckey, F.~Granha Jeronimo, and P.~Wu,
\emph{An optimal analysis of the product test},
preprint, arXiv:2607.21477v1 (2026).
\url{https://arxiv.org/abs/2607.21477v1}.

\bibitem{BCCT}
J.~Bennett, A.~Carbery, M.~Christ, and T.~Tao,
\emph{The Brascamp--Lieb inequalities: finiteness, structure and extremals},
Geometric and Functional Analysis \textbf{17} (2008), 1343--1415.
\href{https://doi.org/10.1007/s00039-007-0619-6}{doi:10.1007/s00039-007-0619-6}.

\bibitem{BC}
J.~Bennett and M.~Christ,
\emph{Remarks on Gaussian-stability for Brascamp--Lieb inequalities},
preprint, arXiv:2601.05551v1 (2026).
\url{https://arxiv.org/abs/2601.05551v1}.

\bibitem{BO}
J.~Bennett and S.~Oh,
\emph{Stability for the adjoint Finner inequality and improved lower bounds on the $k$-plane transform},
preprint, arXiv:2610.29041v1 (2026).
\url{https://arxiv.org/abs/2610.29041v1}.

\bibitem{BNT}
N.~Bez, S.~Nakamura, and H.~Tsuji,
\emph{Stability of hypercontractivity, the logarithmic Sobolev inequality, and Talagrand's cost inequality},
Journal of Functional Analysis \textbf{285} (2023), 110121.
\href{https://doi.org/10.1016/j.jfa.2023.110121}{doi:10.1016/j.jfa.2023.110121}.

\bibitem{BL}
H.~J.~Brascamp and E.~H.~Lieb,
\emph{Best constants in Young's inequality, its converse, and its generalization to more than three functions},
Advances in Mathematics \textbf{20} (1976), 151--173.
\href{https://doi.org/10.1016/0001-8708(76)90184-5}{doi:10.1016/0001-8708(76)90184-5}.

\bibitem{BLvar}
H.~J.~Brascamp and E.~H.~Lieb,
\emph{On extensions of the Brunn--Minkowski and Pr\'ekopa--Leindler
theorems, including inequalities for log concave functions, and with
an application to the diffusion equation},
Journal of Functional Analysis \textbf{22} (1976), 366--389.
\href{https://doi.org/10.1016/0022-1236(76)90004-5}{doi:10.1016/0022-1236(76)90004-5}.

\bibitem{Brenier}
Y.~Brenier,
\emph{Polar factorization and monotone rearrangement of vector-valued functions},
Communications on Pure and Applied Mathematics \textbf{44} (1991), 375--417.
\href{https://doi.org/10.1002/cpa.3160440402}{doi:10.1002/cpa.3160440402}.

\bibitem{BDS}
G.~Brigati, J.~Dolbeault, and N.~Simonov,
\emph{Stability for the logarithmic Sobolev inequality},
Journal of Functional Analysis \textbf{287} (2024), 110562.
\href{https://doi.org/10.1016/j.jfa.2024.110562}{doi:10.1016/j.jfa.2024.110562}.
\url{https://arxiv.org/abs/2303.12926v3}.

\bibitem{Caff}
L.~A.~Caffarelli,
\emph{Monotonicity properties of optimal transportation and the FKG and related inequalities},
Communications in Mathematical Physics \textbf{214} (2000), 547--563.
\href{https://doi.org/10.1007/s002200000257}{doi:10.1007/s002200000257}.

\bibitem{CCE}
E.~A.~Carlen and D.~Cordero-Erausquin,
\emph{Subadditivity of the entropy and its relation to Brascamp--Lieb type inequalities},
Geometric and Functional Analysis \textbf{19} (2009), 373--405.
\href{https://doi.org/10.1007/s00039-009-0001-y}{doi:10.1007/s00039-009-0001-y}.

\bibitem{CCEL}
E.~A.~Carlen, D.~Cordero-Erausquin, and E.~H.~Lieb,
\emph{Asymmetric covariance estimates of Brascamp--Lieb type and related
inequalities for log-concave measures},
Annales de l'Institut Henri Poincar\'e, Probabilit\'es et Statistiques
\textbf{49} (2013), 1--12.
\href{https://doi.org/10.1214/11-AIHP462}{doi:10.1214/11-AIHP462}.

\bibitem{Chen}
S.~Chen,
\emph{Dimension-free quantitative stability of Euclidean twisted Young and arbitrary-skew Weyl Hausdorff--Young inequalities},
Hexagon preprint 2612.05871v1 (2026).
\url{https://hexagonmath.org/pdf/2612.05871v1}.

\bibitem{Shearer}
F.~R.~K.~Chung, R.~L.~Graham, P.~Frankl, and J.~B.~Shearer,
\emph{Some intersection theorems for ordered sets and graphs},
Journal of Combinatorial Theory, Series A \textbf{43} (1986), 23--37.
\href{https://doi.org/10.1016/0097-3165(86)90019-1}{doi:10.1016/0097-3165(86)90019-1}.

\bibitem{CG}
D.~Cordero-Erausquin and N.~Gozlan,
\emph{Transport proofs of weighted Poincar\'e inequalities for log-concave distributions},
Bernoulli \textbf{23} (2017), 134--158.
\href{https://doi.org/10.3150/15-BEJ739}{doi:10.3150/15-BEJ739}.

\bibitem{DEFFL}
J.~Dolbeault, M.~J.~Esteban, A.~Figalli, R.~L.~Frank, and M.~Loss,
\emph{Sharp stability for Sobolev and log-Sobolev inequalities, with optimal dimensional dependence},
Cambridge Journal of Mathematics \textbf{13} (2025), 359--430.
\href{https://doi.org/10.4310/cjm.250325022725}{doi:10.4310/cjm.250325022725}.

\bibitem{ELS}
R.~Eldan, J.~Lehec, and Y.~Shenfeld,
\emph{Stability of the logarithmic Sobolev inequality via the F\"ollmer process},
Annales de l'Institut Henri Poincar\'e, Probabilit\'es et Statistiques
\textbf{56} (2020), 2253--2269.
\href{https://doi.org/10.1214/19-AIHP1038}{doi:10.1214/19-AIHP1038}.
\url{https://arxiv.org/abs/1903.04522v2}.

\bibitem{EFKY}
D.~Ellis, E.~Friedgut, G.~Kindler, and A.~Yehudayoff,
\emph{Geometric stability via information theory},
Discrete Analysis (2016), Paper No.~10, 28 pp.
\href{https://doi.org/10.19086/da.784}{doi:10.19086/da.784}.
\url{https://arxiv.org/abs/1510.00258}.

\bibitem{FGP}
M.~Fathi, N.~Gozlan, and M.~Prod'homme,
\emph{A proof of the Caffarelli contraction theorem via entropic regularization},
Calculus of Variations and Partial Differential Equations \textbf{59} (2020), 96.
\href{https://doi.org/10.1007/s00526-020-01754-0}{doi:10.1007/s00526-020-01754-0}.

\bibitem{FIL}
M.~Fathi, E.~Indrei, and M.~Ledoux,
\emph{Quantitative logarithmic Sobolev inequalities and stability estimates},
Discrete and Continuous Dynamical Systems \textbf{36} (2016), 6835--6853.
\href{https://doi.org/10.3934/dcds.2016097}{doi:10.3934/dcds.2016097}.

\bibitem{Finner}
H.~Finner,
\emph{A generalization of H\"older's inequality and some probability inequalities},
Annals of Probability \textbf{20} (1992), 1893--1901.
\href{https://doi.org/10.1214/aop/1176989534}{doi:10.1214/aop/1176989534}.

\bibitem{Gross}
L.~Gross,
\emph{Logarithmic Sobolev inequalities},
American Journal of Mathematics \textbf{97} (1975), 1061--1083.
\href{https://doi.org/10.2307/2373688}{doi:10.2307/2373688}.

\bibitem{GSV}
D.~Guo, S.~Shamai (Shitz), and S.~Verd\'u,
\emph{Mutual information and minimum mean-square error in Gaussian channels},
IEEE Transactions on Information Theory \textbf{51} (2005), 1261--1282.
\href{https://doi.org/10.1109/TIT.2005.844072}{doi:10.1109/TIT.2005.844072}.

\bibitem{HM}
A.~W.~Harrow and A.~Montanaro,
\emph{Testing product states, quantum Merlin--Arthur games and tensor optimization},
Journal of the ACM \textbf{60} (2013), Art.~3, 1--43.
\href{https://doi.org/10.1145/2432622.2432625}{doi:10.1145/2432622.2432625}.

\bibitem{Kref}
A.~Koide,
\emph{Dimension-Free Gaussian-Reference Stability for Scale and Covariance Mixtures},
Figshare preprint (2026).
\href{https://doi.org/10.6084/m9.figshare.34914333.v2}{doi:10.6084/m9.figshare.34914333.v2}.

\bibitem{Kseed}
A.~Koide,
\emph{Optimal Gaussian Product Atoms and Exact Shared Randomness},
Figshare preprint (2026).
\href{https://doi.org/10.6084/m9.figshare.35134372.v1}{doi:10.6084/m9.figshare.35134372.v1}.

\bibitem{Kfish}
A.~Koide,
\emph{Fisher Information of Weighted Two-Scale Gaussian Sums: Asymmetric Minimizers and Rare-Component Limits},
Figshare preprint (2026).
\href{https://doi.org/10.6084/m9.figshare.35262799.v1}{doi:10.6084/m9.figshare.35262799.v1}.

\bibitem{LEG}
C.~T.~Li and A.~El Gamal,
\emph{Strong functional representation lemma and applications to coding theorems},
IEEE Transactions on Information Theory \textbf{64} (2018), 6967--6978.
\href{https://doi.org/10.1109/TIT.2018.2865570}{doi:10.1109/TIT.2018.2865570}.

\bibitem{LCCV}
J.~Liu, T.~A.~Courtade, P.~Cuff, and S.~Verd\'u,
\emph{A forward-reverse Brascamp--Lieb inequality: entropic duality and Gaussian optimality},
Entropy \textbf{20} (2018), 418.
\href{https://doi.org/10.3390/e20060418}{doi:10.3390/e20060418}.

\bibitem{McCann}
R.~J.~McCann,
\emph{A convexity principle for interacting gases},
Advances in Mathematics \textbf{128} (1997), 153--179.
\href{https://doi.org/10.1006/aima.1997.1634}{doi:10.1006/aima.1997.1634}.

\bibitem{Mergen}
G.~Mergen,
\emph{Stability exponents, constants, and collapse for entropic Brascamp--Lieb inequalities},
Agentic Information Theory, preprint (2026).
\href{https://raw.githubusercontent.com/gokhanmergen/gokhanmergen.github.io/0f7414df221897283381f4f3c7dc1e164a442de6/agentic-information-theory/papers/brascamp-lieb-stability-exponents.pdf}{Author's preview, pp.~1--8 and references}.

\bibitem{Mil}
E.~Milman, \emph{A proof of Bobkov's spectral bound for convex
domains via Gaussian fitting and free energy estimation},
preprint (2012). \url{https://arxiv.org/abs/1202.0965v1}.

\bibitem{Mik}
D.~Mikulincer,
\emph{Stability of Talagrand's Gaussian transport-entropy inequality via the F\"ollmer process},
Israel Journal of Mathematics \textbf{242} (2021), 215--241.
\href{https://doi.org/10.1007/s11856-021-2129-x}{doi:10.1007/s11856-021-2129-x}.
\url{https://arxiv.org/abs/1906.05904v2}.

\bibitem{Nelson}
E.~Nelson,
\emph{The free Markoff field},
Journal of Functional Analysis \textbf{12} (1973), 211--227.
\href{https://doi.org/10.1016/0022-1236(73)90025-6}{doi:10.1016/0022-1236(73)90025-6}.

\bibitem{Prekopa}
A.~Pr\'ekopa,
\emph{On logarithmic concave measures and functions},
Acta Scientiarum Mathematicarum (Szeged) \textbf{34} (1973), 335--343.
\url{https://acta.bibl.u-szeged.hu/14411/}.

\bibitem{SW}
M.~Soleimanifar and J.~Wright,
\emph{Testing matrix product states},
Proceedings of the 2022 Annual ACM--SIAM Symposium on Discrete Algorithms (2022), 1679--1701.
\href{https://doi.org/10.1137/1.9781611977073.68}{doi:10.1137/1.9781611977073.68}.

\bibitem{Tal}
M.~Talagrand,
\emph{Transportation cost for Gaussian and other product measures},
Geometric and Functional Analysis \textbf{6} (1996), 587--600.
\href{https://doi.org/10.1007/BF02249265}{doi:10.1007/BF02249265}.

\bibitem{Val}
S.~I.~Valdimarsson,
\emph{Optimisers for the Brascamp--Lieb inequality},
Israel Journal of Mathematics \textbf{168} (2008), 253--274.
\href{https://doi.org/10.1007/s11856-008-1067-1}{doi:10.1007/s11856-008-1067-1}.
\end{thebibliography}
\end{document}